\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{tikz}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tri}[4]{(#1,#2,#3)/#4}

\begin{document}

\title[Scalene rational triangles: every denominator]{Orbit closures of scalene rational triangles: every denominator}
\author{Manvir Jaswal}
\thanks{This paper is Part~II of a series on orbit closures of unfoldings of rational polygons: Parts~I \cite{P23} and~II treat triangles, Part~III \cite{P29} quadrilaterals and Part~IV \cite{P30} polygons with at least five sides.}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{November 28, 2026}
\hypersetup{bookmarksdepth=2,pdftitle={Orbit closures of scalene rational triangles: every denominator},pdfauthor={Manvir Jaswal},pdfkeywords={Rational billiards, translation surfaces, orbit closures, affine invariant submanifolds}}

\begin{abstract}
Delecroix and R\"uth conjectured that, apart from an explicit list, the unfoldings of rational triangles and quadrilaterals without a reflection symmetry have dense $\GL(2,\R)$-orbits in their ambient strata, and proved this for the triangles with angles $p_i\pi/N$ and $N\le58$. We prove the conjecture for triangles. If a scalene rational triangle is not on their list of three infinite families and nine triangles, the orbit closure of its unfolding is the connected component of its stratum when $N$ is odd, and the locus of holonomy double covers of a connected component of a stratum of quadratic differentials when $N$ is even. With the first paper of this series, it follows that the orbit is not dense in that locus for the triangles on the list, except possibly for the triangle with angles $(3\pi/20,\pi/5,13\pi/20)$. Most of the proof concerns subgroups of the units modulo $N$; parts of it, including all of $N\le58$, are computer-assisted.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

A rational triangle $\Delta=\tri{p_1}{p_2}{p_3}N$ has angles $p_i\pi/N$, where $p_1,p_2,p_3$ are positive integers with $\gcd(p_1,p_2,p_3)=1$ and $N=p_1+p_2+p_3$; it is \emph{scalene} if the $p_i$ are distinct. The billiard in $\Delta$ unfolds to a translation surface $(X,\omega)$ \cite{ZemljakovKatok}, which we take with the points of cone angle $2\pi$ unmarked, as in Part~I \cite[\S2.1]{P23}. By Eskin, Mirzakhani and Mohammadi \cite{EskinMirzakhani,EMM} the closure $\mathcal M$ of its $\GL(2,\R)$-orbit is an affine invariant submanifold: near $(X,\omega)$ it is, in period coordinates, an open subset of a complex linear subspace $V$ of $H^1(X,\Sigma;\C)$, where $\Sigma$ is the set of zeros of $\omega$, and its rank is half the dimension of the image $p(V)$ of $V$ in $H^1(X;\C)$. The surface $X$ is the normalization of the curve
\[
y^N=x^{p_1}(x-1)^{p_2},\qquad \omega=\frac{y\,dx}{x(x-1)},
\]
and $T(x,y)=(x,\zeta y)$, $\zeta=e^{2\pi i/N}$, has $T^*\omega=\zeta\omega$ \cite[\S6]{MirzakhaniWright}. For scalene $\Delta\ne\tri123{6}$ the powers of $T$ are the only automorphisms of $X$ that multiply $\omega$ by a constant \cite[Theorem~6.2]{P23}. For even $N$, $\iota=T^{N/2}$ has $\iota^*\omega=-\omega$, so that $\omega^2$ is the pull-back of a quadratic differential $q$ on the quotient $X/\iota$.

Let $\Delta$ be scalene. We call the following locus $\mathcal L$ the \emph{ambient locus} of $\Delta$. For odd $N$ it is the connected component of the stratum of $(X,\omega)$ that contains $(X,\omega)$. For even $N$ it is the locus of holonomy double covers of the surfaces in the connected component of the stratum of quadratic differentials that contains $(X/\iota,q)$. In both cases $\mathcal M\subset\mathcal L$, and $\mathcal L$ is the component through $(X,\omega)$ of what Delecroix and R\"uth call the ambient stratum of $\Delta$ \cite[\S\S1 and~4]{DelecroixRuth}.

Delecroix and R\"uth proved with the flatsurf software that for every scalene triangle with $N\le58$ the orbit of the unfolding is dense in its ambient stratum, except for the triangles
\begin{equation}\label{eq:list}
\begin{gathered}
\tri12{2k+1}{(2k+4)}\ (k\ge2),\quad \tri1k{k+1}{(2k+2)}\ (k\ge3),\\
\tri2{2k+1}{2k+3}{(4k+6)}\ (k\ge1),\quad \tri147{12},\quad \tri234{9},\quad \tri345{12},\quad \tri357{15},\\
\tri136{10},\quad \tri138{12},\quad \tri14{11}{16},\quad \tri14{15}{20},\quad \tri34{13}{20}
\end{gathered}
\end{equation}
\cite[Theorem~4.1]{DelecroixRuth}, and they conjecture that the list of exceptions in their Theorems~4.1 and~4.2, for triangles and quadrilaterals, is complete \cite[\S4]{DelecroixRuth}. With $k-2$ for $k$, the first family is $\tri12{2k-3}{2k}$, $k\ge4$, as \cite[Theorem~1.1]{P23} writes it; there $\tri1k{k+1}{(2k+2)}$ starts at $k=2$, since $\tri123{6}$, whose unfolding is a torus, has rank one. The three families and the next four triangles of \eqref{eq:list} are lattice triangles, found by Veech, Vorobets, Ward, Kenyon and Smillie, and Hooper \cite{Veech89,VorobetsNote,Vorobets,Ward,KenyonSmillie,Hooper}; $\tri136{10}$ and $\tri138{12}$, found in Delecroix and R\"uth's search and listed by them as of rank one, have rank one \cite[Theorem~1.1]{P23}; and $\tri14{11}{16}$ and $\tri14{15}{20}$ have rank two, their orbit closures being loci found by Eskin, McMullen, Mukamel and Wright \cite[Theorem~1.1]{EMMW}, \cite[Proposition~8.10]{P23}. Delecroix and R\"uth name as partial results \cite[\S4]{DelecroixRuth} Mirzakhani and Wright's infinite family of triangles with dense orbits in components of strata \cite[Theorem~1.4]{MirzakhaniWright}, Larsen, Norton and Zykoski's proof that, outside six families, the triangles with an obtuse angle above $2\pi/3$ are not lattice triangles \cite{LNZ}, and Apisa's determination of the orbit closures of all rational right and isosceles triangles \cite[Theorems~7.6 and~7.7]{Apisa}. Part~I determined the scalene triangles of rank one \cite[Theorem~1.1]{P23} and proved the conjecture for prime $N$ \cite[Theorem~1.2]{P23}. We prove it for triangles; quadrilaterals are not treated here.

\begin{theorem}\label{thm:main}
Let $\Delta$ be a scalene rational triangle that is not in \eqref{eq:list}. Then the $\GL(2,\R)$-orbit closure of its unfolding is its ambient locus.
\end{theorem}

For $N\le58$ it is Delecroix and R\"uth's theorem, and for right triangles it is Apisa's \cite[Theorem~7.6]{Apisa}.

The proof reads the rank of the orbit closure off a set $S$ of characters of $T$, which the rules of Part~I make closed under three operations; \cref{thm:main} asks that $S$ be as large as the ambient locus allows. The new step is a translation: if the triangle has a witness, a unit $x$ with $2x\not\equiv2\pmod N$ for which $T^*$ has holomorphic eigenforms of characters $x$ and $2-x$, one rule gives $H+(x-1)=xH$ when $S$ is a group $H$ of units and every $h+x-1$, $h\in H$, lies in the set $F$ of characters that the ambient locus allows; summing this identity modulo the primes of $N$ shows that $H$ then contains a nontrivial group of units congruent to $1$ modulo a divisor of $N$, at every $N$. The rules alone can stop short on some triangles with an angle $\pi/3$ or $2\pi/3$ and on three families without a witness; there we use the geometry of the unfolding: relative periods at the vertex of an angle $2\pi/3$, and cylinders in explicit models otherwise. Many of the cases are proved in a supplement of $152$ pages, a separate document accompanying this paper, whose sections are numbered S1--S8; \cref{tab:supp} lists what it proves.

The proof is about characters of $T$. For $a\in\Z/N$ let $H^1_a$ be the $\zeta^a$-eigenspace of $T^*$ on $H^1(X;\C)$, let $[m]\in\{0,\dots,N-1\}$ be the residue of an integer $m$, and
\[
\Phi=\bigl\{a\in\Z/N:\ ap_1,ap_2,ap_3\not\equiv0\ \text{and}\ [ap_1]+[ap_2]+[ap_3]=N\bigr\}.
\]
By the dimension formula for cyclic covers \cite[Corollary~6.2]{MirzakhaniWright}, $H^1_a$ is a line if $ap_i\not\equiv0$ for $i=1,2,3$, spanned by a holomorphic form $\omega_a$ when $a\in\Phi$, and is zero otherwise \cite[Lemma~2.1]{P23}. As $T^*V=V$,
\begin{equation}\label{eq:S}
p(V)=\bigoplus_{a\in S}H^1_a,\qquad \operatorname{rank}\mathcal M=\tfrac12\lvert S\rvert,
\end{equation}
for a set $S$ of characters with $\pm1\in S$ \cite[Lemma~2.4]{P23}. Let $F$ be the set of $a\in\Z/N$ with $ap_1,ap_2,ap_3\not\equiv0$, and odd if $N$ is even. Then $S\subset F$; for even $N$ this holds because $V$ lies in the $(-1)$-eigenspace of $\iota^*$ \cite[Corollary~6.3]{P23}. The ambient locus has rank $\lvert F\rvert/2$, so the next theorem says that $\mathcal M$ has the rank of $\mathcal L$.

\begin{theorem}\label{thm:chars}
Let $N>58$ and let $\Delta$ be a scalene rational triangle that is not in \eqref{eq:list}. Then $S=F$.
\end{theorem}

For odd $N$ this says $p(V)=H^1(X;\C)$, so $\mathcal M$ is a connected component of a stratum or the hyperelliptic locus in one, by Mirzakhani and Wright \cite[Theorem~1.1]{MirzakhaniWright}; their Lemma~6.7 excludes the second, as $N$ is odd and the angles are distinct. For even $N$, \cref{thm:full} below gives $\mathcal M=\mathcal L$. So \cref{thm:chars} proves \cref{thm:main} for $N>58$. With Part~I it decides, for all but one scalene triangle, whether the orbit is dense in its ambient locus.

\begin{corollary}\label{cor:exact}
Let $\Delta$ be a scalene rational triangle other than $\tri34{13}{20}$. The orbit closure of its unfolding is its ambient locus if and only if $\Delta$ is not in \eqref{eq:list}.
\end{corollary}

Indeed, for the triangles of \eqref{eq:list} other than $\tri34{13}{20}$, $\lvert S\rvert$ is $2$ or $4$ by the results of Part~I quoted above, while $\lvert F\rvert\ge\varphi(N)\ge4$, and $\lvert F\rvert=8$ for $\tri14{11}{16}$ and $\tri14{15}{20}$. For $\tri34{13}{20}$ the ambient locus is $\widetilde{\mathcal Q}_4(11,1)$, of dimension~$8$; Delecroix and R\"uth prove that $\mathcal M$ has dimension at least $4$ and conjecture that it has dimension $4$ and field of definition $\Q(\sqrt5)$ \cite[Theorem~1.2 and Conjecture~1.1]{DelecroixRuth}, and Delecroix announces a positive answer to this conjecture, from joint work with Kai Fu \cite[pp.~48--49]{DelecroixHab}; his slides of June 2025, on joint work with K.~Fu and B.~Zykoski, list this orbit closure with dimension~$4$, rank~$2$ and field of definition $\Q(\sqrt5)$ \cite[slide~12]{DelecroixJHH80}. With Apisa's Theorems~7.6 and~7.7 \cite{Apisa}, this leaves $\tri34{13}{20}$ as the only rational triangle whose orbit closure is not known.

For the finite blocking problem, \cref{thm:main} gives that two finitely blocked points of a scalene triangle not in \eqref{eq:list}, other than $\tri123{6}$, are the same vertex (\cref{cor:blocking}).

\subsection{Closed sets and witnesses}\label{ssec:idea}

Part~I proves three rules for $S$ \cite[Lemma~3.4 and Theorem~1.5]{P23}. We call a set $C\subset F$ \emph{closed} if
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{it:neg} $C=-C$;
\item\label{it:unit} for every unit $u$ modulo $N$, if $C\cap uC\ne\emptyset$, then $uC=C$;
\item\label{it:rule} for every unit $u$, every $a\in uC\cap\Phi$ and every $a'\in C$, if $b=1-a-a'$ lies in $\Phi$, then $b\in uC$.
\end{enumerate}
So $S$ is a closed set containing $1$. Rule~\labelcref{it:rule} with $u=a=x$ and $a'=-1$ puts $2-x$ in $xS$ for every unit $x$ with $x,2-x\in\Phi$. Such an $x$ with $2x\not\equiv2$ is a \emph{witness} \cite[\S1.1]{P23}, and for a witness this is Mirzakhani and Wright's criterion for rank at least two \cite[Theorem~7.5]{MirzakhaniWright}.

Let $G=(\Z/N)^\times$ and, for $m\mid N$, $K_m=\{u\in G:\ u\equiv1\pmod m\}$ and $H_m=\{u\in G:\ u\equiv\pm1\pmod m\}$. For a closed set $C\ni1$, rule~\labelcref{it:unit} makes the \emph{unit part} $H=C\cap G$ a subgroup of $G$ containing $-1$, and the elements $a$ of $C$ with $\gcd(a,N)=d$, if there are any, form one orbit $Ha$, which forces $K_{N/d}\subset H$. We call the least $m\mid N$ with $K_m\subset H$ the \emph{conductor} of $H$. It divides $N'$, where $N'=N/2$ if $N\equiv2\pmod4$ and $N'=N$ otherwise, and if it equals $N'$, then $C=H$ (\cref{lem:conductor}). The subgroup containing $-1$, the groups $K_{N/d}$ and the pairs $x,2-x$ go back to Mirzakhani and Wright \cite[Lemmas~7.6, 7.12 and~7.13]{MirzakhaniWright}. Their criterion for full rank \cite[Theorem~7.14]{MirzakhaniWright} asks for every unit in $S$ and for every class of non-units to be linked to the units by such pairs; with rule~\labelcref{it:rule}, the first alone gives $S=F$ once $N>30$ (\cref{thm:units} below).

For $N>58$ off \eqref{eq:list}, $\mathcal M$ has rank at least two \cite[Theorem~1.1]{P23}, so $\lvert S\rvert\ge4$, and then the unit part of $S$ is not $\{\pm1\}$ (\cref{lem:conductor}). If it has conductor $1$, it is $G$, and $S=F$ by \cref{thm:units}. So \cref{thm:chars} asks to show that the conductor is $1$, and the main step is to exclude $N'$. A witness does this, at every $N$.

\begin{theorem}\label{thm:witness}
Let $\Delta$ be a scalene rational triangle that has a witness. Then the unit part of every closed set containing $1$ contains $K_f$ for some $f\mid N$ with $K_f\ne\{1\}$; equivalently, its conductor is a proper divisor of $N'$.
\end{theorem}

The idea is a translation. Let $C\ni1$ be closed with unit part $H$ of conductor $N'$, so that $C=H$, and let $x$ be a witness and $d=x-1$. Rule~\labelcref{it:rule} with $u=a=x$ and $a'=-1$ puts $2-x$ in $xH$; so $2-x$ is a unit, and $\rho=(2-x)/x$ lies in $H$, with $\rho\ne1$ as $2x\not\equiv2$. Let $h\in H$ with $h+d\in F$. One of $\pm(h+d)$ lies in $\Phi$, and rule~\labelcref{it:rule} with $(u,a,a')=(x,x,h)$, where $b=-(h+d)$, or with $(u,a,a')=(2-x,2-x,-h)$, where $b=h+d$, puts $b$ in $xH$ or in $(2-x)H=xH$, so $h+d\in xH$ as $-1\in H$. If $h+d\in F$ for every $h\in H$, the injective map $h\mapsto(h+d)/x$ of $H$ to itself therefore gives
\begin{equation}\label{eq:translate}
H+(x-1)=xH .
\end{equation}
Reduce \eqref{eq:translate} modulo an odd prime $\ell\mid N$ and sum over the image $\bar H$ of $H$ in $(\Z/\ell)^\times$. The elements of $\bar H$ cancel in pairs $\pm h$, so $\lvert \bar H\rvert(x-1)\equiv0$, and $\ell\mid x-1$. Hence $\rho\equiv1$ modulo every odd prime of $N$, and modulo $4$ when $4\mid N$, as $x$ is then odd. Every subgroup of the group of units $\equiv1$ modulo these numbers is some $K_f$, since that group is a product of cyclic groups of coprime prime-power orders, one for each prime of $N$. So $\langle\rho\rangle=K_f\ne\{1\}$ lies in $H$, and the conductor $N'$ of $H$ divides $f$; but $K_f=\{1\}$ for $f=N'$ and $f=N$, a contradiction. If $(h+d)p_i\equiv0$ for some $h\in H$ and some $i$, the map $h\mapsto(h+d)/x$ still sends the other elements of $H$ into $H$. The exceptional $h$ then form one coset of a subgroup of $H$ when $N$ is even, and at most three cosets when $N$ is odd; sums of powers of degree at most three modulo the primes involved, and the translations of the groups $H\cap K_m$ that the map induces, still give a non-trivial $K_f$ in $H$ (\cref{ssec:witness}).

Triangles without a witness have been classified: the acute and right ones in Part~I \cite[Theorem~1.7 and Proposition~10.1]{P23}, the obtuse ones with obtuse angle at most $2\pi/3$ in \cite[Theorem~4.1(a)]{P21}, and those with a larger obtuse angle by Larsen, Norton and Zykoski \cite[Theorem~4.1]{LNZ}. For $N>58$ and off \eqref{eq:list}, the scalene ones without an angle $2\pi/3$ lie in ten families (\cref{sec:witness-free}), such as $\tri1{(N-d)/2-1}{(N+d)/2}N$ with $d\mid N$ and $N/d\ge5$ odd. On most of them rule~\labelcref{it:rule} with $a'\ne-1$ excludes the conductor $N'$; on the others we show $S=F$ directly (\cref{sec:families}).

A conductor $c$ with $1<c<N'$ is excluded by counting holomorphic units in the classes modulo $c$ and by explicit pairs on which rule~\labelcref{it:rule} acts (\cref{sec:conductors}), except that when $12\mid c$ the unit part may contain $H_{12}=\{u\in G:\ u\equiv\pm1\pmod{12}\}$; for $N>58$, a closed set whose unit part contains $H_{12}$ is $F$ unless $\Delta$ has an angle $\pi/3$ or $2\pi/3$ (\cref{sec:witness-free}).

The rules alone do not always suffice. If $12\mid N$ and $\Delta$ has an angle $\pi/3$ or $2\pi/3$, the set of $a\in F$ with $a\equiv\pm1\pmod{12}$ is closed and is not $F$ (\cref{sec:setting}), and on the three families $\Gamma_1=\tri1{N/2-2}{N/2+1}N$ with $4\mid N$, $\Gamma_2=\tri2{N/4-1}{3N/4-1}N$ with $8\mid N$ and $\Gamma_4=\tri4{N/4-2}{3N/4-2}N$ with $N\equiv4\pmod8$ the group $\{\pm1,\pm(1+N/2)\}$ is closed. There we use the geometry of the unfolding. For an angle $2\pi/3$ we use relative periods (\cref{thm:relative}) at the vertex of that angle. For an angle $\pi/3$ we use cylinders: if the units in $S$ were exactly those $\equiv\pm1\pmod{12}$, the ratios of the circumferences of $\mathcal M$-parallel cylinders would lie in $\Q(\sqrt3)$, and Wright's cylinder deformation theorem \cite{WrightCyl} would give some of them a negative conjugate; we find cylinders that admit no such partner (\cref{sec:sixty}). The triangles of these three families have explicit cylinder decompositions that give $\mathcal M$ the rank of $\mathcal L$ (\cref{sec:families}).

\subsection{Two tools}\label{ssec:tools}

Two tools hold well beyond the range of \cref{thm:chars}, and we state them in that generality. The first completes a closed set once it has all units.

\begin{theorem}\label{thm:units}
Let $\Delta$ be a rational triangle, isosceles or not, with $N>30$, and let $C$ be a set with $G\subset C\subset F$ that satisfies rules~\labelcref{it:unit} and~\labelcref{it:rule}. Then $C=F$.
\end{theorem}

For $N\le30$ the conclusion fails on exactly eleven triangles, at $N=12$, $18$, $24$ and $30$, where the characters $a$ with $\gcd(a,N)=3$ can be missing (\cref{sec:setting}). Once $C\supset G$, rule~\labelcref{it:rule} is needed only with $u=1$, and the theorem is a statement about the divisors of $N$ and the holomorphic characters in each class.

The second is a rule for relative periods. Let $Z=\ker p$ and $Z_c$ its $\zeta^c$-eigenspace. For $c\not\equiv0$, $Z_c$ is a line if $c$ is a multiple of $N/\gcd(p_i,N)$ for a vertex $i$ whose preimages are zeros of $\omega$, and zero otherwise \cite[Lemma~2.2]{P23}.

\begin{theorem}\label{thm:relative}
Let $\Delta$ be scalene, $\Delta\ne\tri123{6}$, let $u$ be a unit, $x\in uS\cap\Phi$ and $a\in S$, and suppose that $c=a+x-1$ is not $0$ and that $Z_c\ne0$. Then $Z_{u^{-1}c}\subset V$.
\end{theorem}

The proof follows that of the rule of Part~I \cite[Theorem~1.5]{P23}, with relative classes in place of absolute ones. The form $\omega_x$ extends to a family of holomorphic forms on the surfaces of $\mathcal M$ near $(X,\omega)$ whose absolute classes stay in the Galois conjugate $\sigma_u(p(V))$, and by Filip's splitting theorem \cite[Theorem~4.2]{FilipSplitting} their relative classes then stay in $\sigma_u(V)$. If $Z_{u^{-1}c}\not\subset V$, a form of character $-c$ with simple poles at the zeros above vertex $i$ is orthogonal to $\sigma_u(V)$, and differentiating its pairing with the family along $V$ contradicts Kahn and Wright's derivative formula \cite[Theorem~1.1]{KahnWright}, in the form \cite[Lemma~3.1]{P23}. Applied with $u=1$, once $S=F$, to every odd $c$ with $Z_c\ne0$, it gives:

\begin{theorem}\label{thm:full}
Let $N$ be even and $\Delta$ scalene, $\Delta\ne\tri123{6}$. If $\operatorname{rank}\mathcal M=\operatorname{rank}\mathcal L$, then $\mathcal M=\mathcal L$.
\end{theorem}

\begin{remark}\label{rem:questionA}
Mirzakhani and Wright asked whether every affine invariant submanifold of such a locus of double covers that has the rank of the locus is the whole locus \cite[\S1, Question~(A)]{MirzakhaniWright}. As they note, the answer is negative in general, by the work of Eskin, McMullen, Mukamel and Wright \cite{EMMW}; \cref{thm:full} answers it for the orbit closures of unfoldings of scalene triangles. When $\operatorname{rank}\mathcal L\ge g/2+1$, with $g$ the genus of $X$, \cref{thm:full} also follows from Apisa and Wright's classification \cite[Theorem~1.1]{ApisaWrightHigh}: $\mathcal M$ is then a connected component of a stratum, and $\mathcal M\subset\mathcal L$ gives $\mathcal M=\mathcal L$, or the locus of all holonomy double covers of the surfaces in a stratum of quadratic differentials, which is that of $(X/\iota,q)$ because the covering involution is $\iota$ \cite[Theorem~6.2]{P23}.
\end{remark}

\subsection{The proof}\label{ssec:steps}

Let $N>58$ and let $\Delta$ be scalene and not in \eqref{eq:list}. We prove \cref{thm:chars} in the first of the following cases that applies.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{$N$ is prime.} This is \cite[Theorem~1.2]{P23}.
\item \emph{An angle $2\pi/3$.} Then $\Delta=\tri p{N/3-p}{2N/3}N$. The lines $Z_c$ above the vertex $2N/3$ are those with $c$ a non-zero multiple of $3$. \Cref{thm:relative} puts some of them in $V$, the derivative formula turns each of these into a further rule for $S$, and with \labelcref{it:neg}--\labelcref{it:rule} these rules force $S=F$ (\cref{sec:families}).
\item \emph{$12\mid N$ and an angle $\pi/3$.} Cylinders put every unit in $S$ (\cref{sec:sixty}), and $S=F$ by \cref{thm:units}.
\item \emph{The families $\Gamma_1$, $\Gamma_2$, $\Gamma_4$.} Cylinder decompositions give $S=F$ (\cref{ssec:three}).
\item \emph{$N=2^j$, $2P$ or $3P$ with $P$ prime.} Every closed set containing $1$ with at least four elements is $F$ (\cref{sec:conductors}).
\item \emph{$N\le400$.} We find that every closed set containing $1$ with at least four elements is $F$ (\cref{sec:small}).
\item \emph{$N>400$.} Let $H$ be the unit part of $S$ and $c$ its conductor; $H\ne\{\pm1\}$, as $\lvert S\rvert\ge4$. If $\Delta$ has a witness, $c\ne N'$ by \cref{thm:witness}. If not, $\Delta$ is in one of the families of \cref{sec:witness-free}; on each, $c\ne N'$ or $S=F$ (\cref{sec:families}), apart from sixteen triangles with $N\le2{,}000$, on which we find that no subgroup $H\ne\{\pm1\}$ of conductor $N'$ is closed (\cref{sec:small}). If $1<c<N'$, then $12\mid c$ and $H\supset H_{12}$ (\cref{sec:conductors}), and then $S=F$ (\cref{sec:witness-free}). Otherwise $c=1$, $H=G$, and $S=F$ by \cref{thm:units}.
\end{enumerate}
For $N\le58$, \cref{sec:small} proves \cref{thm:main} again, to show what the rules reach on their own: with the classification of rank one in Part~I they settle $3{,}896$ of the $4{,}019$ scalene triangles off \eqref{eq:list}, cylinder deformations $120$ more and families of cyclic covers two; the one left, $\tri123{6}$, unfolds to a flat torus.

\Cref{sec:setting} sets up the characters and the ambient locus, proves \cref{thm:units,thm:relative,thm:full} and describes closed sets. \Cref{sec:reduction} proves \cref{thm:witness}, \cref{sec:witness-free} lists the triangles without a witness, and \cref{sec:conductors} treats the smaller conductors and the denominators $2^j$, $2P$ and $3P$. \Cref{sec:families,sec:sixty} use the geometry of the unfolding, and \cref{sec:small} treats the small denominators and completes the proofs. \Cref{sec:billiards} draws the consequence for billiards. The remaining cases of \cref{sec:conductors,sec:families,sec:sixty} and the denominators $N\le58$ are proved in the supplement, at the places listed in \cref{tab:supp}.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{9.6cm}l@{}}
\toprule
statement & section\\\midrule
\cref{prop:comp-twelve}\ref{it:c12-values}, the list of $B^\sharp$ & \S S8\\
\cref{thm:D2} & \S S7.2\\
\cref{thm:D3-large} & \S\S S7.3--S7.6\\
\cref{prop:pow2} & \S S1.1\\
\cref{prop:2P} & \S S1.2\\
\cref{prop:3P} & \S S1.3\\
\cref{thm:growth} & \S S2\\
\cref{thm:Gamma2} & \S S3.1\\
\cref{thm:Gamma4} & \S S3.2\\
\cref{thm:B-shape,thm:s12} & \S S4.8\\
\cref{thm:doubling} & \S S4.2\\
\cref{thm:theta} & \S S4.3\\
\cref{thm:Ad-dense,thm:A1-dense} & \S S4.4\\
\cref{thm:B-family} & \S\S S4.5--S4.7\\
\cref{prop:sixty-test} & \S S5.1\\
\cref{prop:sixty-p3} & \S S5.2\\
\cref{prop:sixty-V,prop:sixty-VK} & \S S5.3\\
\cref{prop:sixty-types} & \S\S S5.4, S5.7\\
\cref{prop:sixty-low} & \S S5.6\\
\cref{prop:sixty-H}\ref{it:sxH-c} at $N=12q$ and $24q$ & \S S5.8\\
two steps of \cref{ssec:sixty-plan} & \S\S S5.2, S5.5\\
\cref{thm:upto58} & \S S6\\\bottomrule
\end{tabular}
\caption{The statements proved in the supplement, with its sections.}\label{tab:supp}
\end{table}

\subsection{Computations}\label{ssec:computations}

Finite computations enter the proofs: the closed sets for $58<N\le400$, the sixteen triangles of case~(7), the finite part of \cref{thm:units}, finite ranges inside some arguments of \cref{sec:conductors,sec:families,sec:sixty}, and the triangles with $N\le58$. Each fact is stated where it is used. The programs are in C, Python and Sage. They compute with integers, rationals and exact arithmetic in cyclotomic fields; where a decision depends on the sign of a real number, it is made in ball arithmetic \cite{Arb} or in fixed-point arithmetic with a proved error bound, and the linear programs are solved exactly over~$\Q$. For the cylinders we follow Delecroix and R\"uth's procedure for bounding orbit closures from below \cite[\S3]{DelecroixRuth}, with the flatsurf software \cite{flatsurf,libflatsurf} in Sage, and compute in the number field of each surface. The programs, their output and instructions for rerunning them are deposited \cite{Record}.

\section{The setting}\label{sec:setting}

This section proves \cref{thm:units,thm:relative,thm:full} and collects what the later sections use: the elementary structure of closed sets, a rule for relative characters, and two lemmas, one on cylinders and one on residues, that the arguments by cases apply many times. We keep the notation of Part~I \cite[\S2]{P23}.

\subsection{Notation}\label{ssec:notation}

Let $\Delta=\tri{p_1}{p_2}{p_3}N$, with vertex $i$ of angle $p_i\pi/N$, and $g_i=\gcd(p_i,N)$; the $g_i$ are pairwise coprime. For a real $t$, $\{t\}$ is its fractional part. Above vertex $i$ the unfolding has $g_i$ points, of cone angle $2\pi p_i/g_i$, which form one orbit of $T$; $I$ is the set of vertices with $p_i\nmid N$, $\Sigma_i$ the set of points above $i\in I$, and $\Sigma=\bigcup_{i\in I}\Sigma_i$ the zero set of $\omega$ \cite[\S2.1]{P23}. For $\ell\in\Z/N$, $H^1(X,\Sigma)_\ell$ is the $\zeta^\ell$-eigenspace of $T^*$ on $H^1(X,\Sigma;\C)$. By Lemmas~2.1 and~2.2 of Part~I:
\begin{itemize}
\item if $ap_i\not\equiv0$ for $i=1,2,3$, then $H^1_a$ is a line, exactly one of $a$ and $-a$ lies in $\Phi$, $\Phi\cup-\Phi$ is the set of such $a$, and every unit lies in it; for $a\in\Phi$ the line is spanned by a holomorphic form $\omega_a=y^ax^{-i_a}(x-1)^{-j_a}\,dx$, with integers $i_a,j_a$, that vanishes to order $[ap_i]/g_i-1$ at each point above vertex $i$, and $\omega_1=\omega$;
\item if $a\not\equiv0$ and $ap_i\equiv0$ for some $i$, then this $i$ is unique and $H^1_a=0$; also $H^1_0=0$;
\item for $c\not\equiv0$, $Z_c$ is a line if $(N/g_i)\mid c$ for some $i\in I$, the \emph{vertex} of $c$, which is then unique, and $Z_c=0$ otherwise; $Z_c$ is spanned by $\delta e_{i,c}$, where $e_{i,c}$ is the function on $\Sigma$ equal to $\zeta^{ck}$ at $T^kz_i$ for a fixed $z_i\in\Sigma_i$ and to $0$ off $\Sigma_i$; and $H^1(X,\Sigma)_a$ maps isomorphically onto $H^1_a$ for $a\in\Phi\cup-\Phi$.
\end{itemize}
So at odd $N$, $F=\Phi\cup-\Phi$; at even $N$, $F$ is the set of odd elements of $\Phi\cup-\Phi$. We call a character $a$ \emph{generic} if $a\in\Phi\cup-\Phi$ (then $H^1_a$ is a line) and \emph{holomorphic} if $a\in\Phi$. Let $R$ be the set of $c\not\equiv0$ with $Z_c\ne0$. For $c\in R$ with vertex $i$ we have $cp_i\equiv0$, so $c\notin\Phi\cup-\Phi$, and $H^1(X,\Sigma)_c=Z_c$.

Near $(X,\omega)$, in period coordinates, $\mathcal M$ is a single linear subspace: there are a ball $U$ about $[\omega]$ and $V=T_{(X,\omega)}\mathcal M$ with $\mathcal M\cap U=V\cap U$ \cite[\S2.3]{P23}. By Lemma~2.4 of Part~I, $V=\bigoplus_\ell V_\ell$ with $V_\ell=V\cap H^1(X,\Sigma)_\ell$, and $V_a=H^1(X,\Sigma)_a$ for $a\in S$. We write $\langle\cdot,\cdot\rangle$ for the perfect pairing between $H^1(X,\Sigma;\C)$ and $H^1(X\setminus\Sigma;\C)$ given by $\langle[\nu],[\theta]\rangle=\int_X\nu\wedge\theta$; it is $T$-invariant, so it pairs $H^1(X,\Sigma)_\ell$ with the $\zeta^{\ell'}$-eigenspace $H^1(X\setminus\Sigma)_{\ell'}$ to zero unless $\ell+\ell'\equiv0$, and $\langle\delta f,[\theta]\rangle=-2\pi i\sum_{z\in\Sigma}f(z)\operatorname{Res}_z\theta$ for a meromorphic form $\theta$ holomorphic on $X\setminus\Sigma$ \cite[\S3.1]{P23}.

The rules do not leave $F$: in rule~\labelcref{it:rule}, $b\in\Phi$, and at even $N$ the characters $a$ and $a'$ are odd, so $b$ is odd. So $F$ is closed, an intersection of closed sets is closed, and every subset of $F$ lies in a smallest closed set, its \emph{closure}. For scalene $\Delta\ne\tri123{6}$, whose unfolding has genus at least two \cite[\S2]{P23}, Lemma~3.4 and Theorem~1.5 of Part~I, and its Corollary~6.3 at even $N$, show that $S$ is closed and contains the closure of $\{1\}$.

\begin{lemma}\label{lem:blind}
The set $\{\pm1\}$ is closed if and only if $\Delta$ has no witness.
\end{lemma}

\begin{proof}
Rules~\labelcref{it:neg} and~\labelcref{it:unit} hold for $\{\pm1\}$. In rule~\labelcref{it:rule}, $a\in u\{\pm1\}$ means $a=\pm u$, so $u\{\pm1\}=\{\pm a\}$; for $a'=1$, $b=-a$ lies in it, and for $a'=-1$, $b=2-a$ lies in it if and only if $2a\equiv2$, as $2-a\equiv-a$ would give $N\mid2$. So the rule fails exactly when some unit $a$ has $a,2-a\in\Phi$ and $2a\not\equiv2$.
\end{proof}

\subsection{The ambient locus}\label{ssec:ambient}

Let $N$ be even and $\Delta$ scalene, $\Delta\ne\tri123{6}$. By Theorem~6.2 of Part~I, $\iota$ is the only automorphism of $X$ with $\iota^*\omega=-\omega$, and by its Corollary~6.3, $V\subset E^-$, where
\[
E^-=\{v\in H^1(X,\Sigma;\C):\ \iota^*v=-v\}=\bigoplus_{\ell\ \text{odd}}H^1(X,\Sigma)_\ell ,
\]
as $\iota^*$ acts on $H^1(X,\Sigma)_\ell$ by $\zeta^{\ell N/2}=(-1)^\ell$. For odd $\ell$, $H^1(X,\Sigma)_\ell$ is the line over $H^1_\ell$ if $\ell\in F$ and is $Z_\ell$ otherwise, so
\begin{equation}\label{eq:Eminus}
E^-=\bigoplus_{a\in F}H^1(X,\Sigma)_a\ \oplus\bigoplus_{c\in R\ \text{odd}}Z_c,\qquad p(E^-)=\bigoplus_{a\in F}H^1_a .
\end{equation}

Let $\mathcal Q$ be the component of the stratum of quadratic differentials that contains $(X/\iota,q)$, so that $\mathcal L=\widetilde{\mathcal Q}$ is the locus of holonomy double covers of its surfaces, an affine invariant submanifold \cite[\S1]{ApisaWrightMarked}. The fixed points of $\iota$ off $\Sigma$ lie over the poles of $q$ and are regular points of $\omega$, unmarked on $X$. The double cover of the image of $(X/\iota,q)$ under $g\in\GL(2,\R)$ is $g(X,\omega)$, so $\mathcal M\subset\mathcal L$. Lanneau's chart \cite[\S1.1.1]{Lanneau} identifies a neighborhood of $(X/\iota,q)$ in $\mathcal Q$, by the double-cover map, with an open subset of the $(-1)$-eigenspace of $\iota^*$ in the cohomology of $X$ relative to the preimages of all zeros and poles of $q$. The preimage of a pole is one point $z$ fixed by $\iota$, and forgetting it removes the class $\delta1_z$, which is $\iota$-invariant; so the $(-1)$-eigenspaces agree, and the chart is a linear isomorphism onto an open subset of~$E^-$.

Near $(X,\omega)$ the locus $\mathcal L$ is this one sheet. Let $(Y,\omega_Y)$ be a surface of $\mathcal L$ close to $(X,\omega)$ and $j$ an involution of $Y$ with $j^*\omega_Y=-\omega_Y$. It permutes the zeros, so in the period chart at $(X,\omega)$ it is a mapping class of $(X,\Sigma)$ that fixes $(Y,\omega_Y)$. The mapping class group acts properly discontinuously on Teichm\"uller space \cite[\S12.3]{FarbMargalit}, so for $(Y,\omega_Y)$ close enough to $(X,\omega)$ this class also fixes $X$, and it is the class of an automorphism $h$ of $X$. Its action on $H^1(X,\Sigma;\C)$ negates the periods of $\omega_Y$. As $X$ has genus at least two (\cref{ssec:notation}), it has finitely many automorphisms, and each one whose action does not negate $[\omega]$ has a closed $(-1)$-eigenspace missing $[\omega]$. So for $(Y,\omega_Y)$ close enough to $(X,\omega)$ the action of $h$ negates $[\omega]$. A holomorphic form is determined by its periods, so $h^*\omega=-\omega$, and $h=\iota$ by \cite[Theorem~6.2]{P23}. So the periods of $\omega_Y$ lie in $E^-$. Hence $T_{(X,\omega)}\mathcal L=E^-$, and by \eqref{eq:Eminus} $\operatorname{rank}\mathcal L=\tfrac12\dim p(E^-)=\lvert F\rvert/2$.

\begin{lemma}\label{lem:fulldim}
Let $N$ be even and $\Delta$ scalene, $\Delta\ne\tri123{6}$. If $V=E^-$, then $\mathcal M=\mathcal L$.
\end{lemma}

\begin{proof}
Let $f\colon\mathcal Q\to\mathcal L$ be the double-cover map and $B$ the set of $y\in\mathcal Q$ such that $f$ maps a neighborhood of $y$ into $\mathcal M$. It is open, and it contains $(X/\iota,q)$, since near $(X,\omega)$ both $\mathcal M$ and the image of Lanneau's chart are $E^-\cap U$. It is closed: let $y_n\in B$ tend to $y$. As $\mathcal M$ is closed, $f(y)\in\mathcal M$, and near $f(y)$ the set $\mathcal M$ is a finite union of linear subspaces through $f(y)$ in period coordinates \cite{EskinMirzakhani,EMM} (read at a lift if $f(y)$ is an orbifold point, as in \cite[\S2.3]{P23}). Take a connected neighborhood $W$ of $y$ on which $f$ is a linear chart and whose image lies in the domain of that description. For large $n$, $f(W)\cap\mathcal M$ contains a non-empty open subset of $f(W)$; by Baire one of the subspaces contains a non-empty open subset of the affine image $f(W)$, hence all of $f(W)$, and $y\in B$. As $\mathcal Q$ is connected, $B=\mathcal Q$, so $\mathcal L=f(\mathcal Q)\subset\mathcal M\subset\mathcal L$.
\end{proof}

\subsection{Relative periods}\label{ssec:relative}

We use Filip's splitting theorem \cite[Theorem~4.2]{FilipSplitting} in the following form. Wright's decomposition \cite[Theorem~1.5]{WrightField} of the flat bundle $H^1$ over $\mathcal M$ has, for each embedding $\rho$ of the field of definition $k(\mathcal M)$, a summand $V_\rho=\sigma(V_{\mathrm{Id}})$, where $\sigma$ is any automorphism of $\C$ extending $\rho$, acting on cohomology through the coefficients, and $V_{\mathrm{Id}}$ has fiber $p(V)$ at $(X,\omega)$ \cite[\S2.4]{P23}. Filip's theorem, stated for every embedding, says that the relative class of a holomorphic form whose absolute class lies in the fiber of $V_\rho$ lies in the fiber of the conjugate $\sigma(T\mathcal M)$ of the tangent bundle. On $\mathcal M\cap U=V\cap U$ the tangent space is the constant subspace $V$, so there the fiber of $\sigma(T\mathcal M)$ is $\sigma(V)$. For a unit $u$, Lemma~2.5 of Part~I gives $\sigma_u(p(V))=\bigoplus_{a\in uS}H^1_a$, the fiber of the summand with $\rho=\sigma_u|_{k(\mathcal M)}$, where $\sigma_u(\zeta)=\zeta^u$.

\begin{proof}[Proof of \cref{thm:relative}]
The proof of the rule of Part~I \cite[Theorem~1.5]{P23} differentiates the absolute class of a holomorphic form that stays in $\sigma_u(p(V))$; we differentiate its relative class, which by Filip's theorem stays in $\sigma_u(V)$, against a form with simple poles.

As $T^*$ and $p$ are defined over $\Q$, $\sigma_u$ maps $H^1(X,\Sigma)_\ell$ onto $H^1(X,\Sigma)_{u\ell}$ and $Z_\ell$ onto $Z_{u\ell}$. Let $V^u=\sigma_u(V)$; then $V^u_c=\sigma_u(V_{u^{-1}c})$. Here $c\in R$, and $u^{-1}c\in R$ with the same vertex $i_0$, so $H^1(X,\Sigma)_{u^{-1}c}=Z_{u^{-1}c}$ is a line, and $V^u_c=0$ unless $Z_{u^{-1}c}\subset V$. Suppose that $Z_{u^{-1}c}\not\subset V$. Then $V^u_c=0$, and every class of $H^1(X\setminus\Sigma)_{-c}$ vanishes on $V^u=\bigoplus_\ell V^u_\ell$.

For $j=1,2,3$ let $t_j=0$ if $j=i_0$ and $t_j=\{-cp_j/N\}$ otherwise. Since $cp_{i_0}\equiv0$ and $cp_j\not\equiv0$ for $j\ne i_0$, the two non-zero $t_j$ have sum $1$, so $t_1+t_2+t_3=1$, and we may choose integers $k,l$ with $k-cp_1/N+1=t_1$ and $l-cp_2/N+1=t_2$. Let
\[
\eta=y^{-c}x^k(x-1)^l\,dx .
\]
At a point above vertex $j$ it vanishes to order $(N/g_j)t_j-1$ (above $\infty$ the exponent is fixed by the sum $t_1+t_2+t_3=1$), which is $-1$ for $j=i_0$ and $[-cp_j]/g_j-1\ge0$ otherwise. So $\eta$ is holomorphic on $X\setminus\Sigma$, has simple poles at the points of $\Sigma_{i_0}$, and $[\eta]\in H^1(X\setminus\Sigma)_{-c}$.

As $x\in uS\cap\Phi$, the fiber of $V_\rho\cap H^{1,0}$ at $[\omega]$ contains $\omega_x$; let $\alpha_\varpi$, $\varpi\in V\cap U$, be a holomorphic section through $\omega_x$ of the bundle $V_\rho\cap H^{1,0}(X_\varpi)$, which is $C^1$ along every path $[\omega]+tv$, $v\in V$, as forms on the fixed surface \cite[proof of Lemma~3.5]{P23}. By Filip's theorem $[\alpha_\varpi]_{\mathrm{rel}}\in V^u$, so $\langle[\alpha_\varpi]_{\mathrm{rel}},[\eta]\rangle=0$ on $V\cap U$. Let $v\ne0$ in $V_a$, a line as $a\in S$. Differentiating along $v$ and applying the derivative formula \cite[Lemma~3.1]{P23}, which allows simple poles,
\[
0=\bigl\langle\partial_v[\alpha_\varpi]_{\mathrm{rel}},[\eta]\bigr\rangle=\bigl\langle v,[\Theta]\bigr\rangle,\qquad \Theta=\omega_x\eta/\omega=y^{x-1-c}x^{k'}(x-1)^{l'}\,dx
\]
for some integers $k',l'$. The form $\Theta$ is holomorphic off $\Sigma$, and $x-1-c\equiv-a$ with $a\in\Phi\cup-\Phi$, so its class in $H^1(X\setminus\Sigma)_{-a}$ is not zero \cite[Lemma~3.2]{P23}. This eigenspace is a line \cite[proof of Lemma~3.3]{P23}, as is $V_a=H^1(X,\Sigma)_a$, and the pairing between them is perfect; so $\langle v,[\Theta]\rangle\ne0$, a contradiction.
\end{proof}

With $u=1$ and $c$ odd the hypotheses of \cref{thm:relative} can be met whenever $S=F$:

\begin{lemma}\label{lem:H-arith}
Let $N$ be even, $c\in R$ odd with vertex $i_0$, and $m=N/g_{i_0}$. Then $m\ge3$ is odd, an odd $a$ lies in $\Phi\cup-\Phi$ if and only if $m\nmid a$, and there is an odd $b\in\Phi$ with $m\nmid b$ and $m\nmid c+1-b$.
\end{lemma}

\begin{proof}
For odd $a$ and any $j$, $ap_j\equiv0$ if and only if $(N/g_j)\mid a$, which needs $N/g_j$ odd, that is, $g_j$ divisible by the $2$-part of $N$; this holds for at most one $j$, as the $g_j$ are coprime, and holds for $i_0$, as $(N/g_{i_0})\mid c$. So $m$ is odd, $m\ne1$ as $g_{i_0}\le p_{i_0}<N$, and an odd $a$ lies in $\Phi\cup-\Phi$ if and only if $m\nmid a$. For odd $b$, $m\mid c+1-b$ if and only if $b\equiv1\pmod{2m}$.

If $m\ge5$, one of $\pm3$ lies in $\Phi$, and neither is divisible by $m$ or $\equiv1\pmod{2m}$. Let $m=3$. The points above $i_0$ are zeros, so $p_{i_0}\ge2g_{i_0}=2N/3$, and $p_{i_0}=2N/3$; let $p+q=N/3$ be the other two numerators. Every $b\equiv5\pmod6$ is odd and prime to $3$, has $[bp_{i_0}]=N/3$ and $b\not\equiv1\pmod6$, and lies in $\Phi$ if and only if $[bp]+[bq]=2N/3$ rather than $5N/3$, which holds if $[bp]<2N/3$. As $b$ runs over the class of $5$ modulo $6$, $bp$ runs over a coset of the subgroup generated by $D=\gcd(6p,N)$, which has an element in $(0,D]$. As $\gcd(p,N)$ is prime to $g_{i_0}=N/3$, it divides $3$, so $D\le18<2N/3$ once $N\ge30$. For $N<30$ the scalene triangles with even $N$ and a numerator $2N/3$ are $\tri138{12}$, $\tri15{12}{18}$, $\tri17{16}{24}$ and $\tri35{16}{24}$, and $b=5$ lies in $\Phi$ on each.
\end{proof}

\begin{proof}[Proof of \cref{thm:full}]
By \eqref{eq:S} and \eqref{eq:Eminus}, $\operatorname{rank}\mathcal M=\operatorname{rank}\mathcal L$ and $S\subset F$ give $S=F$, so $V\supset\bigoplus_{a\in F}H^1(X,\Sigma)_a$. Let $c\in R$ be odd, and take $b$ as in \cref{lem:H-arith}. Then $b\in F\cap\Phi$ and $a=c+1-b\in F$, so \cref{thm:relative} with $u=1$ and $x=b$ gives $Z_c\subset V$. By \eqref{eq:Eminus}, $V\supset E^-$; as $V\subset E^-$, $V=E^-$, and \cref{lem:fulldim} gives $\mathcal M=\mathcal L$.
\end{proof}

\begin{corollary}\label{cor:ambient}
Let $\Delta$ be scalene, $\Delta\ne\tri123{6}$. If $S=F$, then $\mathcal M=\mathcal L$.
\end{corollary}

\begin{proof}
For odd $N$ this is the deduction after \cref{thm:chars}. For even $N$, $\operatorname{rank}\mathcal M=\lvert F\rvert/2=\operatorname{rank}\mathcal L$, and \cref{thm:full} applies.
\end{proof}

\Cref{thm:relative} puts relative directions into $V$. The derivative formula turns such a direction into a rule for $S$, with residues in place of the pairing of absolute classes. Let $\mathcal C=\{c\in R:\ Z_c\subset V\}$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:Lrel}
Let $\Delta$ be scalene, $\Delta\ne\tri123{6}$, let $u$ be a unit and $c\in\mathcal C$ with vertex $i$, and let $x\in uS\cap\Phi$ with $[xp_i]<p_i$. If $b=1-x-c$ lies in $\Phi$, then $b\in uS$.
\end{proposition}

\begin{proof}
Suppose $b\notin uS$. Lemma~3.5 of Part~I gives a holomorphic family $\alpha_\varpi$ on $\mathcal M\cap U$ with $\alpha_{[\omega]}=\omega_x$ and $\langle\partial_v[\alpha_\varpi]_{\mathrm{rel}},[\omega_b]\rangle=0$ for every $v\in V$. Take $v=\delta e_{i,c}\in Z_c\subset V$. By the derivative formula with $\theta=\omega_b$ and the residue form of the pairing,
\[
0=\langle\delta e_{i,c},[\Psi]\rangle=-2\pi i\sum_{z\in\Sigma_i}e_{i,c}(z)\operatorname{Res}_z\Psi,\qquad \Psi=\omega_x\omega_b/\omega .
\]
As $T^*\Psi=\zeta^{x+b-1}\Psi=\zeta^{-c}\Psi$, $\operatorname{Res}_{T^kz_i}\Psi=\zeta^{-ck}\operatorname{Res}_{z_i}\Psi$, and the sum is $g_i\operatorname{Res}_{z_i}\Psi$. At $z_i$ the forms $\omega_x$, $\omega_b$ and $\omega$ vanish to orders $[xp_i]/g_i-1$, $[bp_i]/g_i-1$ and $p_i/g_i-1$, so $\Psi$ has order $([xp_i]+[bp_i]-p_i)/g_i-1$, and a non-zero residue if $[xp_i]+[bp_i]=p_i$. This holds: $cp_i\equiv0$ gives $bp_i\equiv p_i-xp_i$, and $p_i-[xp_i]$ lies in $[1,p_i-1]$. So the residue is not zero, a contradiction.
\end{proof}

So, besides rules~\labelcref{it:neg}--\labelcref{it:rule} for $S$, the pair $(S,\mathcal C)$ satisfies two rules on scalene triangles other than $\tri123{6}$:
\begin{enumerate}[label=\textup{(\roman*)},start=4,leftmargin=*]
\item\label{it:relH} if $u$ is a unit, $x\in uS\cap\Phi$, $a\in S$ and $c=a+x-1\in R$, then $u^{-1}c\in\mathcal C$;
\item\label{it:relL} if $u$ is a unit, $c\in\mathcal C$ has vertex $i$, $x\in uS\cap\Phi$ has $[xp_i]<p_i$ and $b=1-x-c\in\Phi$, then $b\in uS$.
\end{enumerate}

\subsection{Closed sets}\label{ssec:closed}

For $d\mid N$, $d<N$, let $O_d=\{a\in\Z/N:\ \gcd(a,N)=d\}$, so that $O_1=G$. The group $G$ acts transitively on $O_d$ with stabilizer $K_{N/d}$. Whether $a\in O_d$ lies in $\Phi\cup-\Phi$ depends only on $d$, as $ap_i\equiv0$ if and only if $(N/d)\mid p_i$; so $O_d\subset F$ or $O_d\cap F=\emptyset$, and at even $N$, $O_d\subset F$ needs $d$ odd.

\begin{lemma}\label{lem:structure}
Let $C\subset F$ satisfy rules~\labelcref{it:neg} and~\labelcref{it:unit}, with $1\in C$, and let $H=C\cap G$. Then $H$ is a subgroup of $G$ containing $-1$, and $H=\{u\in G:\ uC=C\}$. For $d\mid N$, $d<N$, the set $C\cap O_d$ is empty or one orbit $Ha_d$, and then $K_{N/d}\subset H$. Conversely, for every subgroup $H\ni-1$ of $G$, every set $D$ of divisors $d>1$ of $N$ with $O_d\subset F$ and $K_{N/d}\subset H$, and every choice of $a_d\in O_d$, the set $H\cup\bigcup_{d\in D}Ha_d$ satisfies rules~\labelcref{it:neg} and~\labelcref{it:unit} and has unit part $H$.
\end{lemma}

\begin{proof}
For $s\in H$, $s=s\cdot1\in C\cap sC$, so $sC=C$; hence $H$ is closed under products, so a subgroup, and $-1\in H$ by rule~\labelcref{it:neg}. If $uC=C$, then $u=u\cdot1\in C\cap G$. For $a,b\in C\cap O_d$ choose a unit $u$ with $b=ua$; then $b\in C\cap uC$, so $u\in H$. For $u\in K_{N/d}$ and $a\in C\cap O_d$, $ua=a\in C\cap uC$, so $u\in H$. Conversely, the set is stable under $-1\in H$; if it meets its image under a unit $u$, then, as $u$ preserves each $O_d$ and $d>1$ keeps the orbits $Ha_d$ off $G$, either $u\in H$ directly or $hua_d=h'a_d$ for some $h,h'\in H$, and then $h'^{-1}hu\in K_{N/d}\subset H$.
\end{proof}

By the Chinese remainder theorem $K_mK_{m'}=K_{\gcd(m,m')}$, since a unit modulo $\operatorname{lcm}(m,m')$ lifts to a unit modulo $N$; so the conductor of a subgroup is well defined, and $K_m\subset H$ if and only if the conductor divides $m$. Also $K_m=\{1\}$ if and only if $m=N$ or $m=N'$: at each prime $\ell$ of $N$ the kernel of reduction from $(\Z/\ell^{e})^\times$ to $(\Z/\ell^{f})^\times$, $e=v_\ell(N)$, $f=v_\ell(m)$, is trivial only for $f=e$, or for $\ell=2$, $e=1$.

\begin{lemma}\label{lem:conductor}
Let $C\ni1$ be closed, with unit part $H$ of conductor $f$. Then $f\mid N'$; if $C$ meets $O_d$, then $f\mid N/d$; and if $f=N'$, then $C=H$. If $H=\{\pm1\}$ and $N\notin\{3,4,6\}$, then $f=N'$ and $C=\{\pm1\}$.
\end{lemma}

\begin{proof}
$K_{N'}=\{1\}\subset H$, so $f\mid N'$. If $C$ meets $O_d$, then $K_{N/d}\subset H$ by \cref{lem:structure}. If $f=N'$ and $d>1$, then $N'\mid N/d$, which forces $N'=N/2$ and $d=2$, and no element of $F$ is even. If $H=\{\pm1\}$, then $K_f\subset\{\pm1\}$. Here $-1\in K_f$ only for $f\in\{1,2\}$, where $K_f=G\ne\{\pm1\}$ as $N\notin\{3,4,6\}$; so $K_f=\{1\}$, and $f=N'$.
\end{proof}

The next proposition is why the triangles with an angle $\pi/3$ or $2\pi/3$ need the geometry of the unfolding.

\begin{proposition}\label{prop:Splus}
Let $12\mid N$ and let $\Delta$ have a numerator $N/3$ or $2N/3$. Then $S_+=\{a\in F:\ a\equiv\pm1\pmod{12}\}$ is closed and differs from $F$.
\end{proposition}

\begin{proof}
Every $a\in F$ is prime to $6$: it is odd, and at the vertex with numerator $\kappa N/3$, $\kappa\in\{1,2\}$, $3\mid a$ would give $ap_i\equiv0$. Let $\chi$ be the character of $(\Z/12)^\times$ with kernel $\{\pm1\}$; then $\chi(ua)=\chi(u)\chi(a)$, and $uS_+=\{a\in F:\ \chi(a)=\chi(u)\}$. Rules~\labelcref{it:neg} and~\labelcref{it:unit} follow. For rule~\labelcref{it:rule}, let $a\in uS_+\cap\Phi$, $a'\in S_+$ and $b=1-a-a'\in\Phi$; we need $\chi(b)=\chi(a)$. If $a'\equiv1\pmod{12}$, then $b\equiv-a$. If $a'\equiv-1$, then $b\equiv2-a$, which is divisible by $3$ if $a\equiv5,11\pmod{12}$, impossible for $b\in F$, and is $\equiv a$ if $a\equiv1,7$. Some unit is $\equiv5\pmod{12}$, and it is not in $S_+$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:units}}{Theorem 1.5}}\label{ssec:units}

Let $\Delta$ be any rational triangle and $C$ as in \cref{thm:units}, but with any $N\ge3$. Every unit $u$ lies in $C\cap uC$, so $uC=C$: $C$ is a union of orbits $O_d$, and rule~\labelcref{it:rule} is needed only for $u=1$: if $x,a'\in C$ and $x,1-x-a'\in\Phi$, then $1-x-a'\in C$. Let $\mathcal D$ be the set of $d\mid N$ with $1<d<N$ and $O_d\subset F$, so that $F=G\sqcup\bigsqcup_{d\in\mathcal D}O_d$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:U0}
Let $d\in\mathcal D$. If there are $x\in G\cap\Phi$ and $b\in O_d\cap\Phi$ with $1-x-b\in G$, then $O_d\subset C$. This holds if there are $x\in G$ and $b\in O_d$ such that the four numbers $1\pm x\pm b$ are units.
\end{lemma}

\begin{proof}
The rule with $a'=1-x-b\in G\subset C$ puts $b$ in $C$, and $O_d=Gb$. For the second statement replace $x$ and $b$ by $\pm x$ and $\pm b$ in $\Phi$.
\end{proof}

\emph{The case $3\nmid N$.} Let $d\in\mathcal D$. By the Chinese remainder theorem it suffices to choose, for each prime $\ell\mid N$, residues $\bar x\ne0$ and $\bar b$ modulo $\ell$, with $\bar b=0$ if and only if $\ell\mid d$, such that $1\pm\bar x\pm\bar b\ne0$; then $x\in G$ and $b\in O_d$ with these residues exist. For $\ell=2$ there is nothing to choose, as $x$ and $b$ are odd. For $\ell\ge5$ and $\ell\mid d$ we need $\bar x\notin\{0,\pm1\}$, which leaves $\ell-3$ choices. For $\ell\ge5$ and $\ell\nmid d$, each of the four lines $\bar x\pm\bar b=\pm1$ contains $\ell-2$ points with both coordinates non-zero, so at least $(\ell-1)^2-4(\ell-2)=(\ell-3)^2$ pairs remain. \Cref{lem:U0} gives $C=F$.

\emph{The case $3\mid N$.} Here the sign that puts a unit into $\Phi$ can decide its class modulo $3$. For $d\in\mathcal D$ let $L_d$ be the set of primes $\ell\ge5$ dividing $d$, $r_d=2$ if $3\mid d$ and $r_d=1$ otherwise, and $C_d$ the set of units $x\equiv r_d\pmod3$ with $x\not\equiv1\pmod\ell$ for $\ell\in L_d$; it is not empty.

\begin{lemma}\label{lem:U4}
If $C_d\cap\Phi\ne\emptyset$, then $O_d\subset C$.
\end{lemma}

\begin{proof}
Let $x\in C_d\cap\Phi$. Choose $b\in O_d$ with $b\not\equiv\pm(1-x)\pmod\ell$ for every prime $\ell\ge5$ with $\ell\nmid d$, and replace $b$ by $\pm b\in\Phi$. Then $1-x-b$ is a unit: it is odd if $N$ is even; modulo $3$ it is $1-2-0\equiv-1$ if $3\mid d$ and $-b\not\equiv0$ if $3\nmid d$; modulo $\ell\in L_d$ it is $1-x\not\equiv0$; and modulo the other $\ell\ge5$, $b\not\equiv1-x$. \Cref{lem:U0} applies.
\end{proof}

For $j=1,2,3$ let $N_j=N/g_j$ and $q_j=p_j/g_j$, a unit modulo $N_j$. As $g_i$ and $g_j$ are coprime, $\operatorname{lcm}(N_i,N_j)=N$ for $i\ne j$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:U3}
Let $C'\subset G$ be non-empty and defined by conditions on $x$ modulo some primes dividing $N$, and let $C'_j\subset(\Z/N_j)^\times$ be defined by the conditions at the primes dividing $N_j$. Then
\[
\lvert\Phi\cap C'\rvert=\tfrac12\lvert C'\rvert\,(1+a_1+a_2+a_3),\qquad a_j=\frac1{\lvert C'_j\rvert}\sum_{w\in C'_j}\Bigl(1-2\Bigl\{\frac{wq_j}{N_j}\Bigr\}\Bigr).
\]
\end{lemma}

\begin{proof}
For a unit $x$, $\sum_j\{xp_j/N\}$ is $1$ or $2$, and is $1$ exactly when $x\in\Phi$; so $s(x)=3-2\sum_j\{xq_j/N_j\}$ is $1$ on $\Phi$ and $-1$ off it, and $\lvert\Phi\cap C'\rvert=\sum_{x\in C'}(1+s(x))/2$. The $j$-th term of $s$ depends on $x$ modulo $N_j$, and reduction modulo $N_j$ maps the uniform measure on $C'$ to the uniform measure on $C'_j$, prime by prime.
\end{proof}

\begin{lemma}\label{lem:hermite}
Write $((t))=\{t\}-\frac12$ for real $t$, and let $\mu$ be the M\"obius function and $\omega(m)$ the number of primes dividing $m$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:herm-a} For integers $M\ge1$ and $a$ and a real $\theta$, $\sum_{k=0}^{M-1}((\theta+ak/M))=g\,((M\theta/g))$, where $g=\gcd(a,M)$.
\item\label{it:herm-b} Let $q\mid n$, let $\gamma$ be a unit modulo $q$ and $a$ an integer, and for each divisor $d$ of $n$ prime to $q$ let $y_d$ be an integer with $y_d\equiv\gamma d^{-1}\pmod q$, and $g_d=\gcd(a,n/(qd))$. Then
\[
\sum_{\substack{y\in(\Z/n)^\times\\ y\equiv\gamma\ (\mathrm{mod}\ q)}}\Bigl(\Bigl(\frac{ay}n\Bigr)\Bigr)=\sum_{\substack{d\mid n\\ \gcd(d,q)=1}}\mu(d)\,g_d\Bigl(\Bigl(\frac{ay_d}{qg_d}\Bigr)\Bigr).
\]
For $a=1$ the right-hand side is $\sum_d\mu(d)((y_d/q))$, which depends on $n$ only through its set of primes.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:herm-a} Write $a=ga'$ and $M=gM'$. As $k$ runs over $[0,M)$, $a'k$ runs $g$ times over the residues modulo $M'$, so the sum is $g\sum_{j=0}^{M'-1}((\theta+j/M'))$, and Hermite's identity $\sum_{j=0}^{M'-1}\{\theta+j/M'\}=\{M'\theta\}+(M'-1)/2$ makes this $g((M'\theta))$.

\labelcref{it:herm-b} A residue $y\equiv\gamma\pmod q$ is prime to the primes of $q$, so it is a unit if and only if no prime of $n$ outside $q$ divides it. By M\"obius inversion the left-hand side is $\sum_d\mu(d)\Sigma_d$ over the divisors $d$ of $n$ prime to $q$, where $\Sigma_d$ is the sum of $((ay/n))$ over the residues $y\equiv\gamma\pmod q$ with $d\mid y$. These are $y=d(y_d+qk)$, $0\le k<M=n/(qd)$, and $ay/n=ay_d/(qM)+ak/M$; by \labelcref{it:herm-a}, $\Sigma_d=g_d((ay_d/(qg_d)))$. For $a=1$, $g_d=1$, and the $d$ with $\mu(d)\ne0$ are the products of distinct primes of $n$ not dividing $q$.
\end{proof}

With $C'=C_d$ and $y=wq_j$, $a_j$ is the average of $1-2y/n$ over a set
\[
Y=\{y\in(\Z/n)^\times:\ y\equiv\gamma\ (\mathrm{mod}\ 3)\ \text{if}\ 3\mid n,\ y\not\equiv e_\ell\ (\mathrm{mod}\ \ell)\ \text{for}\ \ell\in E\},
\]
with $n=N_j$, $y$ read in $[0,n)$, $\gamma\equiv r_dq_j$, $E$ the set of primes of $L_d$ dividing $N_j$, and $e_\ell\equiv q_j$. For $n\ge2$, a set $E$ of primes $\ge5$ dividing $n$ and non-zero residues $\gamma$, $e_\ell$, write $\alpha(n;\gamma,E,e)$ for this average and $A^*(n)$ for the largest value of $-\alpha$ over all such data; so $a_j\ge-A^*(N_j)$.

\begin{lemma}\label{lem:U5}
With $((t))$ as in \cref{lem:hermite},
\[
\sum_{y\in Y}\Bigl(\Bigl(\frac yn\Bigr)\Bigr)=\sum_{\delta\mid\prod E}(-1)^{\omega(\delta)}\sum_{e'\mid R_\delta}\mu(e')\Bigl(\Bigl(\frac{t_{\delta,e'}}{q_\delta}\Bigr)\Bigr),
\]
where $[3\mid n]$ is $1$ if $3\mid n$ and $0$ otherwise, $q_\delta=3^{[3\mid n]}\delta$, $R_\delta=\operatorname{rad}(n)/q_\delta$, $\gamma_\delta$ is the residue modulo $q_\delta$ that is $\equiv\gamma\pmod3$ if $3\mid n$ and $\equiv e_\ell\pmod\ell$ for $\ell\mid\delta$, and $t_{\delta,e'}\equiv\gamma_\delta e'^{-1}\pmod{q_\delta}$. Also $\lvert Y\rvert=\varphi(n)\,2^{-[3\mid n]}\prod_{\ell\in E}(\ell-2)/(\ell-1)$. In particular $A^*(n)=(\operatorname{rad}(n)/n)\,A^*(\operatorname{rad}(n))$.
\end{lemma}

\begin{proof}
Inclusion and exclusion over the excluded classes gives the outer sum, each of whose terms is the sum of $((y/n))$ over the units $y$ in the class $\gamma_\delta$ modulo $q_\delta$; \cref{lem:hermite}\ref{it:herm-b} with $a=1$ and $q=q_\delta$ gives this sum, the $d$ with $\mu(d)\ne0$ there being the divisors $e'$ of $R_\delta$. The size of $Y$ is the count of the Chinese remainder theorem. The sum depends on $n$ only through $\operatorname{rad}(n)$, and $\lvert Y\rvert$ is proportional to $\varphi(n)=(n/\operatorname{rad}n)\varphi(\operatorname{rad}n)$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:U8}
For squarefree $\rho\ge2$ and all data,
\[
\lvert\alpha(\rho;\gamma,E,e)\rvert\le\beta(\rho)=2^{[2\mid\rho]}\prod_{\ell\mid\rho,\ \ell\ge5}\frac3{\ell-2}.
\]
\end{lemma}

\begin{proof}
As $\alpha$ is $-2$ times the average of $((y/\rho))$, \cref{lem:U5} bounds $\lvert\alpha\rvert$ by the number of terms, $2^{\omega(\rho)-[3\mid\rho]}(3/2)^{\lvert E\rvert}$, divided by $\lvert Y\rvert$. Prime by prime the quotient is $2$ for $\ell=2$, $1$ for $\ell=3$, $2/(\ell-1)\le3/(\ell-2)$ for $\ell\ge5$ outside $E$ and $3/(\ell-2)$ for $\ell\in E$.
\end{proof}

Let $B^*=\{n\ge2:\ A^*(n)\ge1/6\}$. By \cref{lem:U5,lem:U8} it is finite and computable: $\beta(\rho)\ge1/6$ for finitely many squarefree $\rho$, and $n=\rho k$ with $\operatorname{rad}(n)=\rho$ lies in $B^*$ only if $k\le6A^*(\rho)$. We find that $\max_nA^*(n)=2/3$, attained only at $n=6$, and that
\begin{equation}\label{eq:Bstar}
B^*=\{3,5,6,10,12,14,15,18,21,24,30,33,42,60,66,90\}.
\end{equation}

\begin{lemma}\label{lem:U10}
Let $3\mid N$. If $C_d\cap\Phi=\emptyset$ for some $d\in\mathcal D$, then $N=\operatorname{lcm}(n,n')$ for some $n,n'\in B^*$ with $A^*(n)\ge A^*(n')$ and $A^*(n)+2A^*(n')\ge1$, and $N$ is one of $3$, $6$, $12$, $15$, $18$, $24$, $30$, $42$, $60$, $66$, $90$ and $330$.
\end{lemma}

\begin{proof}
By \cref{lem:U3} with $C'=C_d$, $a_1+a_2+a_3=-1$, so $A^*(N_1)+A^*(N_2)+A^*(N_3)\ge1$. Order these values as $A_1\ge A_2\ge A_3$. Then $A_1+2A_2\ge1$ and $A_2\ge(1-A_1)/2\ge1/6$, so the two $N_j$ with the largest values lie in $B^*$, and their least common multiple is $N$. The list is read off from \eqref{eq:Bstar} and the values of $A^*$.
\end{proof}

\begin{proof}[Proof of \cref{thm:units}]
If $3\nmid N$, $C=F$ by the first case. If $3\mid N$ and $N$ is not in the list of \cref{lem:U10}, every $C_d$ meets $\Phi$, and $C=F$ by \cref{lem:U4}. The smallest set containing $G$ that satisfies rules~\labelcref{it:unit} and~\labelcref{it:rule} is the closure of $G$ under the rule with $u=1$ and under multiplication by units, since each $b$ the rule adds brings its orbit $O_{\gcd(b,N)}$. For the $N$ of the list we find that this closure is $F$ for every triangle except the eleven triangles
\[
\begin{gathered}
\tri129{12},\quad \tri237{12},\quad \tri13{14}{18},\quad \tri23{13}{18},\quad \tri378{18},\quad \tri14{19}{24},\\
\tri47{13}{24},\quad \tri15{24}{30},\quad \tri56{19}{30},\quad \tri57{18}{30},\quad \tri5{12}{13}{30},
\end{gathered}
\]
where it is $G\cup\bigcup_{d\ne3}(O_d\cap F)$. All of them have $N\le30$.
\end{proof}

\subsection{Cylinders}\label{ssec:cylinders}

The cylinder arguments of \cref{sec:families,sec:sixty} rest on one lemma. It says how the periods of a closed curve at the units are Galois conjugates of its period for $\omega$, what Wright's cylinder deformations put into $V$, and what this forces on $S$.

In the plane the unfolding is the union of the $2N$ triangles $g(\Delta)$, $g$ in the group $\mathfrak D$ of the maps $w\mapsto\zeta^kw$ and $w\mapsto\zeta^k\bar w$: the copy $g(\Delta)$ is glued by a translation to $(gr_s)(\Delta)$ along their common side $g(s)$, where $r_s\in\mathfrak D$ is the linear part of the reflection in the side $s$ of $\Delta$, the form $\omega$ is $dw$ on each copy, and $T$ maps the copy $g(\Delta)$ to $(\zeta g)(\Delta)$ by $w\mapsto\zeta w$ \cite{ZemljakovKatok}. For a direction $\theta$, a \emph{cylinder of direction $\theta$} is a maximal cylinder whose leaves have direction $\theta$; for such a $D$ let $c_D$ and $h_D$ be its circumference and height and $\alpha_D$ its core curve, oriented so that $\int_{\alpha_D}\omega=c_De^{i\theta}$. On the rotated surface $(X,e^{-i\theta}\omega)$, $D$ is horizontal, and Wright's class $I_D\in H^1(X,\Sigma;\Z)$ vanishes on the relative cycles that can be realized disjointly from the interior of $D$ and is one on a relative cycle crossing $D$ from a zero on its bottom to a zero on its top \cite[Lemma~2.4]{WrightCyl}. It is Poincar\'e dual to $\alpha_D$ \cite[Remark~2.5]{WrightCyl}, so there is a sign $\epsilon=\pm1$, the same for all cylinders, with
\begin{equation}\label{eq:dual}
\int_Xp(I_D)\wedge\eta=\epsilon\int_{\alpha_D}\eta\qquad\text{for every }\eta\in H^1(X;\C).
\end{equation}
We use three statements of Wright. For a collection $J$ of horizontal cylinders on a translation surface, the shear of the cylinders of $J$ by $t$ moves the period coordinates by $t\sum_{D\in J}h_DI_D$ for small $t$ \cite[Lemmas~2.3 and~2.4]{WrightCyl}. For an equivalence class $J$ of $\mathcal M$-parallel horizontal cylinders on a surface of $\mathcal M$, these shears stay in $\mathcal M$ \cite[Theorem~5.1]{WrightCyl}. And two cylinders are $\mathcal M$-parallel if and only if their core curves have proportional images in the dual of the tangent space \cite[Definition~4.4 and Lemma~4.7]{WrightCyl}.

For $A_0\subset S$, two cylinders $D,D'$ of direction $\theta$ are \emph{$A_0$-equivalent} if $c_{D'}\int_{\alpha_D}\eta=c_D\int_{\alpha_{D'}}\eta$ for every $\eta\in\bigoplus_{a\in A_0}H^1_a$. Fix a vertex $v_0$ of $\Delta$, with numerator $p_0$, let $P_0$ be the set of points of $X$ above it, $e$ the side of $\Delta$ opposite $v_0$, and $\delta\in H_1(X,P_0;\Z)$ the class of a path that runs inside the copy $\Delta$ from its vertex $v_0$ to an interior point of $e$ and on inside the copy $r_e(\Delta)$ to its vertex above $v_0$. For $\ell\in\Z/N$ let $\Pi_\ell=\frac1N\sum_k\zeta^{-\ell k}T^k_*$, the projection onto the $\zeta^\ell$-eigenspace of $T_*$, and for $v\in G$ let $\sigma_v$ also denote the automorphism $\zeta\mapsto\zeta^v$ of $\Q(\zeta)$.

\begin{lemma}\label{lem:cyl}
Let $\Delta$ be a rational triangle.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:cyl-class} The sides opposite $v_0$ of the $2N$ copies are the $N$ edges $T^k(e)$, $k\in\Z/N$, where $T^k(e)$ is the common side of $\zeta^k\Delta$ and $\zeta^kr_e(\Delta)$. Let $\gamma$ be a closed curve, or a path with ends in $P_0$, that misses the points above the other two vertices and crosses the edges $T^k(e)$ finitely often and transversally, $n_k^+$ times from $\zeta^k\Delta$ into $\zeta^kr_e(\Delta)$ and $n_k^-$ times back. Then
\[
[\gamma]=P_\gamma(T)\,\delta\ \ \text{in}\ H_1(X,P_0;\Z),\qquad P_\gamma(T)=\sum_{k\in\Z/N}(n_k^+-n_k^-)T^k .
\]
\item\label{it:cyl-eigen} Let $\ell\in\Z/N$ with $\ell p_0\not\equiv0$. Then $H_1(X;\C)\to H_1(X,P_0;\C)$ is an isomorphism on $\zeta^\ell$-eigenspaces, and for every closed $\gamma$ as in \labelcref{it:cyl-class} and every $\eta\in H^1(X;\C)$ with $T^*\eta=\zeta^\ell\eta$,
\[
\int_\gamma\eta=P_\gamma(\zeta^\ell)\,\kappa_\eta,\qquad \kappa_\eta=\langle\Pi_\ell\delta,\eta\rangle .
\]
If $\ell\in\Phi\cup-\Phi$ and $\eta\ne0$, then $\kappa_\eta\ne0$.
\item\label{it:cyl-units} $\kappa_\omega=\int_\delta\omega\ne0$, and $\int_\gamma\omega\in\kappa_\omega\Z[\zeta]$ for every $\gamma\in H_1(X;\Z)$. For a unit $v$ and $0\ne\eta\in H^1_v$, $\int_\gamma\eta=\kappa_\eta\,\sigma_v(\kappa_\omega^{-1}\int_\gamma\omega)$ for every $\gamma\in H_1(X;\Z)$. Hence for cylinders $C,D$ of one direction, $t=c_D/c_C\in\Q(\zeta)$, and $\int_{\alpha_D}\eta=\sigma_v(t)\int_{\alpha_C}\eta$ with $\int_{\alpha_C}\eta\ne0$.
\end{enumerate}
Let $\Delta$ moreover be scalene, $\Delta\ne\tri123{6}$, and $\theta$ a direction.
\begin{enumerate}[label=\textup{(\alph*)},resume,leftmargin=*]
\item\label{it:cyl-shear} Two $\mathcal M$-parallel cylinders of direction $\theta$ are $S$-equivalent, hence $A_0$-equivalent for every $A_0\subset S$. If $J$ is a union of classes of $\mathcal M$-parallel cylinders of direction $\theta$, for instance a union of $A_0$-equivalence classes, then $\sum_{D\in J}h_DI_D\in V$.
\item\label{it:cyl-test} Let $\xi=\sum_Dw_DI_D\in V$, the sum over finitely many cylinders of direction $\theta$ with real $w_D$, and let $b\in\Phi\cup-\Phi$ and $0\ne\eta\in H^1_b$. If $\sum_Dw_D\int_{\alpha_D}\eta\ne0$, then $b,-b\in S$.
\item\label{it:cyl-forces} Let $A_0\subset S$, $C$ a cylinder of direction $\theta$, and $E$ a union of classes of $\mathcal M$-parallel cylinders of direction $\theta$ that contains $C$ and consists of cylinders $A_0$-equivalent to $C$, for instance the $\mathcal M$-parallel class of $C$. For $D\in E$ let $t_D=c_D/c_C$, a positive element of $\Q(\zeta)$. Then
\begin{enumerate}[label=\textup{(f\arabic*)},leftmargin=*]
\item\label{it:cyl-f1} $\sigma_v(t_D)=t_D$ for every $D\in E$ and every unit $v\in A_0$;
\item\label{it:cyl-f2} $\sum_{D\in E}h_D\,\sigma_v(t_D)=0$ for every unit $v\notin S$;
\item\label{it:cyl-f3} if $N$ is even, $\iota(D)$ is $A_0$-equivalent to $D$ for every cylinder $D$ of direction $\theta$.
\end{enumerate}
\item\label{it:cyl-rank} Suppose that $V\cap Z=0$. If $(X,\omega)$ has $k$ cylinders of one direction, no two of them $\mathcal M$-parallel, then $\operatorname{rank}\mathcal M\ge k$. This holds in particular if their moduli are pairwise not rational multiples of each other.
\end{enumerate}
\end{lemma}

For an $\mathcal M$-parallel class $E$ and $A_0=S$, \labelcref{it:cyl-f1} is close to Wright's theorem that the ratios of circumferences of $\mathcal M$-parallel cylinders generate the field of definition of $\mathcal M$ \cite[Theorem~7.1]{WrightCyl}, which is fixed by the $\sigma_v$ with $vS=S$ \cite[Lemma~2.5 and its proof]{P23}; we need it for the coarser $A_0$-equivalence, where the proof is two lines. Part~\labelcref{it:cyl-rank} is a form of Wright's bound on parallel cylinders \cite[Theorem~1.10]{WrightCyl}, and its proof is his argument for that bound \cite[Lemma~8.10 and Corollary~8.11]{WrightCyl}.

\begin{proof}
\labelcref{it:cyl-class} The copies with the side $g(e)$ are $g(\Delta)$ and $(gr_e)(\Delta)$; as $r_e$ is a reflection, exactly one of $g$, $gr_e$ is a rotation $\zeta^k$, and $T^k$ maps $\Delta$ onto $\zeta^k\Delta$. Retracting each copy minus its vertex above $v_0$ radially onto its opposite side retracts $X\setminus P_0$ onto the graph $\Gamma$ of the $N$ edges $T^k(e)$; the retractions agree on the shared sides through points of $P_0$. By Lefschetz duality a class of $H_1(X,P_0;\Z)$ is determined by its intersection numbers with the cycles of $\Gamma$, that is, by its intersection numbers with the edges, read modulo coboundaries of $\Gamma$, and every assignment of numbers to the edges arises. The class $T^k\delta$ crosses $T^k(e)$ once, from $\zeta^k\Delta$ into $\zeta^kr_e(\Delta)$, and no other edge. This gives the formula and $H_1(X,P_0;\Z)=\Z[T]\,\delta$.

\labelcref{it:cyl-eigen} The sequence $0\to H_1(X;\C)\to H_1(X,P_0;\C)\to\tilde H_0(P_0;\C)\to0$ is exact and $T$-equivariant, and $T$ permutes $P_0$ cyclically with stabilizer generated by $T^{g_0}$, $g_0=\gcd(p_0,N)$, so $\zeta^\ell$ is an eigenvalue on $H_0(P_0;\C)$ only if $(N/g_0)\mid\ell$, that is, $\ell p_0\equiv0$. As $\Pi_\ell$ commutes with the maps of the sequence and $\Pi_\ell T^k_*=\zeta^{\ell k}\Pi_\ell$, \labelcref{it:cyl-class} gives $\Pi_\ell[\gamma]=P_\gamma(\zeta^\ell)\,\Pi_\ell\delta$, with $\Pi_\ell\delta$ read as an absolute class; and $\langle\gamma,\eta\rangle=\langle\Pi_\ell\gamma,\eta\rangle$, as $\eta$ vanishes on the other eigenspaces. If $\ell\in\Phi\cup-\Phi$, $H^1_\ell$ is a line, so the $\zeta^\ell$-eigenspace of $H_1(X;\C)$, which pairs perfectly with it, is a line, spanned by the classes $\Pi_\ell[\gamma]$ and hence by $\Pi_\ell\delta$; so $\kappa_\eta\ne0$ for $\eta\ne0$.

\labelcref{it:cyl-units} Apply \labelcref{it:cyl-eigen} with $\ell=1$ and $\eta=[\omega]$; as $\int_{T^k\delta}\omega=\zeta^k\int_\delta\omega$, $\kappa_\omega=\int_\delta\omega$. As $P_\gamma$ has integer coefficients, $P_\gamma(\zeta^v)=\sigma_v(P_\gamma(\zeta))=\sigma_v(\kappa_\omega^{-1}\int_\gamma\omega)$, and \labelcref{it:cyl-eigen} with $\ell=v$ gives the formula. For cylinders, $t=P_{\alpha_D}(\zeta)/P_{\alpha_C}(\zeta)$, and $\int_{\alpha_C}\eta=\kappa_\eta\sigma_v(P_{\alpha_C}(\zeta))\ne0$, as $P_{\alpha_C}(\zeta)=\kappa_\omega^{-1}c_Ce^{i\theta}\ne0$.

\labelcref{it:cyl-shear} Let $Y=(X,e^{-i\theta}\omega)$. Rotation multiplies period coordinates by a scalar, so near $Y$ the orbit closure is $V$ in the period coordinates of $Y$ with the marking of $(X,\omega)$, and $T_Y\mathcal M=V$. If $D,D'$ are $\mathcal M$-parallel, there is $\lambda\in\C$ with $\int_{\alpha_D}v=\lambda\int_{\alpha_{D'}}v$ for all $v\in V$; $v=e^{-i\theta}[\omega]$ gives $\lambda=c_D/c_{D'}$, and as these integrals depend only on $p(v)$ and $p(V)=\bigoplus_{a\in S}H^1_a$, $D$ and $D'$ are $S$-equivalent. So $J$ is a union of $\mathcal M$-parallel classes $J_1,\dots,J_s$; by Wright's theorem the shear of the cylinders of $J_r$ keeps $Y$ in $\mathcal M$, so $\sum_{D\in J_r}h_DI_D\in V$, and we sum over $r$.

\labelcref{it:cyl-test} By \eqref{eq:S}, $p(\xi)=\sum_{a\in S}\xi_a$ with $\xi_a\in H^1_a$. As $T^*$ preserves the cup product, $H^1_a$ and $H^1_{a'}$ pair to zero unless $a+a'\equiv0$. By \eqref{eq:dual}, $\int_X\xi_{-b}\wedge\eta=\int_Xp(\xi)\wedge\eta=\epsilon\sum_Dw_D\int_{\alpha_D}\eta\ne0$, with $\xi_{-b}=0$ if $-b\notin S$. So $-b\in S$, and $b\in S$ by rule~\labelcref{it:neg}.

\labelcref{it:cyl-forces} By \labelcref{it:cyl-units}, $t_D\in\Q(\zeta)$, and $\int_{\alpha_D}\eta=\sigma_v(t_D)\int_{\alpha_C}\eta$ for a unit $v$ and $0\ne\eta\in H^1_v$, with $\int_{\alpha_C}\eta\ne0$. For $v\in A_0$, $A_0$-equivalence gives $\int_{\alpha_D}\eta=t_D\int_{\alpha_C}\eta$, which is \labelcref{it:cyl-f1}. For a unit $v\notin S$, \labelcref{it:cyl-shear} puts $\sum_{D\in E}h_DI_D$ in $V$, and \labelcref{it:cyl-test} gives $\sum_Dh_D\int_{\alpha_D}\eta=0$, which is \labelcref{it:cyl-f2}. For \labelcref{it:cyl-f3}, $\iota^*\omega=-\omega$, so $\iota$ maps $D$ onto a cylinder of direction $\theta$ with $c_{\iota(D)}=c_D$ and $\alpha_{\iota(D)}=-\iota_*\alpha_D$; for $a\in A_0$, odd as $S\subset F$, and $\eta\in H^1_a$, $\iota^*\eta=-\eta$, so $\int_{\alpha_{\iota(D)}}\eta=\int_{\alpha_D}\eta$.

\labelcref{it:cyl-rank} Let $C_1,\dots,C_k$ be the cylinders and $P_j$ the $\mathcal M$-parallel class of $C_j$; the $P_j$ are distinct. In the second case they are not $\mathcal M$-parallel by Mirzakhani and Wright's theorem that, when $V\cap Z=0$, the moduli of $\mathcal M$-parallel cylinders are rational multiples of each other \cite[Corollary~1.6]{MWBoundary}. By \labelcref{it:cyl-shear}, $\eta_j=\sum_{D\in P_j}h_DI_D\in V$. A segment $\sigma_j$ in the closure of $C_j$, transverse to the leaves, from a zero on one boundary component to a zero on the other, has $I_{C_j}(\sigma_j)=\pm1$ and $I_D(\sigma_j)=0$ for every other cylinder $D$ of direction $\theta$, whose interior misses the closure of $C_j$. So $\eta_j(\sigma_{j'})$ is $\pm h_{C_j}$ for $j'=j$ and $0$ otherwise, and the $\eta_j$ are linearly independent; as $V\cap Z=0$, so are the $p(\eta_j)$. By \eqref{eq:dual}, $p(\eta_j)$ is $\epsilon$ times the Poincar\'e dual of $\sum_{D\in P_j}h_D\alpha_D$, and core curves of distinct cylinders of one direction are disjoint, so the $p(\eta_j)$ span an isotropic subspace of $p(V)$. The cup product is non-degenerate on $p(V)$, which has dimension $\lvert S\rvert$ and is the sum of the pairs $H^1_a\oplus H^1_{-a}$; so $k\le\lvert S\rvert/2=\operatorname{rank}\mathcal M$.
\end{proof}

\subsection{Residues}\label{ssec:residues}

The arguments by cases choose characters $x,b\in\Phi$ with a prescribed sum and apply rule~\labelcref{it:rule}. The next lemma reads membership in $\Phi$ off two residues, and in the coordinate given by a numerator prime to $N$.

\begin{lemma}\label{lem:window}
Let $i$ and $k$ be distinct vertices.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:win-two} A character $a$ lies in $\Phi$ if and only if $[ap_i]>0$, $[ap_k]>0$ and $[ap_i]+[ap_k]<N$.
\item\label{it:win-coord} Let $p_i$ be prime to $N$, $g=\gcd(p_k,N)$ and $n=N/g$, and for an integer $y$ let $a_y\equiv yp_i^{-1}\pmod N$ and $\rho(y)\in\{0,\dots,n-1\}$ the residue of $yp_i^{-1}(p_k/g)$ modulo $n$. Then $[a_yp_i]=[y]$ and $[a_yp_k]=g\rho(y)$, so $a_y\in\Phi$ if and only if $[y]>0$, $\rho(y)>0$ and $[y]+g\rho(y)<N$. The map $y\mapsto a_y$ is a bijection of $\Z/N$ that preserves $\gcd(\cdot,N)$, and $a_y+a_{y'}\equiv c$ if and only if $y+y'\equiv cp_i$. If $p_k=N/3$, then $\rho(y)=1$ for $y\equiv p_i\pmod3$, and for such $y$, $a_y\in\Phi$ if and only if $0<[y]<2N/3$.
\item\label{it:win-line} In \labelcref{it:win-coord}, let $c\in\Z/N$, $L=[cp_i]$, and let $y,y'\in(0,N)$ with $y+y'=L+\varepsilon N$, $\varepsilon\in\{0,1\}$, and $\rho(y),\rho(y')>0$; put $r=g\rho(y)$ and $r'=g\rho(y')$. Then $a_y,a_{y'}\in\Phi$ if and only if
\[
\max(0,L+\varepsilon N-N+r')<y<\min(N-r,L+\varepsilon N).
\]
A class of $y$ modulo $n$ fixes $r$, and fixes the class of $y'=L-y$ and so $r'$; the $y$ of the class with $a_y,a_{L-y}\in\Phi$ are those in the union of the two intervals above, for $\varepsilon=0$ and $\varepsilon=1$.
\item\label{it:win-rule} Let $C\ni1$ be closed with unit part $H$, let $a'\in C$, and let $x\in G\cap\Phi$ and $b\in\Phi$ with $x+b=1-a'$. Then $b/x\in C$. If $b$ is a unit, $b/x\in H$; if $d=\gcd(b,N)>1$, then $K_{N/d}\subset H$, and $K_{\gcd(m,N/d)}\subset H$ for every $m\mid N$ with $K_m\subset H$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:win-two} If the two residues are positive with sum below $N$, the third, $N-[ap_i]-[ap_k]$, lies in $(0,N)$, and the three add up to $N$. Conversely, the residues of $a\in\Phi$ are positive with sum $N$.

\labelcref{it:win-coord} $a_yp_i\equiv y$, and $a_yp_k=g\,a_y(p_k/g)\equiv g\rho(y)\pmod{gn}$ with $0\le g\rho(y)<N$; now apply \labelcref{it:win-two}. For $p_k=N/3$, $g=N/3$, $n=3$ and $p_k/g=1$, so $\rho(y)\equiv yp_i^{-1}\equiv1\pmod3$ for $y\equiv p_i$.

\labelcref{it:win-line} $y+y'$ lies in $(0,2N)$ and is $\equiv L$, which fixes $\varepsilon$. By \labelcref{it:win-coord}, $a_y,a_{y'}\in\Phi$ if and only if $y<N-r$ and $y'=L+\varepsilon N-y<N-r'$, with $y,y'>0$.

\labelcref{it:win-rule} Rule~\labelcref{it:rule} with $u=a=x$, which lies in $xC\cap\Phi$ as $1\in C$, puts $b$ in $xC$. The rest is \cref{lem:structure} and $K_mK_{N/d}=K_{\gcd(m,N/d)}$.
\end{proof}

\section{Closed sets and witnesses}\label{sec:reduction}

This section reduces \cref{thm:chars} to three conditions on the unit parts of closed sets, one for the conductor $N'$, one for the conductors strictly between $1$ and $N'$, and one for the group $H_{12}$, and proves \cref{thm:witness}, which gives the first condition on every triangle with a witness.

\subsection{Three conditions}\label{ssec:conditions}

Let $\Delta$ be scalene. We say that $\Delta$ satisfies
\begin{description}
\item[(N$'$)] if no closed set containing $1$ has a unit part $H\ne\{\pm1\}$ of conductor $N'$;
\item[(D)] if every closed set containing $1$ whose unit part $H$ has a conductor $c$ with $1<c<N'$ has $12\mid c$ and $H\supset H_{12}$;
\item[(12)] if $12\nmid N$, or every closed set containing $1$ whose unit part contains $H_{12}$ is $F$.
\end{description}
We say that (D) holds \emph{at $c$} if its conclusion holds for the closed sets whose unit part has conductor $c$.

\begin{proposition}\label{prop:reduction}
Let $N>30$ and let $\Delta$ be scalene and satisfy \textup{(N$'$)}, \textup{(D)} and \textup{(12)}. Then every closed set $C\ni1$ with $\lvert C\rvert\ge4$ is $F$.
\end{proposition}

\begin{proof}
Let $H$ be the unit part of $C$ and $c$ its conductor. As $\lvert C\rvert\ge4$, $H\ne\{\pm1\}$ by \cref{lem:conductor}, which also gives $c\mid N'$; and $c\ne N'$ by (N$'$). If $c=1$, then $G=K_1\subset H$, and $C=F$ by \cref{thm:units}. Otherwise $1<c<N'$, (D) gives $12\mid c$ and $H\supset H_{12}$, and (12) gives $C=F$.
\end{proof}

\begin{corollary}\label{cor:reduction}
Let $N>58$ and let $\Delta$ be a scalene triangle not in \eqref{eq:list} that satisfies \textup{(N$'$)}, \textup{(D)} and \textup{(12)}. Then $S=F$ and $\mathcal M=\mathcal L$.
\end{corollary}

\begin{proof}
The scalene triangles of rank one with $N>58$ are the three families of \eqref{eq:list} \cite[Theorem~1.1]{P23}, so $\operatorname{rank}\mathcal M\ge2$ and $\lvert S\rvert\ge4$ by \eqref{eq:S}. As $S$ is closed and contains $1$ (\cref{ssec:notation}), $S=F$ by \cref{prop:reduction}, and $\mathcal M=\mathcal L$ by \cref{cor:ambient}.
\end{proof}

Condition (N$'$) is a statement about subgroups of $G$ alone, since a closed set whose unit part has conductor $N'$ is that unit part (\cref{lem:conductor}); and closedness of a subgroup is a condition on sums of two holomorphic characters. We call a pair $(x,b)$ of elements of $\Phi$ with $x+b=c$ a \emph{pair on the diagonal} $c\in\Z/N$; then $(b,x)$ is one too. For a subgroup $H\ni-1$ of $G$ consider the condition
\begin{description}
\item[(P)] for every $a'\in H$, the two members $x,b$ of every pair on the diagonal $1-a'$ are both non-units, or both units with $b/x\in H$.
\end{description}

\begin{lemma}\label{lem:P}
A subgroup $H\ni-1$ of $G$ is closed if and only if it satisfies \textup{(P)}. Hence $\Delta$ satisfies \textup{(N$'$)} if and only if no subgroup $H\ne\{\pm1\}$ of conductor $N'$ satisfies \textup{(P)}; and if the diagonal $2$ carries a pair with exactly one unit member, no subgroup containing $-1$ is closed, and $\Delta$ satisfies \textup{(N$'$)}.
\end{lemma}

\begin{proof}
Every unit lies in $\Phi\cup-\Phi$ and is odd at even $N$, so $H\subset F$, and rules~\labelcref{it:neg,it:unit} hold for a subgroup containing $-1$. Let $H$ be closed, $a'\in H$, and $(x,b)$ a pair on the diagonal $1-a'$ with $x$ a unit. Rule~\labelcref{it:rule} with $u=a=x$ puts $b$ in $xH$, so $b$ is a unit and $b/x\in H$; the case of a unit $b$ is the same with $x$ and $b$ exchanged. Conversely, let $H$ satisfy (P), and in rule~\labelcref{it:rule} let $a\in uH\cap\Phi$, $a'\in H$ and $b=1-a-a'\in\Phi$. Then $a$ is a unit with $aH=uH$, and $(a,b)$ is a pair on the diagonal $1-a'$; by (P), $b\in aH=uH$. The second statement follows with \cref{lem:conductor}, and the third is (P) at $a'=-1$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:witness}}{Theorem 1.4}}\label{ssec:witness}

Let $x$ be a witness, $C\ni1$ a closed set, $H$ its unit part and $c$ its conductor. The $m\mid N$ with $K_m\subset H$ are the multiples of $c$, as $K_mK_c=K_{\gcd(m,c)}$, and $K_m=\{1\}$ only for $m\in\{N',N\}$ (\cref{ssec:closed}); so $H$ contains some $K_f\ne\{1\}$ if and only if $c$ is a proper divisor of $N'$, which is the equivalence in the theorem. Suppose that $c=N'$. Then $C=H$ by \cref{lem:conductor}, so $H$ is closed, and we shall find some $K_f\ne\{1\}$ in $H$, a contradiction. Put $d=x-1$ and $n_i=N/g_i$ for $i=1,2,3$; as $p_i/g_i$ is prime to $n_i$, $ap_i\equiv0$ if and only if $n_i\mid a$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:link}
The element $\rho=(2-x)/x$ lies in $H$, $\rho\ne1$, and for every $h\in H$ such that no $n_i$ divides $h+d$, $h+d$ is a unit and $(h+d)/x\in H$.
\end{lemma}

\begin{proof}
By rule~\labelcref{it:rule} with $u=a=x$ and $a'=-1$, $2-x\in xH$; so $2-x$ is a unit and $\rho\in H$, and $\rho\ne1$ as $2x\not\equiv2$. Let $h\in H$ with no $n_i$ dividing $h+d$. Then $h+d\in\Phi\cup-\Phi$; at even $N$ it is odd, as $h$ and $x$ are. If $-(h+d)=1-x-h$ lies in $\Phi$, rule~\labelcref{it:rule} with $(u,a,a')=(x,x,h)$ puts it in $xH$. Otherwise $h+d=1-(2-x)-(-h)$ lies in $\Phi$, and rule~\labelcref{it:rule} with $(u,a,a')=(2-x,2-x,-h)$ puts it in $(2-x)H=xH$. In both cases $(h+d)/x\in H$, as $-1\in H$.
\end{proof}

So $\tau(h)=(h+d)/x$, an injective map, sends $H$ into $H$ off the set of $h$ with $n_i\mid h+d$ for some $i$. The rest is arithmetic in $\Z/n$ for a modulus $n$, and we state it in that generality, since at odd $N$ it is applied at $n=2N$ and at divisors of $N$. For $f\mid n$ we write $K_f$ for the group of units modulo $n$ that are $\equiv1\pmod f$, and $\operatorname{rad}(m)$ for the product of the primes of $m$. Let $H\ni-1$ be a subgroup of $(\Z/n)^\times$ and $d\in\Z/n$ with $1+d$ and $1-d$ units, $2d\not\equiv0$, and $\rho=(1-d)/(1+d)\in H$; put $x=1+d$ and $\tau(h)=(h+d)/x=1+(h-1)/x$. For a subset $E\subset H$ consider
\begin{description}
\item[(T)] for every $h\in H\setminus E$, the residue $h+d$ is a unit and $\tau(h)\in H$.
\end{description}
The map $\tau$ preserves each class $1+f\Z/n$, $f\mid n$, and sums of powers over subgroups do the counting.

\begin{lemma}\label{lem:powersums}
Let $s$ be an odd prime, $a\ge1$, and $\mu$ a subgroup of $(\Z/s^a)^\times$ of order $k$ prime to $s$. Then $\mu$ is cyclic, reduction modulo $s$ is injective on $\mu$, and $\sum_{z\in\mu}z^i\equiv0\pmod{s^a}$ for every integer $i$ with $k\nmid i$.
\end{lemma}

\begin{proof}
$(\Z/s^a)^\times$ is cyclic of order $s^{a-1}(s-1)$, and the kernel of reduction modulo $s$ has order $s^{a-1}$, so $\mu$ is cyclic and meets the kernel trivially. If $\zeta$ generates $\mu$ and $k\nmid i$, then $\zeta^i-1$ is a unit, and $(\zeta^i-1)\sum_{j<k}\zeta^{ij}=\zeta^{ik}-1=0$.
\end{proof}

\begin{lemma}\label{lem:dich}
Let $n=2^\alpha m$ with $\alpha\ge1$ and $m$ odd, let $r$ be an odd divisor $r>1$ of $m$, or $r=\infty$, and let \textup{(T)} hold for $E=\{h\in H:\ r\mid h+d\}$ \textup{(}empty if $r=\infty$\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{it:dich-i} If $E=\emptyset$, then $H+d=xH$, $\operatorname{rad}(m)\mid d$, and $H$ contains some $K_f\ne\{1\}$ with $2^{\min(\alpha,2)}\operatorname{rad}(m)\mid f\mid n$.
\item\label{it:dich-ii} If $E\ne\emptyset$, then $r$ is a prime, $r\ge5$, $r\nmid d$, and $H$ maps onto $(\Z/r)^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:dich-i} By (T), the injective map $\tau$ sends $H$ into $H$, so $H+d=xH$. Reduce modulo a prime $s\mid m$ and sum over the image $\bar H$ of $H$: its elements cancel in pairs $\pm z$, so $\lvert \bar H\rvert d\equiv0\pmod s$ with $0<\lvert \bar H\rvert<s$, and $s\mid d$. So $\rho-1=-2d/x\equiv0\pmod{\operatorname{rad}(m)}$, and if $\alpha\ge2$, $\rho-1=-d(1+\rho)$ is divisible by $4$, as $d$ and $1+\rho$ are even. So $\rho\ne1$ lies in $K_{f_0}$, $f_0=2^{\min(\alpha,2)}\operatorname{rad}(m)$. By the Chinese remainder theorem $K_{f_0}$ is the product of the groups of units $\equiv1\pmod s$ modulo $s^{v_s(n)}$, $s\mid m$, cyclic of order $s^{v_s(n)-1}$, and of the group of units $\equiv1\pmod4$ modulo $2^\alpha$, cyclic of order $2^{\alpha-2}$ if $\alpha\ge2$ and trivial otherwise. These orders are pairwise coprime, so every subgroup of $K_{f_0}$ is a product of subgroups of the factors, that is, some $K_f$ with $f_0\mid f\mid n$; and $\langle\rho\rangle$ is such a $K_f\ne\{1\}$.

\labelcref{it:dich-ii} Let $h_0\in E$; then $d\equiv-h_0$ is a unit modulo $r$. Let $\bar H$ be the image of $H$ in $(\Z/r)^\times$ and $k=\lvert \bar H\rvert$; then $-d\in \bar H$. For $z\in \bar H\setminus\{-d\}$ the elements of $H$ above $z$ lie outside $E$, and $\tau$ maps them above $(z+d)/x$; so $z\mapsto(z+d)/x$ maps $\bar H\setminus\{-d\}$ injectively into $\bar H$, and
\[
(\bar H\setminus\{-d\})+d=x\bar H\setminus\{e\}
\]
for one $e\in x\bar H$. The sum $S_1$ of the elements of $\bar H$ is $0$ modulo $r$, as they cancel in pairs $\pm z$. Summing the two sides gives $kd\equiv-e\pmod r$, so $k$ is prime to $r$, as $d$ and $e$ are units. Let $s^a\,\Vert\,r$ and let $\mu$ be the image of $\bar H$ in $(\Z/s^a)^\times$, of order $k_s\mid k$, prime to $s$ and even. If $k_s=2$, then $-d\equiv\pm1\pmod s$, and $s$ divides one of the units $1\pm d$; so $k_s\ge4$, and by \cref{lem:powersums} the sum $S_2$ of the squares of the elements of $\bar H$, whose fibers over $\mu$ have equal size, is $\equiv0\pmod{s^a}$. Summing the squares of the two sides gives $S_2+2dS_1+kd^2\equiv x^2S_2-e^2$, that is, $k(k+1)d^2\equiv0\pmod{s^a}$, and $s^a\mid k+1$. Hence $r\mid k+1$, and as $k\le\varphi(r)\le r-1$, $k=r-1=\varphi(r)$: $r$ is a prime and $\bar H=(\Z/r)^\times$. Finally $k_s=r-1\ge4$, so $r\ge5$.
\end{proof}

\begin{lemma}\label{lem:caseii}
In \cref{lem:dich}\labelcref{it:dich-ii}, $H$ contains some $K_f\ne\{1\}$ with $f\mid n$.
\end{lemma}

\begin{proof}
Write $n=r^kn'$ with $r\nmid n'$. Let $B=H\cap K_r$, so that $E=h_0B$ is a coset of $B$, and $\phi(z)=(z+d)/x$, a bijection of $\Z/r$ with $\phi(-d)=0$.

\emph{Step 1: every odd prime $q\ne r$ of $n$ divides $d$.} Let $\bar H$ be the image of $H$ in $(\Z/q)^\times$, $k_q=\lvert \bar H\rvert$, and $H[\pi]$ the fiber of $H$ over $\pi\in \bar H$. If every fiber has an element outside $E$, then, as in \cref{lem:dich}\labelcref{it:dich-i}, $\bar H+d=x\bar H$ and $q\mid d$. Otherwise some fiber lies in the coset $E$, so $H\cap K_q\subset B$, and $\psi(h\bmod q)=h\bmod r$ is a well-defined homomorphism $\bar H\to(\Z/r)^\times$, onto by \cref{lem:dich}. Let $\kappa=\lvert\ker\psi\rvert$, so $k_q=\kappa(r-1)$, and let $\Pi_E=\psi^{-1}(-d)$ and $\Pi'=\psi^{-1}(d/x)$. For $\pi\notin\Pi_E$ the fiber $H[\pi]$ misses $E$, and $\tau$ maps it into $H$ above $(\pi+d)/x$ modulo $q$ and above $\phi(\psi(\pi))\ne\phi(0)=d/x$ modulo $r$. So $\pi\mapsto(\pi+d)/x$ maps $\bar H\setminus\Pi_E$ injectively into $\bar H\setminus\Pi'$, which has as many elements, and
\[
(\bar H\setminus\Pi_E)+d=x(\bar H\setminus\Pi')\quad\text{in }\Z/q .
\]
If $\kappa\ge2$, the sums over the cosets of $\ker\psi$ vanish by \cref{lem:powersums}, and summing gives $\kappa(r-2)d\equiv0\pmod q$ with $0<\kappa(r-2)<k_q<q$; so $q\mid d$. If $\kappa=1$, $\bar H$ is the group of $k_q$-th roots of unity, $k_q=r-1\ge4$, and $\Pi_E=\{\pi_0\}$, $\Pi'=\{\pi_1\}$. For $1\le j\le3$, $\sum_{z\in \bar H}(z+d)^j=k_qd^j$, and the $j$-th power sums of the two sides give
\[
k_qd^j-u^j+e^j\equiv0\pmod q,\qquad u=\pi_0+d,\ e=x\pi_1 .
\]
Suppose $q\nmid d$; also $q\nmid k_q$. Then $j=1$ gives $e=u-k_qd$, $j=2$ gives $k_qd\bigl((k_q+1)d-2u\bigr)\equiv0$, so $2u\equiv(k_q+1)d$, and $j=3$ then gives $k_qd^3(1-k_q^2)/4\equiv0$. So $q\mid(k_q-1)(k_q+1)$ with $3\le k_q-1<k_q+1\le q$, and $q=k_q+1=r$, which is excluded.

\emph{Step 2: translations.} For $h\in B$, $h+d\equiv x\not\equiv0\pmod r$, so $h\notin E$ and $\tau(h)\in H\cap K_r=B$; hence $\tau(B)=B$. For $u\in B$, the bijection $z\mapsto u\,\tau(u^{-1}\tau^{-1}(z))$ of $B$ is $z\mapsto z+(u-1)d/x$, as $\tau^{-1}(z)=1+x(z-1)$. So $B$ is stable under translation by the additive subgroup $f\Z/n$ generated by the $(u-1)d/x$, $u\in B$, and $1+f\Z/n=K_f\subset B\subset H$. If $(u-1)d\not\equiv0\pmod n$ for some $u\in B$, then $f\ne n$ and $K_f\ni1+f$ is not $\{1\}$.

\emph{Step 3: $B\not\subset K_q$ for every odd prime $q\ne r$ of $n$, and $B\not\subset K_4$ if $4\mid n$.} Let $q$ be such a prime, or $q=4$ when $4\mid n$, and suppose $B\subset K_q$. Then $\lambda(h\bmod r)=h\bmod q$ is a well-defined homomorphism $(\Z/r)^\times\to(\Z/q)^\times$, defined everywhere as $H$ maps onto $(\Z/r)^\times$. By Step~1, or for $q=4$ because $d$ and $1-h$ are even, $\tau(h)-h=d(1-h)/x\equiv0\pmod q$. For $z\in(\Z/r)^\times$, $z\ne-d$, an $h\in H$ above $z$ is not in $E$, and $\tau(h)$ lies above $\phi(z)$ with $\tau(h)\equiv h\pmod q$; so $\phi(z)/z=(1+d/z)/x\in\ker\lambda$. These values are all of $(\Z/r)^\times$ except $1/x$, so $\ker\lambda$ has at least $r-2>(r-1)/2$ elements, and $\lambda$ is trivial; but $\lambda(-1)=-1\ne1$.

\emph{Step 4.} If some odd prime $q\ne r$ has $v_q(d)<v_q(n)$, take $u\in B$ with $u\not\equiv1\pmod q$; if $4\mid n$ and $v_2(d)\le\alpha-2$, take $u\in B$ with $u\equiv3\pmod4$. In both cases $(u-1)d\not\equiv0\pmod n$, and Step~2 gives the lemma.

\emph{Step 5.} Otherwise $n'\mid2d$, so $\tau(h)\equiv h\pmod{n'}$ for every $h\in H$, as $1-h$ is even, and $\rho-1=-2d/x\equiv0\pmod{n'}$. Let $J=H\cap K_{n'}$, which contains $\rho$, and $\rho\not\equiv1\pmod r$, as $r\nmid2d$. Then $\tau$ maps $J\setminus E$ into $J$. Let $J_r$ be the image of $J$ in $(\Z/r)^\times$, of order $m_J\ge2$. If $-d\notin J_r$, then $J_r+d=xJ_r$, and summing gives $m_Jd\equiv0\pmod r$, impossible. So $-d\in J_r$, and as in \cref{lem:dich}\labelcref{it:dich-ii}, $(J_r\setminus\{-d\})+d=xJ_r\setminus\{e\}$ for one $e$. A subgroup of order $2$ would be $\{\pm1\}$, and $-d\equiv\pm1$ is excluded; so $m_J\ge3$, and the sums of the elements of $J_r$ and of their squares vanish modulo $r$ (\cref{lem:powersums}). The sums of the two sides and of their squares give $e\equiv-m_Jd$ and $m_J(m_J+1)d^2\equiv0\pmod r$, so $m_J=r-1$.

If $k=1$, reduction modulo $r$ is injective on $K_{n'}$, which has $r-1$ elements; so $K_{n'}=J\subset H$, and $K_{n'}\ne\{1\}$. Let $k\ge2$, and $B'=J\cap K_r$. As in Step~2, $\tau(B')=B'$ and $B'+(u-1)d/x=B'$ for $u\in B'$; if $B'\ne\{1\}$, an element $u\ne1$ of $B'$ has $u\not\equiv1\pmod{r^k}$ and so $(u-1)d\not\equiv0\pmod n$, which gives the lemma. If $B'=\{1\}$, then $J$ has $r-1$ elements and is the subgroup of order $r-1$ of $K_{n'}\cong(\Z/r^k)^\times$, whose power sums of degrees $1$ to $r-2$ vanish modulo $r^k$ (\cref{lem:powersums}). With $h_0'\in J$ above $-d$ and $e_0\in J$ outside $\tau(J\setminus\{h_0'\})$, $(J\setminus\{h_0'\})+d=x(J\setminus\{e_0\})$, and the computation of Step~1 modulo $r^k$, with $k_q=r-1\equiv-1$ and $d$ units modulo $r$, gives $r^k\mid(1-k_q)(1+k_q)=r(2-r)$, which is impossible.
\end{proof}

At odd $N$ up to three numerators share primes with $N$, and the exceptional $h$ lie in up to three cosets. Let $N>1$ be odd, $H$, $d$, $x$, $\tau$ as above with $n=N$, and $n_1,n_2,n_3>1$ divisors of $N$ with $\operatorname{lcm}(n_i,n_j)=N$ for $i\ne j$; put $e_i=N/n_i$, which are pairwise coprime, $E_i=\{h\in H:\ n_i\mid h+d\}$, $E=E_1\cup E_2\cup E_3$ and $B_m=H\cap K_m$, $B_i=B_{n_i}$. Then each $E_i$ is empty or a coset of $B_i$; $E_i\cap E_j\subset\{-d\}$ for $i\ne j$; $d$ is prime to $n_i$ if $E_i\ne\emptyset$; for each prime $s\mid N$ at most one $i$ has $s\nmid n_i$; and $-d\not\equiv\pm1$ modulo every prime of $N$, as $1\pm d$ are units.

\begin{lemma}\label{lem:lift}
Let $n>1$ be odd, $r>1$ a divisor of $n$, and let \textup{(T)} hold for $E=\{h\in H:\ r\mid h+d\}$. Then $H$ contains $K_f$ for a proper divisor $f$ of $n$, and if $E\ne\emptyset$, $r$ is a prime, $r\ge5$, $r\nmid d$, and $H$ maps onto $(\Z/r)^\times$.
\end{lemma}

\begin{proof}
Reduction is an isomorphism $(\Z/2n)^\times\to(\Z/n)^\times$. Let $\tilde H$ be the preimage of $H$ and $\tilde d$ the even lift of $d$; then $1\pm\tilde d$ are units, $2\tilde d\not\equiv0\pmod{2n}$, $(1-\tilde d)/(1+\tilde d)\in\tilde H$, and (T) holds for $\tilde H$, $\tilde d$ and the set of $\tilde h\in\tilde H$ with $r\mid\tilde h+\tilde d$. \Cref{lem:dich,lem:caseii} at the modulus $2n$ give $\tilde K\subset\tilde H$, $\tilde K\ne\{1\}$, the units $\equiv1$ modulo some $f\mid2n$, which we may take odd as units modulo $2n$ are odd; it reduces to $K_f\subset H$, $K_f\ne\{1\}$, so $f$ is a proper divisor of $n$. The rest is \cref{lem:dich}\labelcref{it:dich-ii}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fiber}
Let $m\mid N$, $B=B_m$, and $a\in H$ with $aB\cap E=\emptyset$, and let \textup{(T)} hold for $E$. Then $B+(u-1)d/a=B$ for every $u\in B$, and $K_f\subset H$ with $f=\gcd\bigl(N,\{(u-1)d:\ u\in B\}\bigr)$. If $d$ is a unit and $B\ne\{1\}$, then $f$ is a proper divisor of $N$.
\end{lemma}

\begin{proof}
By (T), $\tau$ maps $aB$ injectively into $H$, and its image is $\equiv(a+d)/x\pmod m$, so it is the coset $\tau(a)B$: $aB+d=x\tau(a)B$. Multiplying by $u\in B$ gives $aB+ud=aB+d$, so $B+(u-1)d/a=B$. As in Step~2 of \cref{lem:caseii}, $1+f\Z/N=K_f\subset B$. If $d$ is a unit and $u\ne1$, then $(u-1)d\not\equiv0$.
\end{proof}

\begin{lemma}\label{lem:moments}
Let $s$ be a prime, $\mu\subset(\Z/s)^\times$ the subgroup of order $k\ge5$, $d,x\in(\Z/s)^\times$ with $-d\in\mu$, and suppose that $(\mu\setminus\{-d,\pi\})+d\subset x\mu$ for some $\pi\in\mu$, $\pi\ne-d$. Then $k=s-1$.
\end{lemma}

\begin{proof}
Here $s\ge7$. Let $f_1,f_2$ be the two elements of $x\mu$ outside $(\mu\setminus\{-d,\pi\})+d$, and $c=\pi+d$. The power sums of degree $1\le j\le k-1$ over $\mu$ vanish, so
\[
kd^j-c^j+f_1^j+f_2^j=0\quad\text{in }\Z/s,\qquad1\le j\le k-1 .
\]
For $R(T)=(1-dT)^k(1-f_1T)(1-f_2T)/(1-cT)$ in $(\Z/s)[[T]]$ this says $TR'/R\equiv0\pmod{T^k}$, and as $1,\dots,k-1$ are invertible modulo $s$, $R\equiv1\pmod{T^k}$, that is, $(1-dT)^k(1-\sigma_1T+\sigma_2T^2)\equiv1-cT\pmod{T^k}$ with $\sigma_1=f_1+f_2$, $\sigma_2=f_1f_2$. The coefficients of $T^2$, $T^3$, $T^4$ vanish, so $(1,\sigma_1/d,\sigma_2/d^2)$ lies in the kernel of the matrix with rows $\bigl(\binom kj,\binom k{j-1},\binom k{j-2}\bigr)$, $j=2,3,4$, modulo $s$, whose determinant is $k^2(k+1)^2(k-1)(k+2)/144$. As $s\ge7$ and $k\le s-1$, $s$ divides $k+1$ or $k+2$; and $s=k+2$ would give $k\mid k+1$. So $s=k+1$.
\end{proof}

\begin{proposition}\label{prop:three}
If \textup{(T)} holds for $E=E_1\cup E_2\cup E_3$, then $H$ contains $K_f$ for a proper divisor $f$ of $N$.
\end{proposition}

\begin{proof}
Suppose not; at odd $N$, $K_f\ne\{1\}$ for every proper divisor $f$, so $H$ contains no $K_f\ne\{1\}$.

\emph{If $d$ is not a unit,} at most one $E_i$ is non-empty, as $d$ is prime to $n_i$ when $E_i\ne\emptyset$ and $\operatorname{lcm}(n_i,n_j)=N$. If $E_i\ne\emptyset$, then $E=E_i$, and if all are empty, then $-d\notin H$ and $E=\{h\in H:\ N\mid h+d\}$; in both cases \cref{lem:lift} gives a contradiction.

\emph{Let $d$ be a unit.} By \cref{lem:fiber}, for every $m\mid N$ with $B_m\ne\{1\}$, every coset of $B_m$ in $H$ meets $E$. For a prime $s\mid N$ let $A_s=B_s$ and $\bar H$ the image of $H$ in $(\Z/s)^\times$. If $A_s\ne\{1\}$, there is exactly one $i_0$ with $s\nmid n_{i_0}$, and $B_{i_0}$ maps onto $\bar H$. Indeed, $A_s$ meets some $E_i$, in an $h\equiv1\pmod s$; $s\mid n_i$ would give $x\equiv0\pmod s$, so $s\nmid n_i$, and $i_0=i$ is unique. For $\pi\in \bar H\setminus\{-d\}$ the coset of $A_s$ above $\pi$ meets $E$, not in the $E_j$ with $s\mid n_j$, which lie above $-d$; so it meets $E_{i_0}$. So a coset of the image of $B_{i_0}$ contains $\bar H\setminus\{-d\}$, and as $1,-1,-d$ are distinct modulo $s$, it is all of $\bar H$.

\emph{Case 1: $A_s\ne\{1\}$ for every prime $s$ of $N$.} Then $s^{v_s(N)}\mid e_{i_0(s)}$ for every $s$, so $N=e_1e_2e_3$. Take $i$ with $e_i>1$; then $B_i\ne\{1\}$, and the coset $B_i$ meets some $E_l$: an $h\equiv1\pmod{n_i}$ with $h\equiv-d\pmod{n_l}$, so $\gcd(n_i,n_l)$ divides the unit $x$. Hence $l\ne i$, and the third index $k$ has $e_k=\gcd(n_i,n_l)=1$: $N=e_ie_l$ with $n_i=e_l>1$ and $n_l=e_i$. In $G=(\Z/e_i)^\times\times(\Z/e_l)^\times$, $B_i=H\cap((\Z/e_i)^\times\times1)$, $E_i$ is the set of elements of $H$ with second coordinate $-d$, $E_l$ those with first coordinate $-d$, and $E_k\subset\{(-d,-d)\}$. A prime of $e_l$ gives $B_l\ne\{1\}$, and the cosets of $B_l$ are the fibers of the first projection; each fiber over $a\ne-d$ meets $E$, hence $E_i$, so $(a,-d)\in H$ for every $a\ne-d$ in the first projection $H_i$ of $H$. As in the previous paragraph, $H_i\times1\subset H$, so $H=H_i\times H_l$ and $-d\in H_l$. For $b\in H_l$ with $b\not\equiv-d$, $(1,b)\notin E$, so $b+d$ is a unit modulo $e_l$ and $(b+d)/x\in H_l$; \cref{lem:lift} at the modulus $e_l$ with $r=e_l$ makes $e_l$ a prime and $H_l=(\Z/e_l)^\times$. Then $K_{e_i}=1\times(\Z/e_l)^\times\subset H$, a contradiction.

\emph{Case 2: $A_{s_0}=\{1\}$ for some prime $s_0$.} Then $H$ embeds in $(\Z/s_0)^\times$ and is cyclic, and for the at least two $i$ with $s_0\mid n_i$, $B_i=\{1\}$ and $\lvert E_i\rvert\le1$. Suppose first $B_i\ne\{1\}$ for some $i$. Every coset of $B_i$ meets $E$, and $H/B_i$, the image of $H$ modulo $n_i$, contains $-1\ne1$. If $E_i\ne\emptyset$, the image contains the distinct elements $1,-1,-d$, so there are at least three cosets, each met by the coset $E_i$ or by one of the at most two points of $E_j\cup E_k$; so the image has order $3$, which is odd, although it contains $-1\ne1$. So $E_i=\emptyset$, $[H:B_i]=2$, and the two other $E_j=\{h_j\}$, $E_k=\{h_k\}$ lie in different cosets; but $h_j\equiv-d\equiv h_k\pmod{s_0}$, so $h_j=h_k$.

Suppose now every $B_i=\{1\}$. If $-d\in H$, or $-d\notin H$ and at most one $E_i$ is non-empty, $E$ is $\{h\in H:\ r\mid h+d\}$ for $r=N$ or $r=n_i$, and \cref{lem:lift} gives a contradiction. Otherwise $E_i=\{h_i\}$ and $E_j=\{h_j\}$ with $i\ne j$ and $h_i\ne h_j$. Then $A_s=\{1\}$ for every prime $s$ of $N$, by the first paragraph of the case $d$ a unit, so $H$ embeds modulo every prime of $N$, and no prime divides both $n_i$ and $n_j$; so $N=e_ie_j$, $n_i=e_j$ and $n_j=e_i$ are coprime and greater than $1$, $n_k=N$ and $E_k=\emptyset$. For a prime $s\mid e_j$, modulo $s$ the group $H$ is the subgroup $\mu$ of order $\lvert H\rvert$, $h_i\equiv-d$, and $(\mu\setminus\{-d,h_j\})+d\subset x\mu$ by (T). Here $\lvert H\rvert\ge4$ is even, as $\rho\notin\{\pm1\}$. If $\lvert H\rvert\ge6$, \cref{lem:moments} gives $s=\lvert H\rvert+1$, and the same holds for the primes of $e_i$; so $N$ is a power of one prime, against $N=e_ie_j$. If $\lvert H\rvert=4$, then $\rho^2=-1$, so $d^2=-1$ and $\rho=(1-d)^2/(1-d^2)=-d$, and $-d\in H$, which is excluded.
\end{proof}

\begin{proof}[End of the proof of \cref{thm:witness}]
Recall that $H$ is closed, of conductor $N'$, and that $d=x-1$. Here $1+d=x$ and $1-d=2-x$ are units, $2d\not\equiv0$ and $\rho\in H$ (\cref{lem:link}). Let $N$ be even, $p_e$ the even numerator, and $r=n_e$ if $n_e$ is odd and $r=\infty$ otherwise; as $h+d$ is odd for $h\in H$ and $n_i$ is even for the odd numerators, $n_i\mid h+d$ for some $i$ only if $r\mid h+d$. By \cref{lem:link}, (T) holds for $E=\{h\in H:\ r\mid h+d\}$, and \cref{lem:dich,lem:caseii} give some $K_f\ne\{1\}$ in $H$. Let $N$ be odd. The $n_i$ are greater than $1$ and $\operatorname{lcm}(n_i,n_j)=N/\gcd(g_i,g_j)=N$; by \cref{lem:link}, (T) holds for $E=E_1\cup E_2\cup E_3$, and \cref{prop:three} gives some $K_f\ne\{1\}$ in $H$. In both cases this contradicts $c=N'$.
\end{proof}

\section{Triangles without a witness}\label{sec:witness-free}

This section lists the triangles without a witness for $N>58$ and proves condition (12). For even $N$ we write $\nu=N/2$. The families are
\begin{gather*}
\mathcal A_d=\tri1{(N-d)/2-1}{(N+d)/2}N\quad(d\mid N,\ N/d\ge3\text{ odd}),\\
\Lambda=\tri1{(\nu-1)/2}{(3\nu-1)/2}N\quad(\nu\text{ odd}),\\
\Gamma_1=\tri1{\nu-2}{\nu+1}N,\quad \Theta_0=\tri2{\nu-3}{\nu+1}N\quad(4\mid N),\\
\Gamma_2=\tri2{N/4-1}{3N/4-1}N\quad(8\mid N),\\
\Theta_1=\tri14{N-5}N,\quad \Theta_2=\tri4{\nu-5}{\nu+1}N\quad(N\equiv4\ (\mathrm{mod}\ 8)),\\
\Theta_3=\tri4{\nu-3}{\nu-1}N,\quad \Gamma_4=\tri4{N/4-2}{3N/4-2}N\quad(N\equiv4\ (\mathrm{mod}\ 8)),
\end{gather*}
and the family $\mathcal B$ of the triangles
\[
\mathcal B_{k,d}=\tri k{\nu-\nu/d-k}{\nu+\nu/d}N,
\]
where $N$ is even, $d\ge5$ is an odd divisor of $N$ with $d\mid2k-1$, $k$ is an odd prime not dividing $N$, $k\le N/(2d)$, and every prime $\ell<2k$ with $\ell\ne k$ and $\ell\not\equiv1\pmod d$ divides $N$. We write $\mathcal B_k=\mathcal B_{k,2k-1}$. The member $\mathcal A_{N/3}$ of $\mathcal A$ has the numerator $2N/3$; $\mathcal A_d$ with $d=2$ is $\Gamma_1$ in form, but $N/2$ is odd there and even on $\Gamma_1$.

\begin{proposition}\label{prop:nowitness}
Let $N>58$ and let $\Delta$ be scalene and not in \eqref{eq:list}. If $\Delta$ has no witness, then it has a numerator $2N/3$, or it is $\mathcal A_d$ with $N/d\ge5$, or it lies in one of the other nine families above.
\end{proposition}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{4.2cm}>{\raggedright\arraybackslash}p{5.3cm}@{}}
\toprule
family & source & treated by\\\midrule
$\mathcal A_d$, $N/d\ge5$ & \cite[Theorem~4.1(a)]{P21} & \cref{thm:A1-dense} ($d=1$), \cref{thm:Ad-dense} ($d\ge3$), \cref{thm:doubling} ($d=2$)\\
$\mathcal B_{k,d}$ & \cite[Theorem~4.1(a), (b)]{P21} & \cref{thm:B-family}, \cref{prop:sixteen}\\
$\Gamma_1$, $\Theta_0$, $\Theta_2$ & \cite[Theorem~4.1(a)]{P21} & \cref{thm:Gamma1}; \cref{thm:s12}, \cref{thm:theta}\ref{it:th-0}; \cref{thm:theta}\ref{it:th-12}\\
$\Theta_3$ & \cite[Theorem~1.7]{P23} & \cref{thm:theta}\ref{it:th-3}\\
$\Theta_1$, $\Lambda$, $\Gamma_2$, $\Gamma_4$ & \cite[Theorem~4.1]{LNZ} & \cref{thm:theta}\ref{it:th-12}; \cref{thm:B-shape}; \cref{thm:Gamma2}; \cref{thm:Gamma4}\\
numerator $2N/3$ & & \cref{thm:twothirds}\\\bottomrule
\end{tabular}
\caption{The triangles without a witness for $N>58$, off \eqref{eq:list}, where each family is found, and the statements that treat it. The denominators $2^j$, $2P$ and $3P$ are treated in \cref{sec:conductors}, and $N\le400$ in \cref{sec:small}.}\label{tab:nowitness}
\end{table}

\begin{proof}
We sort by the largest numerator $p_3$. If $\Delta$ is acute, Part~I lists the triangles without a witness \cite[Theorem~1.7]{P23}; the scalene ones with $N>42$ are the $\Theta_3$ with $N\equiv4\pmod8$. If $\Delta$ is right, then after renumbering $\Delta=\tri a{\nu-a}\nu N$ with $a$ odd and prime to $N$, and by Proposition~10.1 of Part~I, whose proof is Apisa's argument for his Lemma~7.4 \cite{Apisa}, $\Delta$ has a witness unless $a\in\{1,\nu-1,\nu-2\}$; these are $\tri1k{k+1}{(2k+2)}$ and $\tri2{2k+1}{2k+3}{(4k+6)}$, which are in \eqref{eq:list} \cite[Proposition~10.1]{P23}.

If $N/2<p_3\le2N/3$, let $s=2p_3-N$. By \cite[Theorem~4.1(a)]{P21} the triangles without a witness are the family $\mathcal A$ of that paper ($p_1=1$, $s\mid N$, $N/s$ odd), which is $\mathcal A_d$ with $d=s$; its family $\mathcal B$ ($s\mid N$, $d=N/s$ odd, $2\le p_1\le s/2$, and a condition on the units $a$ with $2a\not\equiv2$ and $[ap_1]<2p_1$); its family $\mathcal C$, which consists of $\Gamma_1$ and $\Theta_0$ at $4\mid N$ and $\Theta_2$ at $N\equiv4\pmod8$; and thirty triangles with $N\le48$. A member of that family $\mathcal B$ has $p_3=\nu+\nu/d$ and $p_2=\nu-\nu/d-k$ with $k=p_1$, and by \cite[Theorem~4.1(b)]{P21}: if $\gcd(k,N)>1$, then $k=3$ and $N=3s$, so $d=3$; if $\gcd(k,N)=1$, then $k$ is prime, $d\mid2k-1$, and every prime $\ell<2k$ with $\ell\ne k$ and $\ell\not\equiv1\pmod d$ divides $N$. The members of $\mathcal A$ with $N/d=3$ and those of $\mathcal B$ with $d=3$ have $p_3=2N/3$. Let $d\ge5$. Then $\gcd(k,N)=1$; $\ell=2$ is a prime $<2k$, $\not\equiv1\pmod d$, and $\ne k$ unless $k=2$, which would give $d\mid3$; so $N$ is even, $k\ge3$ is odd, $k\le s/2=N/(2d)$, and $\Delta=\mathcal B_{k,d}$.

If $p_3>2N/3$, then by \cite[Theorem~4.1]{LNZ} the triangles without a witness are $\tri11{N-2}N$, $\tri12{N-3}N$ at even $N$, which is in \eqref{eq:list}, $\Theta_1$ at $N\equiv4\pmod8$, $\Lambda$, $\Gamma_2$ at $8\mid N$, $\Gamma_4$ at $N\equiv4\pmod8$, and seven triangles with $N\le42$. On obtuse triangles the witness of \cite{P21} and \cite{LNZ}, a unit $a$ with $2a\not\equiv2$ such that $[ap_i]<[2p_i]$ for two indices $i$, is ours \cite[Lemma~2.7]{P23}. As $N>58$, the single triangles do not occur.
\end{proof}

\subsection{Condition (12)}\label{ssec:twelve}

\begin{proposition}\label{prop:twelve}
Let $12\mid N$, $N>58$, and let $\Delta$ be scalene with no numerator $N/3$ or $2N/3$. Then every closed $S\ni1$ with $S\cap G\supset H_{12}$ is $F$. So $\Delta$ satisfies \textup{(12)}.
\end{proposition}

Throughout this subsection $12\mid N$, $N_3=N/3$, $v=v_3(N)$, and $\Delta$ is scalene with no numerator $N/3$ or $2N/3$. The subgroups of $G$ containing $H_{12}$ correspond to the subgroups of $(\Z/12)^\times/\{\pm1\}$, a group of order $2$, so they are $H_{12}$ and $G$. By \cref{thm:units}, a closed $S$ with $S\cap G=G$ is $F$, as $N>30$. So \cref{prop:twelve} says that no closed $S\ni1$ has $S\cap G=H_{12}$.

For a unit $\beta$ modulo $N_3$ the character $3\beta$ is well defined modulo $N$, $\gcd(3\beta,N)=3$, and every element of $O_3$ has this form. It lies in $\Phi\cup-\Phi$, since $3\beta p_i\equiv0\pmod N$ would mean $N_3\mid p_i$, and it is odd, since $\beta$ is odd ($4\mid N_3$). So $O_3\subset F$. An \emph{instance} is a pair $(x,\beta)$ of a holomorphic unit $x\equiv2\pmod3$ and a unit $\beta$ modulo $N_3$ such that $3\beta$ is holomorphic, $\beta\equiv-x\pmod4$, and $1-x-3\beta$ is a unit.

\begin{lemma}\label{lem:tw-inst}
Let $S\ni1$ be closed with $S\cap G\supset H_{12}$. If $v=1$ and an instance exists, or if $v\ge2$ and there are instances $(x,\beta)$ and $(x_2,\beta_2)$ with $\beta\not\equiv\beta_2\pmod3$, then $S\cap G=G$.
\end{lemma}

\begin{proof}
Suppose $H=S\cap G=H_{12}$. For an instance $(x,\beta)$ let $b=3\beta$ and $a'=1-x-b$, a unit. Modulo $3$, $a'\equiv1-2-0=-1$. Modulo $4$, $b\equiv-\beta\equiv x$, so $a'\equiv1-2x\equiv-1$, as $x$ is odd. So $a'\equiv-1\pmod{12}$ and $a'\in H_{12}\subset S$. Rule \labelcref{it:rule} with $u=x$, the holomorphic $x\in xS$, $a'$ and the holomorphic $b=1-x-a'$ gives $b\in xS$, that is $x^{-1}b\in S\cap O_3$.

Let $v=1$. By \cref{lem:structure}, $K_{N_3}\subset H$. As $3\nmid N_3$ and $4\mid N_3$, the Chinese remainder theorem gives a unit $u\equiv1\pmod{N_3}$ with $u\equiv2\pmod3$; then $u\equiv5\pmod{12}$, so $u\notin H_{12}$, a contradiction.

Let $v\ge2$, so $12\mid N_3$. By \cref{lem:structure}, $S\cap O_3$ is one $H$-orbit, so $x_2^{-1}\cdot3\beta_2\equiv h\,x^{-1}\cdot3\beta\pmod N$ for some $h\in H_{12}$, that is $\beta_2\equiv hx_2x^{-1}\beta\pmod{N_3}$. Modulo $4$, $\beta\equiv-x$ and $\beta_2\equiv-x_2$ give $h\equiv1\pmod4$, so $h\equiv1\pmod{12}$. Modulo $3$, $x\equiv x_2\equiv2$ then gives $\beta_2\equiv\beta$, a contradiction.

So $H\ne H_{12}$, and $H=G$ as $H\supset H_{12}$.
\end{proof}

To produce instances we count holomorphic units in congruence classes modulo $4$, $3$ and $12$, at the level $N$ and at the level $N_3$. For $n\ge2$, a \emph{triple modulo $n$} is $(p_1,p_2,p_3)\in\Z^3$ with $p_1+p_2+p_3\equiv0\pmod n$, $n\nmid p_j$ for each $j$, and $\gcd(p_1,p_2,p_3,n)=1$. Put $g_j=\gcd(p_j,n)$, $n_j=n/g_j\ge2$ and $q_j=p_j/g_j$, a unit modulo $n_j$. For a unit $\beta$ modulo $n$ put $s(\beta)=3-2\sum_j\{\beta p_j/n\}$, and call $\beta$ \emph{holomorphic for the triple} if $s(\beta)=1$.

\begin{lemma}\label{lem:tw-triple}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:tt-s} For a triple modulo $n$ and a unit $\beta$, $s(\beta)\in\{1,-1\}$, $s(-\beta)=-s(\beta)$, and $s(\beta)=\sum_js_j(\beta)$ with $s_j(\beta)=1-2\{\beta q_j/n_j\}$.
\item\label{it:tt-lcm} $\operatorname{lcm}(n_i,n_j)=n$ for $i\ne j$.
\item\label{it:tt-N} The numerators of $\Delta$ form a triple modulo $N$, and a unit is holomorphic for it if and only if it is a holomorphic character. They also form a triple modulo $N_3$, and a unit $\beta$ modulo $N_3$ is holomorphic for it if and only if the character $3\beta$ is holomorphic.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:tt-s} Each $\{\beta p_j/n\}$ lies in $(0,1)$, as $\beta$ is a unit and $n\nmid p_j$, and their sum is an integer, as $\beta\sum_jp_j\equiv0$; so it is $1$ or $2$, and $s=\pm1$. Then $\{-t\}=1-\{t\}$ for $t\notin\Z$ gives $s(-\beta)=-s(\beta)$, and $\beta p_j/n=\beta q_j/n_j$. \ref{it:tt-lcm} A common divisor of $g_i$ and $g_j$ divides $p_i$, $p_j$ and $n$, hence $p_k\equiv-p_i-p_j\pmod n$, hence $\gcd(p_1,p_2,p_3,n)=1$. So $\gcd(g_i,g_j)=1$ and $\operatorname{lcm}(n/g_i,n/g_j)=n/\gcd(g_i,g_j)=n$. \ref{it:tt-N} At level $N$: $0<p_j<N$, $\sum_jp_j=N$, and a unit $x$ is holomorphic if and only if $\sum_j\{xp_j/N\}=1$. At level $N_3$: $N_3\nmid p_j$ as $p_j\notin\{N/3,2N/3\}$, $\sum_jp_j\equiv0\pmod{N_3}$, $\gcd(p_1,p_2,p_3)=1$, and $\{3\beta p_j/N\}=\{\beta p_j/N_3\}$; as $3\beta\in\Phi\cup-\Phi$, it is holomorphic if and only if $\sum_j\{3\beta p_j/N\}=1$.
\end{proof}

A \emph{datum} on $n$ is $\mathfrak t=(m,c,E,e)$: $m\in\{1,3,4,12\}$ with $m\mid n$; $c$ a unit modulo $m$; $E$ a set of primes $\ell\ge5$ dividing $n$; and $e=(e_\ell)_{\ell\in E}$ with $e_\ell\not\equiv0\pmod\ell$. Its \emph{congruence set} is
\[
C(n;\mathfrak t)=\{y\in(\Z/n)^\times:\ y\equiv c\ (\mathrm{mod}\ m),\ y\not\equiv e_\ell\ (\mathrm{mod}\ \ell)\text{ for }\ell\in E\},
\]
of size $\lvert C(n;\mathfrak t)\rvert=\frac{\varphi(n)}{\varphi(m)}\prod_{\ell\in E}\frac{\ell-2}{\ell-1}>0$.
For $n'\mid n$ with $n'\ge2$, the \emph{restriction} $\mathfrak t|n'$ keeps the factor $4$ of $m$ if $4\mid n'$, the factor $3$ of $m$ if $3\mid n'$, the primes of $E$ that divide $n'$, and the same classes; for a unit $q$ modulo $n'$, $q\mathfrak t|n'$ multiplies $c$ and every $e_\ell$ by $q$. Let $\alpha(n;\mathfrak t)$ be the average of $1-2y/n$ over $y\in C(n;\mathfrak t)$, $y$ read in $(0,n)$, and $A^\sharp(n)$ the maximum of $-\alpha(n;\mathfrak t)$ over all data on $n$. The map $y\mapsto n-y$ shows $\alpha(n;(1,1,\emptyset,\emptyset))=0$, so $A^\sharp(n)\ge0$. Let $\varpi$ be the multiplicative function of $n\ge2$ with $\varpi(2)=2$, $\varpi(2^k)=2^{2-k}$ for $k\ge2$, $\varpi(3^k)=3^{1-k}$ and $\varpi(\ell^k)=3/(\ell^{k-1}(\ell-2))$ for $\ell\ge5$.

\begin{lemma}\label{lem:tw-count}
For a triple modulo $n$ and a datum $\mathfrak t$ on $n$, with $C=C(n;\mathfrak t)$, the number of $\beta\in C$ holomorphic for the triple is
\[
\tfrac12\lvert C\rvert\,(1+\alpha_1+\alpha_2+\alpha_3),\qquad \alpha_j=\alpha\bigl(n_j;\,q_j\mathfrak t|n_j\bigr).
\]
In particular, if no $\beta\in C$ is holomorphic for the triple, then $A^\sharp(n_1)+A^\sharp(n_2)+A^\sharp(n_3)\ge1$.
\end{lemma}

\begin{proof}
This is the count of \cref{lem:U3}, with $n$, $n_j$, $C$ and the sum $s(\beta)=\sum_js_j(\beta)$ of \cref{lem:tw-triple}\ref{it:tt-s} in place of $N$, $N_j$, $C'$ and $s(x)$. Reduction modulo $n_j$ carries the uniform measure on $C$ to the uniform measure on $C_j=C(n_j;\mathfrak t|n_j)$, prime by prime, as there. The one new condition, $y\equiv c\pmod4$ when $4\mid m$, is kept by $\mathfrak t|n_j$ when $4\mid n_j$, and when $4\nmid n_j$ the factor of $(\Z/n_j)^\times$ at $2$ is trivial. As $w$ runs over $C_j$, $y=wq_j$ runs over $C(n_j;q_j\mathfrak t|n_j)$, with $\{wq_j/n_j\}=y/n_j$ for $y$ read in $(0,n_j)$. So the average of $s_j$ over $C$ is $\alpha_j$. If the number is $0$, then $\alpha_1+\alpha_2+\alpha_3=-1$, and $-\alpha_j\le A^\sharp(n_j)$.
\end{proof}

\begin{lemma}\label{lem:tw-radical}
Let $\mathfrak t=(m,c,E,e)$ be a datum on $n$ and $\hat n=\operatorname{lcm}(m,\operatorname{rad}n)$. Then $\alpha(n;\mathfrak t)=(\hat n/n)\,\alpha(\hat n;\mathfrak t)$ and $\lvert\alpha(n;\mathfrak t)\rvert\le\varpi(n)$. Hence $A^\sharp(n)\le\varpi(n)$, and $A^\sharp(n)$ is the maximum over $m\in\{1,3,4,12\}$ with $m\mid n$ of $(\hat n_m/n)A^\sharp_m(\hat n_m)$, where $\hat n_m=\operatorname{lcm}(m,\operatorname{rad}n)$ and $A^\sharp_m$ is the maximum of $-\alpha$ over the data with that $m$.
\end{lemma}

\begin{proof}
With $((t))$ as in \cref{lem:hermite}, $1-2y/n=-2((y/n))$ for $0<y<n$, so $\alpha(n;\mathfrak t)=-2\sum_{y\in C}((y/n))/\lvert C\rvert$ with $C=C(n;\mathfrak t)$. The proof of \cref{lem:U5} gives its formula for $\sum_{y\in C}((y/n))$, with $q_\delta=m\delta$, $R_\delta$ the product of the primes of $n$ not dividing $q_\delta$, and $\gamma_\delta$ the class modulo $q_\delta$ that is $\equiv c\pmod m$ and $\equiv e_\ell\pmod\ell$ for $\ell\mid\delta$. The right-hand side depends on $n$ only through its set of primes. Among the $n$ with a given set of primes and $m\mid n$, $\lvert C\rvert$ is proportional to $n$, and $\hat n$ has the primes of $n$, with $m\mid\hat n\mid n$. This gives $\alpha(n;\mathfrak t)=(\hat n/n)\alpha(\hat n;\mathfrak t)$. For the bound, each term of the formula has absolute value at most $\frac12$, and there are $\sum_\delta2^{\omega(R_\delta)}=2^{\omega(n)-\omega(m)}(3/2)^{\lvert E\rvert}$ terms. With $\varphi(m)=2^{\omega(m)}$ for the four values of $m$,
\[
\lvert\alpha(n;\mathfrak t)\rvert\le\frac{2^{\omega(n)}}{\varphi(n)}\prod_{\ell\in E}\frac{3(\ell-1)}{2(\ell-2)}.
\]
Each factor is larger than $1$, so the bound is largest when $E$ is the set of all primes $\ell\ge5$ of $n$, where it is $\varpi(n)$: the factor of $\ell^k$ is $2/\varphi(2^k)$ at $\ell=2$, $2/\varphi(3^k)$ at $\ell=3$, and $3/(\ell^{k-1}(\ell-2))$ at $\ell\ge5$.
\end{proof}

\begin{proposition}\label{prop:comp-twelve}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:c12-values} $A^\sharp(n)\le5/6$ for every $n\ge2$, with equality only at $n=12$, and $B^\sharp=\{n:\ A^\sharp(n)\ge1/12\}$ has $76$ elements, the largest $1{,}020$, listed with their values in the supplement (\S S8).
\item\label{it:c12-levels} Let $\bar A(n)=A^\sharp(n)$ if $\varpi(n)\ge1/12$ and $\bar A(n)=\varpi(n)$ otherwise. The integers $n=\operatorname{lcm}(n_1,n_2)$ with $n_1,n_2\in B^\sharp$, $A^\sharp(n_1)\ge A^\sharp(n_2)$ and $A^\sharp(n_1)+2A^\sharp(n_2)\ge1$, for which some $n_3\ge2$ dividing $n$ with $\operatorname{lcm}(n_3,n_1)=\operatorname{lcm}(n_3,n_2)=n$ has $A^\sharp(n_1)+A^\sharp(n_2)+\bar A(n_3)\ge1$, form the set $\mathcal N_0$ of the $39$ integers
\[
\begin{aligned}
&3,\ 4,\ 6,\ 8,\ 12,\ 15,\ 18,\ 20,\ 24,\ 28,\ 30,\ 36,\ 42,\\
&48,\ 60,\ 66,\ 72,\ 84,\ 90,\ 96,\ 108,\ 120,\ 132,\ 156,\ 168,\ 180,\\
&204,\ 228,\ 240,\ 252,\ 264,\ 276,\ 300,\ 336,\ 396,\ 420,\ 660,\ 924,\ 1{,}020.
\end{aligned}
\]
\item\label{it:c12-inst} Let $12\mid N$, $N>58$, with $N$ or $N/3$ in $\mathcal N_0$, other than $60$, $72$, $108$ and $180$, and $\Delta$ a scalene triangle at $N$ with $\gcd(p_1,p_2,p_3)=1$ and no numerator $N/3$ or $2N/3$. If $9\nmid N$, an instance exists; if $9\mid N$, there are instances $(x,\beta)$ and $(x_2,\beta_2)$ with $\beta\not\equiv\beta_2\pmod3$.
\item\label{it:c12-closure} At $N=60$, $72$, $108$ and $180$, for every such triangle, the smallest closed set containing $H_{12}$ is $F$.
\end{enumerate}
\end{proposition}

We find these facts as follows. By \cref{lem:tw-radical}, $A^\sharp(n)\le\varpi(n)$; every prime power factor of $\varpi$ other than $\varpi(2)=2$ is at most $1$ and tends to $0$ with the prime power, so the $n$ with $\varpi(n)\ge1/12$ are finitely many: $394$ of them, the largest $30{,}030$. For each of them $A^\sharp(n)$ is computed exactly from the formula in the proof of \cref{lem:tw-radical}, at the levels $\hat n_m$, over all data; every other $n$ has $A^\sharp(n)<1/12$. This gives \ref{it:c12-values}, and \ref{it:c12-levels} is a finite search. For \ref{it:c12-inst} the instances are listed by enumeration, and for \ref{it:c12-closure} the closure of $H_{12}$ is computed by iterating the rules until nothing is added \cite{Record}.

\begin{lemma}\label{lem:tw-nonempty}
If $n\notin\mathcal N_0$, then for every triple modulo $n$ and every datum $\mathfrak t$ on $n$, the set $C(n;\mathfrak t)$ contains a unit holomorphic for the triple.
\end{lemma}

\begin{proof}
If not, \cref{lem:tw-count} gives $A^\sharp(n_1)+A^\sharp(n_2)+A^\sharp(n_3)\ge1$. Number the $n_j$ so that $A_1\ge A_2\ge A_3$, with $A_j=A^\sharp(n_j)$. As $A_1\le5/6$, $A_2+A_3\ge1/6$, so $A_2\ge1/12$ and $n_1,n_2\in B^\sharp$. Moreover $\operatorname{lcm}(n_1,n_2)=n$ by \cref{lem:tw-triple}\ref{it:tt-lcm}, $A_1+2A_2\ge1$, and $n_3\ge2$ divides $n$, has $\operatorname{lcm}(n_3,n_1)=\operatorname{lcm}(n_3,n_2)=n$, and has $A^\sharp(n_3)\ge1-A_1-A_2$. By \cref{prop:comp-twelve}\ref{it:c12-levels}, $n\in\mathcal N_0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:twelve}]
Let $S\ni1$ be closed with $S\cap G\supset H_{12}$. By the first paragraph of this subsection it suffices to show $S\cap G=G$, and by \cref{lem:tw-inst} it suffices to find one instance if $v=1$ and two instances $(x,\beta_+)$, $(x_2,\beta_-)$ with $\beta_+\equiv1$ and $\beta_-\equiv2\pmod3$ if $v\ge2$.

Suppose first that $N\notin\mathcal N_0$ and $N_3\notin\mathcal N_0$. By \cref{lem:tw-triple}\ref{it:tt-N} and \cref{lem:tw-nonempty} at the level $N$ with the datum $(3,2,\emptyset,\emptyset)$, there is a holomorphic unit $x\equiv2\pmod3$. Let $E$ be the set of primes $\ell\ge5$ dividing $N$ with $x\not\equiv1\pmod\ell$; they divide $N_3$. For $\ell\in E$ let $e_\ell\equiv(1-x)/3\pmod\ell$, which is not $0$. If $v=1$, then $4\mid N_3$ and $3\nmid N_3$, and \cref{lem:tw-nonempty} at the level $N_3$ with the datum $(4,-x,E,e)$ gives a unit $\beta$ modulo $N_3$ with $3\beta$ holomorphic, $\beta\equiv-x\pmod4$ and $3\beta\not\equiv1-x\pmod\ell$ for $\ell\in E$. If $v\ge2$, then $12\mid N_3$, and the data $(12,c_\pm,E,e)$ with $c_\pm\equiv-x\pmod4$ and $c_\pm\equiv\pm1\pmod3$ give two such units $\beta_\pm$, with $\beta_\pm\equiv\pm1\pmod3$. In each case $1-x-3\beta$ is a unit modulo $N$: it is odd, as $x$ and $\beta$ are odd; it is $\equiv1-2-0\pmod3$; at a prime $\ell\ge5$ of $N$ with $x\equiv1\pmod\ell$ it is $\equiv-3\beta\not\equiv0$, as $\ell\mid N_3$ and $\beta$ is a unit modulo $N_3$; and at $\ell\in E$ it is $\not\equiv0$ by the choice of $\beta$. So these pairs are instances.

Otherwise $N$ or $N_3$ lies in $\mathcal N_0$. With $12\mid N$ and $N>58$ these are the $44$ values
\[
\begin{aligned}
&60,\ 72,\ 84,\ 96,\ 108,\ 120,\ 132,\ 144,\ 156,\ 168,\ 180,\\
&204,\ 216,\ 228,\ 240,\ 252,\ 264,\ 276,\ 288,\ 300,\ 324,\ 336,\\
&360,\ 396,\ 420,\ 468,\ 504,\ 540,\ 612,\ 660,\ 684,\ 720,\ 756,\\
&792,\ 828,\ 900,\ 924,\ 1{,}008,\ 1{,}020,\ 1{,}188,\ 1{,}260,\ 1{,}980,\ 2{,}772,\ 3{,}060.
\end{aligned}
\]
At each of them other than $60$, $72$, $108$ and $180$, the instances required above exist on every scalene triangle with $\gcd(p_1,p_2,p_3)=1$ and no numerator $N/3$ or $2N/3$ (\cref{prop:comp-twelve}\ref{it:c12-inst}). At $N=60$, $72$, $108$ and $180$ the smallest closed set containing $H_{12}$ is $F$ on every such triangle (\cref{prop:comp-twelve}\ref{it:c12-closure}), so $S=F$.
\end{proof}

\section{Smaller conductors}\label{sec:conductors}

This section states the results that give condition (D) for $N>400$ (\cref{thm:D2,thm:D3}) and those for the denominators $2^j$, $2P$ and $3P$, explains the method, and proves \cref{thm:DU} and one case in full: the steps at which a count of the units of $\Phi$ in the classes modulo the step gives a witness modulo the conductor (\cref{prop:W-rich}). The other cases are proved in the supplement (\S\S S1 and~S7).

\subsection{Steps}\label{ssec:D-steps}

\begin{lemma}\label{lem:steps}
Let $C\ni1$ be closed, $H$ its unit part and $c$ its conductor, with $1<c<N'$. Then $H\supset H_c$, $c$ is the conductor of $H_c$, $\varphi(c)>2$, and $c\not\equiv2\pmod4$ if $N$ is even. Let $f$, the step of $c$, be $c$ if $N$ is odd or $c$ is even, and $2c$ if $N$ is even and $c$ is odd. Then $H_f=H_c$, $e=N/f\ge2$, and $e=2$ only if $4\mid N$, with $c=N/2$ if $8\mid N$ and $c=N/4$ if $N\equiv4\pmod8$.
\end{lemma}

\begin{proof}
As $K_c\subset H$ and $-1\in H$, $H\supset H_c$. The conductor of $H_c$ divides $c$, as $K_c\subset H_c$, and is divisible by $c$, as $H\supset H_c$. If $\varphi(c)\le2$, every unit is $\equiv\pm1\pmod c$, so $H_c=G=H$ and $c=1$. If $N$ is even and $c\equiv2\pmod4$, a unit $\equiv1\pmod{c/2}$ is odd, hence $\equiv1\pmod c$, so $K_{c/2}=K_c\subset H$, against the choice of $c$. If $f=2c$, a unit $\equiv\pm1\pmod c$ is odd, hence $\equiv\pm1\pmod{2c}$, so $H_f=H_c$. In both cases $f\mid N$ and $f<N$: if $f=2c$ with $c$ odd, then $2c\le N/2$ when $4\mid N$ and $2c<2N'=N$ when $N\equiv2\pmod4$. If $e=2$, then $N$ is even, and $f=N/2$; as $c<N'$, this needs $4\mid N$, and then $c=N/2$, which is $\not\equiv2\pmod4$ only if $8\mid N$, or $2c=N/2$ with $c=N/4$ odd, that is $N\equiv4\pmod8$.
\end{proof}

A statement proved for the closed sets $C\ni1$ whose unit part $H$ contains $H_f$, with the conclusion that $H=G$, or that the conductor of $H$ properly divides that of $H_f$, or that $12\mid f$ and $H\supset H_{12}$, gives (D) at $c$: a closed set whose unit part has conductor $c$ has $H\supset H_c=H_f$ and $H\ne G$, so only the last alternative remains, and $12\mid f$ forces $f=c$. For a divisor $f$ of $N$ with $e=N/f$ let $Q$ be the set of primes of $N$ that do not divide $f$, $w=\lvert Q\rvert$, $D_e=\sum_j\gcd(p_j,e)$, and
\[
h_0(f)=\frac e2\prod_{\ell\in Q}\Bigl(1-\frac1\ell\Bigr),\qquad \kappa(Q)=\prod_{\ell\in Q,\ \ell\ge5}\frac{3(\ell-1)}{2(\ell-2)} ,
\]
so that $h_0(f)$ is half the number of units modulo $N$ in a class of units modulo $f$, and $\kappa(Q)=1$ if $Q\subset\{2,3\}$.

\subsection{The results}\label{ssec:D-results}

Let $c\mid N$. A \emph{witness modulo $c$} is a pair $(x,x'')$ of elements of $\Phi$ such that $x$ is a unit, $x+x''\equiv2\pmod c$, and $x+x''-1$ is a unit; it is \emph{nontrivial} if $2x\not\equiv2\pmod c$. A witness $x$ gives the witness $(x,2-x)$ modulo every $c$, nontrivial when $2x\not\equiv2\pmod c$. A nontrivial witness modulo $c$ excludes the conductor $c$, as a witness excludes $N'$ (\cref{thm:witness}).

\needspace{4\baselineskip}
\begin{theorem}\label{thm:DU}
Let $c\mid N$ with $c<N$, and suppose that $\Delta$ has a nontrivial witness modulo $c$. Then no closed set containing $1$ has a unit part of conductor $c$. In particular, if $\Delta$ is scalene and $1<c<N'$, $\Delta$ satisfies \textup{(D)} at $c$.
\end{theorem}

At $e=2$, $f=N/2$ and $H_f=H_\nu=\{\pm1,\pm(1+\nu)\}$, $\nu=N/2$, the group that is closed on $\Gamma_1$, $\Gamma_2$ and $\Gamma_4$ (\cref{sec:families}).

\begin{theorem}\label{thm:D2}
Let $4\mid N$, $N>400$, $N$ not a power of $2$, and let $\Delta$ be scalene and not in \eqref{eq:list}, other than $\Gamma_1$, $\Gamma_2$ with $8\mid N$ and $\Gamma_4$ with $N\equiv4\pmod8$, with no numerator $2N/3$ and no numerator $N/3$. Then no closed set containing $1$ has a unit part of conductor $N/2$ if $8\mid N$, or $N/4$ if $N\equiv4\pmod8$. So $\Delta$ satisfies \textup{(D)} at this conductor.
\end{theorem}

\begin{lemma}\label{lem:E}
If $e\ge3$ divides $N$ and divides no numerator of $\Delta$, then $D_e\le e$.
\end{lemma}

\begin{proof}
The numbers $m_j=\gcd(p_j,e)$ are proper divisors of $e$. A common divisor of $m_i$ and $m_j$ divides $p_i$, $p_j$ and $N$, hence the third numerator, so it is $1$: the $m_j$ are pairwise coprime and their product divides $e$. If all $m_j$ are $1$, the sum is $3\le e$. If exactly one exceeds $1$, then $e\ge4$, as $3$ has no proper divisor above $1$, and the sum is at most $e/2+2\le e$. If two or three exceed $1$, the sum is at most $\prod_jm_j\le e$, since $x+y\le xy-1$ for coprime $x,y\ge2$ and $x+y+z\le xyz$ for $x,y,z\ge2$.
\end{proof}

\begin{proposition}\label{prop:W-rich}
Let $c\ne12$ divide $N$, with $1<c<N'$ and $c$ the conductor of $H_c$, let $f$ be its step and $e=N/f$, and suppose that $h_0(f)\ge\kappa(Q)\,2^wD_e/2$. Then $\Delta$ has a nontrivial witness modulo $c$. This is so if every prime of $N$ divides $f$ and $e\ge3$ divides no numerator.
\end{proposition}

\begin{theorem}\label{thm:D3-large}
Let $N>4{,}200$, and let $\Delta$ have $\gcd(p_1,p_2,p_3)=1$, no numerator $2N/3$, and no numerator $N/3$ if $12\mid N$. Then no closed set containing $1$ has a unit part whose conductor $c$ satisfies $c\ne12$ and $1<c<N'$ and has a step with $e\ge3$.
\end{theorem}

For $61\le N\le4{,}200$ we find, on every triangle as in the next theorem, a nontrivial witness modulo $c$ at every $c\mid N$ with $c<N'$, $\varphi(c)>2$ and $c\not\equiv2\pmod4$, the conductor $12$ and the conductors whose step has $e=2$ included.

\begin{theorem}\label{thm:D3}
Let $N>60$ be composite, and let $\Delta$ be scalene and not in \eqref{eq:list}, other than $\Gamma_1$, $\Gamma_2$ and $\Gamma_4$, with no numerator $2N/3$, and with no numerator $N/3$ if $12\mid N$. Then $\Delta$ satisfies \textup{(D)} at every conductor $c$ with $1<c<N'$ whose step has $e\ge3$.
\end{theorem}

\begin{proof}
Let $c$ be the conductor of the unit part $H$ of a closed set $C\ni1$, with $1<c<N'$, and let $f$ be its step and $e=N/f\ge3$. By \cref{lem:steps}, $H\supset H_c$, $c$ is the conductor of $H_c$, $\varphi(c)>2$, and $c\not\equiv2\pmod4$ if $N$ is even. If $c=12$, then $H\supset H_{12}$, which is the conclusion of (D). Let $c\ne12$. If every prime of $N$ divides $f$ and $e$ divides no numerator, \cref{prop:W-rich} gives a nontrivial witness modulo $c$; otherwise, if $N\le4{,}200$, the computation above gives one. In both cases \cref{thm:DU} shows that there is no such $C$. If $N>4{,}200$, \cref{thm:D3-large} shows it.
\end{proof}

\begin{proposition}\label{prop:pow2}
Let $N=2^j\ge64$ and let $\Delta$ be scalene. If $\Delta$ has a witness, the closure of $\{1\}$ is $F$. If not, the closed sets containing $1$ other than $F$ are $\{\pm1\}$ and, exactly on $\Gamma_1$ and $\Gamma_2$, also $H_\nu=\{\pm1,\pm(1+\nu)\}$, $\nu=N/2$. In particular, if $\Delta$ is neither $\Gamma_1$ nor $\Gamma_2$, every closed $C\ni1$ with $\lvert C\rvert\ge4$ is $F$.
\end{proposition}

\begin{proposition}\label{prop:2P}
Let $P\ne13$ be an odd prime and $N=2P$. For every scalene $\Delta$ and every subgroup $H\ni-1$ of $G$ with $4\le\lvert H\rvert<P-1$, no closed set has unit part $H$. Hence the unit part of a closed set containing $1$ is $\{\pm1\}$ or $G$.
\end{proposition}

\begin{proposition}\label{prop:3P}
Let $P\ge23$ be prime and $N=3P$. For every scalene $\Delta$, every closed $C\ni1$ with $\lvert C\rvert\ge4$ is $F$, except $C=H_P$ on $\tri3{P-3}{2P}{3P}$, where this set is closed.
\end{proposition}

\subsection{The method}\label{ssec:D-method}

Witnesses modulo $c$ are found by counting the units of $\Phi$ in a class modulo $f$. The count is $h_0(f)$ up to an error that the numerators control (\cref{lem:RC}). Where the error is small against $h_0(f)$, every pair of unit classes $a$, $b$ with $a+b\equiv2$ carries units $x\equiv a$, $x''\equiv b$ of $\Phi$ with $x+x''-1$ a unit (\cref{prop:W-rich}). By \cref{lem:E} this is so whenever every prime of $N$ divides $f$ and $e$ divides no numerator.

For $N>4{,}200$ the other steps with $e\ge3$ (\cref{thm:D3-large}) are treated at a divisor $R$ of $N$ with $f\mid R$, by a nontrivial witness $(x,x'')$ modulo $c$ with $x+x''\equiv2\pmod R$. When $N/R$ divides no numerator, counts of the residues in a class modulo $R$ give one under conditions on the primes of $N$ that do not divide $R$, and when $N/R$ divides a numerator $p_j$, a unit class $x$ modulo $R$ with $2x\not\equiv2\pmod c$ for which the fractional parts of $xp_j/N$ and $(2-x)p_j/N$ lie in a window gives one. One family, $e=3$ with $3\parallel N$ and $3$ dividing a numerator, is treated directly when a numerator is $N/3$, $N/6$ or $5N/6$, and otherwise by running the translation with residues whose greatest common divisor with $N$ divides $3$. At $e=2$ (\cref{thm:D2}) the classes modulo $f=N/2$ have only two lifts, and the witness comes from one odd class modulo $\nu$, found in the fibers of a window except on a few families named by the even numerator, where it is named explicitly or found by counting along an arithmetic progression. The proofs are in the supplement (\S S7).

At $N=2^j$ every closed set containing $1$ is one of the groups $H_m$, $m=4,8,\dots,N$, and counts of the units of $\Phi$ in the classes modulo $m$ decide which are closed. At $N=2P$ every element of $F$ is a unit and $G\cong(\Z/P)^\times$, and the arguments of Part~I at a prime denominator \cite[Propositions~5.2 and~5.3]{P23} apply to the image of the units of $\Phi$ in $(\Z/P)^\times$; at $N=3P$ we use the lattice of the triangle modulo $P$, as Part~I does at a prime denominator, and Gauss periods. In both cases this settles $P\ge2{,}000$; the smaller $P$ are finitely many, and a search over the subgroups of $G$ settles them (supplement, \S S1).

\subsection{Proof of \texorpdfstring{\cref{thm:DU}}{the theorem on witnesses modulo a conductor}}\label{ssec:DU}

A nontrivial witness $(x,x'')$ modulo $c$ acts as a witness does in \cref{thm:witness}, at the modulus $c$. Let $C\ni1$ be closed with unit part $H$ of conductor $c$. Rule~\labelcref{it:rule} with $u=x$ puts $x''$ in $xC$ and maps $h\in H$ to $(h+x-1)/x\in C$ when $h+x-1$ is generic (\cref{lem:DU-transl}). Changing $h$ within $hK_c\subset H$ makes $h+x-1$ prime to the primes of $N$ that do not divide $c$ (\cref{lem:DU-lift}), and \cref{lem:structure} makes it prime to $c$ (\cref{lem:DU-spread}); so the translation descends to the image $\bar H$ of $H$ in $(\Z/c)^\times$ (\cref{prop:DU-datum}), where \cref{lem:dich,lem:caseii,lem:lift} apply at the modulus $c$ and give a group $K_{f'}\subset H$ with $f'$ a proper divisor of $c$.

As in \cref{ssec:witness}, $n_i=N/g_i$, so that $ap_i\equiv0\pmod N$ if and only if $n_i\mid a$, and a residue is generic if and only if no $n_i$ divides it; as the $g_i$ are pairwise coprime, $\operatorname{lcm}(n_i,n_j)=N$ for $i\ne j$.

\begin{lemma}\label{lem:DU-transl}
Let $C\ni1$ be closed, $H=C\cap G$, $c\mid N$ with $K_c\subset H$, $(x,x'')$ a witness modulo $c$, $d=x-1$ and $k=x+x''-1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:DUA-a} $x''\in xC$.
\item\label{it:DUA-b} If $z\in C$ and $-(z+d)$ is holomorphic, then $(z+d)/x\in C$.
\item\label{it:DUA-c} If $z\in C$, $z+d$ is holomorphic and $z+k-1\in C$, then $(z+d)/x\in C$.
\end{enumerate}
In particular, $(h+d)/x\in C$ for every $h\in H$ such that $h+d$ is generic and $h+k-1$ is a unit.
\end{lemma}

\begin{proof}
We apply rule~\labelcref{it:rule} with $u=x$ throughout; $x\in xC\cap\Phi$, as $1\in C$. \labelcref{it:DUA-a} Take $a=x$ and $a'=-k$, which lies in $C$ by rule~\labelcref{it:neg}, as $k\in K_c\subset H$. Then $b=1-x+k=x''$ is holomorphic, so $x''\in xC$. \labelcref{it:DUA-b} Take $a=x$ and $a'=z$: $b=1-x-z=-(z+d)$ is holomorphic, so $-(z+d)\in xC$, and $(z+d)/x\in C$ by rule~\labelcref{it:neg}. \labelcref{it:DUA-c} Take $a=x''$, which lies in $xC\cap\Phi$ by \labelcref{it:DUA-a}, and $a'=-(z+k-1)\in C$: $b=1-x''+z+k-1=z+x-1=z+d$ is holomorphic, so $z+d\in xC$.

For the last statement, $h+k-1\equiv h\pmod c$, as $k\equiv1\pmod c$; being a unit, it lies in $hK_c\subset H\subset C$. As $h+d$ is generic, exactly one of $\pm(h+d)$ is holomorphic (\cref{ssec:notation}); apply \labelcref{it:DUA-b} or \labelcref{it:DUA-c} with $z=h$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:DU-gcd}
Let $C\ni1$ be closed, $H=C\cap G$ and $c$ the conductor of $H$. Then $K_c\subset H$, and $H$ is the full preimage of its image $\bar H$ in $(\Z/c)^\times$. For every $a\in C$, $\delta=\gcd(a,N)$ divides $N/c$, $C\cap O_\delta=Ha$, and $K_{N/\delta}\subset H$.
\end{lemma}

\begin{proof}
$K_c\subset H$ by the definition of the conductor, and $K_c$ is the kernel of the reduction $G\to(\Z/c)^\times$. For $a\in C$, $\delta<N$ as $0\notin F$; by \cref{lem:structure}, $C\cap O_\delta$ is the orbit $Ha$ and $K_{N/\delta}\subset H$, and $c\mid N/\delta$ by \cref{lem:conductor}.
\end{proof}

A prime $q$ of $N$ is \emph{free} if $q\nmid c$, and \emph{shared} if $q$ divides both $c$ and $N/c$.

\begin{lemma}\label{lem:DU-lift}
In \cref{lem:DU-transl} let $c$ be the conductor of $H$, and let $h\in H$. There is $h^*\in hK_c$ with $h^*\equiv1\pmod{q^{v_q(N)}}$ for every free prime $q$ and $\gcd(h^*+d,q^{v_q(N)})=\gcd(h+d,q^{v_q(c)})$ for every shared prime $q$. For such an $h^*$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:DUC-a} $h^*+d$ and $h^*+k-1$ are prime to every free prime, and $h^*+k-1$ is a unit,
\item\label{it:DUC-b} $\gcd(h^*+d,N)=\gcd(h+d,c)$,
\item\label{it:DUC-c} $n_i\mid h^*+d$ if and only if $n_i\mid c$ and $n_i\mid h+d$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the Chinese remainder theorem, $K_c$ is the product over the primes $q$ of $N$ of the groups of units modulo $q^{v_q(N)}$ that are $\equiv1\pmod{q^{v_q(c)}}$. So $h^*\in hK_c$ may be chosen modulo each $q^{v_q(N)}$ independently, subject to $h^*\equiv h\pmod{q^{v_q(c)}}$ and to $h^*$ being prime to $q$. At a free prime take $h^*\equiv1$. At a shared prime $q$ with $q^{v_q(c)}\nmid h+d$, every choice has $\gcd(h^*+d,q^{v_q(N)})=\gcd(h+d,q^{v_q(c)})$. If $q^{v_q(c)}\mid h+d$, write $h+d\equiv q^{v_q(c)}s\pmod{q^{v_q(N)}}$ and take $h^*\equiv h+q^{v_q(c)}t$ with $t\equiv1-s\pmod q$; then $h^*\equiv h\pmod q$ is prime to $q$, and $h^*+d\equiv q^{v_q(c)}(s+t)$ with $s+t\equiv1\pmod q$. At the primes $q$ with $q\nmid N/c$, $v_q(c)=v_q(N)$ and $h^*\equiv h\pmod{q^{v_q(N)}}$ is forced.

\labelcref{it:DUC-a} Modulo a free prime, $h^*+d\equiv1+d=x$ and $h^*+k-1\equiv k$, both units. Modulo a prime of $c$, $h^*+k-1\equiv h^*$, as $k\equiv1\pmod c$. Every prime of $N$ is free or divides $c$. \labelcref{it:DUC-b} At a free prime both sides are prime to $q$, by \labelcref{it:DUC-a}; at a shared prime this is the choice of $h^*$; at the other primes $q$ of $N$, $v_q(c)=v_q(N)$ and $h^*\equiv h\pmod{q^{v_q(N)}}$. \labelcref{it:DUC-c} As $n_i\mid N$, $n_i\mid h^*+d$ if and only if $n_i\mid\gcd(h^*+d,N)=\gcd(h+d,c)$.
\end{proof}

Let $c<N$. As $\operatorname{lcm}(n_i,n_j)=N$ for $i\ne j$, at most one $n_i$ divides $c$. Let $r=n_i$ if $n_i\mid c$, and $r=\infty$ if no $n_i$ divides $c$, where $\infty$ divides no residue. By \cref{lem:DU-lift}\ref{it:DUC-c}, $h^*+d$ is generic if and only if $r\nmid h+d$, a condition on $h$ modulo $c$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:DU-spread}
In \cref{lem:DU-transl} let $c$ be the conductor of $H$, and let $h\in H$ be such that $h+d$ is generic and $h+k-1$ is a unit. Then $h+d$ is prime to $c$.
\end{lemma}

\begin{proof}
Let $y=h+d$ and $\delta=\gcd(y,N)$. By \cref{lem:DU-transl}, $y/x\in C\cap O_\delta$, so by \cref{lem:DU-gcd}, $\delta\mid N/c$, $K_{N/\delta}\subset H$ and $C\cap O_\delta=Hy/x$. Suppose that a prime $\ell$ divides $\delta$ and $c$. Then $\ell$ is shared. Let $\alpha=v_\ell(c)\ge1$ and $j=v_\ell(\delta)$, so that $1\le j\le v_\ell(N/c)<v_\ell(N)$; let $M=N/\ell^{v_\ell(N)}$ and $\delta_0=\gcd(y,M)$, so that $\delta=\ell^j\delta_0$. Let $Y$ be the set of residues $y'$ modulo $N$ with $y'\equiv y\pmod{M\ell^\alpha}$ and $v_\ell(y')=j$, which is well defined as $j<v_\ell(N)$.

For $y'\in Y$ put $h'=y'-d$. Then $h'\equiv h\pmod{M\ell^\alpha}$. Every prime of $N$ divides $M\ell^\alpha$, so $h'$ is a unit and $h'+k-1\equiv h+k-1\pmod{M\ell^\alpha}$ is a unit; and $c\mid M\ell^\alpha$, so $h'/h\in K_c\subset H$ and $h'\in H$. The residue $y'=h'+d$ is generic: if $n_i\mid y'$, then $v_\ell(n_i)\le j$, so $\ell^{v_\ell(n_i)}\mid y$, and the prime-to-$\ell$ part of $n_i$ divides $M$ and $y'$, hence $y$, as $y'\equiv y\pmod M$; so $n_i\mid y$, which is false. By \cref{lem:DU-transl}, $y'/x\in C$, and $\gcd(y',N)=\ell^j\gcd(y,M)=\delta$. So $y'/x\in C\cap O_\delta=Hy/x$: there is $w\in H$ with $y'=wy$.

Write $y=\delta\eta$ and $y'=\delta\eta'$ with units $\eta,\eta'$ modulo $N/\delta=(M/\delta_0)\,\ell^{v_\ell(N)-j}$; then $w\equiv\eta'/\eta\pmod{N/\delta}$. As $y'\equiv y\pmod M$, $\eta'\equiv\eta\pmod{M/\delta_0}$. Modulo $\ell^{v_\ell(N)-j}$: if $j<\alpha$, every $y'\equiv y\pmod{\ell^\alpha}$ has $v_\ell(y')=j$, and $\eta'$ runs over the units $\equiv\eta\pmod{\ell^{\alpha-j}}$; if $j\ge\alpha$, $\eta'$ runs over all units modulo $\ell^{v_\ell(N)-j}$. By the Chinese remainder theorem the quotients $\eta'/\eta$, $y'\in Y$, fill the group
\[
W=\bigl\{w\in(\Z/(N/\delta))^\times:\ w\equiv1\pmod{b}\bigr\},\qquad b=(M/\delta_0)\,\ell^{\max(\alpha-j,0)}.
\]
So the image of $H$ in $(\Z/(N/\delta))^\times$ contains $W$. As $K_{N/\delta}\subset H$, $H$ contains the preimage of $W$ in $G$, which is $K_b$. Hence $c\mid b$; but $v_\ell(c)=\alpha>\max(\alpha-j,0)=v_\ell(b)$, as $j\ge1$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:DU-datum}
In \cref{lem:DU-transl} let $c<N$ be the conductor of $H$, let $\bar H$ be the image of $H$ in $(\Z/c)^\times$, and let $\bar d$ and $\bar x$ be the classes of $d$ and $x$ modulo $c$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:DUT-a} For every $\bar h\in\bar H$ with $r\nmid\bar h+\bar d$, the residue $\bar h+\bar d$ is a unit modulo $c$ and $(\bar h+\bar d)/\bar x\in\bar H$.
\item\label{it:DUT-b} $1+\bar d$ and $1-\bar d$ are units modulo $c$, and $\bar\rho=(1-\bar d)/(1+\bar d)$ lies in $\bar H$.
\end{enumerate}
\end{proposition}

\begin{proof}
\labelcref{it:DUT-a} Let $h\in H$ lie above $\bar h$, and let $h^*$ be as in \cref{lem:DU-lift}. As $r\nmid h+d$, $h^*+d$ is generic, and $h^*+k-1$ is a unit by \cref{lem:DU-lift}\ref{it:DUC-a}. By \cref{lem:DU-spread}, $h^*+d$ is prime to $c$; by \cref{lem:DU-lift}\ref{it:DUC-a} it is prime to the free primes; so it is a unit. By \cref{lem:DU-transl}, $(h^*+d)/x\in C\cap G=H$, and its class modulo $c$ is $(\bar h+\bar d)/\bar x$, as $h^*\equiv h\pmod c$.

\labelcref{it:DUT-b} $1+\bar d=\bar x$ is a unit. As $x''\equiv2-x\pmod c$, $-1+\bar d\equiv-x''\pmod c$. If $r$ divided $-1+\bar d$, then $r=n_i$ would divide $c$ and $x''$, against $x''$ generic. So \labelcref{it:DUT-a} applies to $\bar h=-1$: $1-\bar d$ is a unit, and $(-1+\bar d)/\bar x=-\bar\rho$ lies in $\bar H$, as does $-1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:DU}]
Let $C\ni1$ be closed with unit part $H$ of conductor $c$, and let $(x,x'')$ be a nontrivial witness modulo $c$, $d=x-1$ and $k=x+x''-1$, as in \cref{lem:DU-transl}. Then $2\bar d\not\equiv0$, so $c\ge3$. By \cref{prop:DU-datum}\ref{it:DUT-b}, $\bar H$ and $\bar d$ satisfy, at the modulus $n=c$, the hypotheses of \cref{ssec:witness} stated before \cref{lem:powersums}: $\bar H\ni-1$ is a subgroup of $(\Z/c)^\times$, $1+\bar d$ and $1-\bar d$ are units, $2\bar d\not\equiv0$ and $\bar\rho\in\bar H$; and $\bar x=1+\bar d$. At the modulus $c$, $K_f$ for $f\mid c$ denotes, as there, the group of units modulo $c$ that are $\equiv1\pmod f$.

\emph{$c$ even.} Write $c=2^\alpha m$ with $\alpha\ge1$ and $m$ odd, and let $r'=r$ if $r$ is odd and $r'=\infty$ otherwise. An odd $r=n_i$ divides $c$, and $n_i>1$ as $g_i\le p_i<N$; so it is an odd divisor $r>1$ of $m$. An even $r$ divides no $\bar h+\bar d$, which is odd, as $\bar h$ is a unit and $\bar d=\bar x-1$ is even. So \cref{prop:DU-datum}\ref{it:DUT-a} gives \textup{(T)} for $E=\{\bar h\in\bar H:\ r'\mid\bar h+\bar d\}$. By \cref{lem:dich}, and \cref{lem:caseii} if $E\ne\emptyset$, $\bar H$ contains some $K_f\ne\{1\}$ with $f\mid c$; so $f$ is a proper divisor of $c$.

\emph{$c$ odd.} Let $r'=r$ if $r\ne\infty$, an odd divisor $r>1$ of $c$, and $r'=c$ if $r=\infty$. As $r'\nmid\bar h+\bar d$ implies $r\nmid\bar h+\bar d$, \cref{prop:DU-datum}\ref{it:DUT-a} gives \textup{(T)} for $E=\{\bar h\in\bar H:\ r'\mid\bar h+\bar d\}$. By \cref{lem:lift} at $n=c$, $\bar H$ contains $K_f$ for a proper divisor $f$ of $c$.

In both cases the preimage of $K_f$ in $G$ is the group $K_f$ of units modulo $N$ that are $\equiv1\pmod f$, and it lies in $H$, the full preimage of $\bar H$ (\cref{lem:DU-gcd}). So the conductor $c$ of $H$ divides the proper divisor $f$ of $c$, a contradiction. Hence no closed set containing $1$ has a unit part of conductor $c$. If $\Delta$ is scalene and $1<c<N'$, \textup{(D)} at $c$ concerns these closed sets only, so it holds.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:W-rich}}{the proposition on rich steps}}\label{ssec:rich-proof}

Let $f\mid N$, $e=N/f$, $Q$, $w$ as above, and $q_Q=\prod_{\ell\in Q}\ell$. With $((t))$ and $\mu$ as in \cref{lem:hermite}, $((t))=-\frac12$ at integers and $\lvert((t))\rvert<\frac12$ otherwise. For a unit class $\xi$ modulo $f$ let $h(\xi)$ be the number of units $x$ modulo $N$ in $\Phi$ with $x\equiv\xi\pmod f$; when the modulus $f'\mid N$ has to be named we write $h_{f'}$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:RC}
For $j=1,2,3$ let $m_j=\gcd(p_j,e)$, $p_j'=p_j/m_j$, let $Q_j^+$ be the set of $\ell\in Q$ with $\ell\nmid e/m_j$, $Q_j^-=Q\setminus Q_j^+$, and $q_j^-=\prod_{\ell\in Q_j^-}\ell$. For $\delta\mid q_Q$ let $\bar\delta$ be an inverse of $\delta$ modulo $f$. Then for every unit class $\xi$ modulo $f$
\[
h(\xi)=h_0(f)-\sum_{j=1}^3T_j(\xi),\qquad T_j(\xi)=m_j\prod_{\ell\in Q_j^+}\Bigl(1-\frac1\ell\Bigr)\sum_{\delta\mid q_j^-}\mu(\delta)\Bigl(\Bigl(\frac{\xi\bar\delta p_j'}{f}\Bigr)\Bigr).
\]
\end{lemma}

\begin{proof}
For a unit $x$ the residues $[xp_j]$ are non-zero and their sum is $N$ or $2N$, the first exactly when $x\in\Phi$; so the indicator of $\Phi$ at $x$ is $2-\sum_j\{xp_j/N\}=\frac12-\sum_j((xp_j/N))$. The units $x\equiv\xi\pmod f$ are $2h_0(f)$ in number, so the constant $\frac12$ contributes $h_0(f)$. By \cref{lem:hermite}\ref{it:herm-b} with $n=N$, $q=f$, $\gamma=\xi$ and $a=p_j$, the $d$ with $\mu(d)\ne0$ there being the divisors $\delta$ of $q_Q$, and with $m_{j,\delta}=\gcd(p_j,e/\delta)$ and $x_\delta\equiv\xi\bar\delta\pmod f$,
\[
\sum_{x\in G,\ x\equiv\xi\ (f)}\Bigl(\Bigl(\frac{xp_j}N\Bigr)\Bigr)=\sum_{\delta\mid q_Q}\mu(\delta)\,m_{j,\delta}\Bigl(\Bigl(\frac{x_\delta p_j}{m_{j,\delta}f}\Bigr)\Bigr).
\]
Write $\delta=\delta^+\delta^-$ with $\delta^\pm\mid q_j^\pm$, where $q_j^+=\prod_{\ell\in Q_j^+}\ell$. A prime $\ell\in Q$ divides $e$ to the power $v_\ell(N)\ge1$. For $\ell\in Q_j^-$, $v_\ell(p_j)<v_\ell(e)$, so dividing $e$ by $\ell$ does not change $\gcd(p_j,e)$; for $\ell\in Q_j^+$, $v_\ell(p_j)\ge v_\ell(e)$, and dividing $e$ by $\ell$ divides the greatest common divisor by $\ell$. So $m_{j,\delta}=m_j/\delta^+$ and $x_\delta p_j/(m_{j,\delta}f)=x_\delta\delta^+p_j'/f$, which modulo $1$ equals $\xi\overline{\delta^-}p_j'/f$, as $x_\delta\delta^+\equiv\xi\overline{\delta^-}\pmod f$. Summing $\mu(\delta^+)m_j/\delta^+$ over $\delta^+\mid q_j^+$ gives $m_j\prod_{\ell\in Q_j^+}(1-1/\ell)$, and the lemma follows.
\end{proof}

\begin{corollary}\label{cor:RC}
Let $f\ge2$ and $B(f)=\frac12\sum_jm_j\prod_{\ell\in Q_j^+}(1-1/\ell)\,2^{\lvert Q_j^-\rvert}$. Then $\lvert h(\xi)-h_0(f)\rvert<B(f)\le2^wD_e/2$ for every unit class $\xi$ modulo $f$.
\end{corollary}

\begin{proof}
The sum over $\delta\mid q_j^-$ in $T_j$ has $2^{\lvert Q_j^-\rvert}$ terms $\mu(\delta)((\cdot))$, each of absolute value at most $\frac12$, and of absolute value $\frac12$ only when it equals $-\mu(\delta)/2$. So its absolute value is at most $2^{\lvert Q_j^-\rvert}/2$, with equality only if every term is $-\mu(\delta)/2$ and all have one sign. If $Q_j^-\ne\emptyset$, $\mu(\delta)$ takes both signs, and the inequality is strict. If $Q_j^-=\emptyset$, the only term is $((\xi p_j'/f))$, and equality needs $f\mid\xi p_j'$, so $f\mid p_j$; this does not hold for all three $j$, as $f\ge2$ and $\gcd(p_1,p_2,p_3)=1$. So $\sum_j\lvert T_j(\xi)\rvert<B(f)$. Finally $\prod_{\ell\in Q_j^+}(1-1/\ell)\,2^{\lvert Q_j^-\rvert}\le2^w$ and $\sum_jm_j=D_e$.
\end{proof}

For $\delta\mid q_Q$, $f\delta$ divides $N$ and $h_0(f\delta)=h_0(f)/\prod_{\ell\mid\delta}(\ell-1)$. Let $Q_5=\{\ell\in Q:\ \ell\ge5\}$ and $q_5=\prod_{\ell\in Q_5}\ell$.

\begin{lemma}\label{lem:rich-pair}
Let $f\ge3$ and $h_0(f)\ge\kappa(Q)\,2^wD_e/2$. For all units $a,b$ modulo $f$ with $a+b\equiv2\pmod f$ there are units $x\equiv a$ and $y\equiv b\pmod f$ in $\Phi$ such that $x+y-1$ is a unit.
\end{lemma}

\begin{proof}
For $\delta\mid q_Q$, \cref{cor:RC} at $f\delta$, whose set of primes $Q$ has $w-\omega(\delta)$ elements, gives $B(f\delta)\le2^{w-\omega(\delta)}D_e/2$, since $\gcd(p_j,e/\delta)\le\gcd(p_j,e)$. If $3\in Q$, the units $x\equiv a\pmod f$ with $x\equiv1\pmod3$ form one unit class modulo $3f$, and the number of those in $\Phi$ exceeds $h_0(3f)-B(3f)\ge h_0(f)/2-2^{w-1}D_e/2\ge0$, as $\kappa(Q)\ge1$; choose such an $x$. If $3\notin Q$, choose any unit $x\equiv a\pmod f$ in $\Phi$; one exists, as $h(a)>h_0(f)-B(f)\ge0$. Let $R$ be the set of $\ell\in Q_5$ with $x\not\equiv1\pmod\ell$ and $r=\prod_{\ell\in R}\ell$. By inclusion and exclusion over $\delta\mid r$, the number of units $y\equiv b\pmod f$ in $\Phi$ with $y\not\equiv1-x\pmod\ell$ for every $\ell\in R$ is $\sum_{\delta\mid r}\mu(\delta)h_{f\delta}(c_\delta)$, where $c_\delta$ is the class modulo $f\delta$ that is $\equiv b\pmod f$ and $\equiv1-x\pmod\ell$ for $\ell\mid\delta$; it is a unit class, as $1-x\not\equiv0\pmod\ell$ for $\ell\in R$. By \cref{cor:RC} this number exceeds
\begin{multline*}
h_0(f)\prod_{\ell\in R}\frac{\ell-2}{\ell-1}-\sum_{\delta\mid r}B(f\delta)\ \ge\ h_0(f)\prod_{\ell\in Q_5}\frac{\ell-2}{\ell-1}-\frac{2^wD_e}2\sum_{\delta\mid q_5}2^{-\omega(\delta)}\\
=\prod_{\ell\in Q_5}\frac{\ell-2}{\ell-1}\Bigl(h_0(f)-\kappa(Q)\frac{2^wD_e}2\Bigr)\ge0,
\end{multline*}
using $\sum_{\delta\mid q_5}2^{-\omega(\delta)}=(3/2)^{\lvert Q_5\rvert}$. Choose such a $y$. Then $x+y-1\equiv1\pmod f$ is prime to every prime of $f$. If $2\in Q$, $x$ and $y$ are odd and $x+y-1$ is odd; if $3\in Q$, $x+y-1\equiv y\not\equiv0\pmod3$; for $\ell\in Q_5$, $x+y-1\equiv y\not\equiv0$ if $x\equiv1\pmod\ell$, and $x+y-1\not\equiv0$ by the choice of $y$ if $\ell\in R$. So $x+y-1$ is a unit.
\end{proof}

\begin{proof}[Proof of \cref{prop:W-rich}]
As $c$ is the conductor of $H_c$ and $c>1$, $H_c\ne G$, so some unit is $\not\equiv\pm1\pmod c$ and $\varphi(c)>2$; in particular $c\ge3$, and $f\ge3$ divides $N$. By \cref{lem:rich-pair}, for all units $a,b$ modulo $f$ with $a+b\equiv2\pmod f$ there are units $x\equiv a$ and $x''\equiv b\pmod f$ in $\Phi$ with $x+x''-1$ a unit. As $c\mid f$, $(x,x'')$ is a witness modulo $c$, nontrivial if $2a\not\equiv2\pmod c$. So it suffices to find a unit $a$ modulo $f$ with $2-a$ a unit and $2a\not\equiv2\pmod c$. We choose $a$ modulo each prime power $\ell^{v}\parallel f$; at $\ell=2$ every odd $a$ has $2-a$ odd. If a prime $\ell\ge5$ divides $c$, take $a\equiv3$ modulo its power in $f$ and $a\equiv1$ modulo the other prime powers of $f$: then $2-a\equiv-1$ or $1$, and $2a-2\equiv4\not\equiv0\pmod\ell$. Otherwise $c=2^i3^j$. If $9\mid c$, take $a\equiv4\pmod{3^j}$ and $a\equiv1$ modulo the power of $2$ in $f$: then $2-a\equiv-2\pmod{3^j}$, and $2a-2\equiv6\not\equiv0\pmod9$. If $8\mid c$, then $f=c$; take $a\equiv3\pmod{2^i}$ and $a\equiv1\pmod{3^j}$: then $2-a\equiv-1\pmod{2^i}$, and $2a-2\equiv4\not\equiv0\pmod8$. Otherwise $c\mid12$, and $\varphi(c)>2$ gives $c=12$, which is excluded. In the last case of the statement, $w=0$, $\kappa(Q)=1$ and $h_0(f)=e/2$, and $D_e\le e$ by \cref{lem:E}.
\end{proof}

\section{Families without a witness and an angle \texorpdfstring{$2\pi/3$}{2pi/3}}\label{sec:families}

This section proves $S=F$ on the triangles with an angle $2\pi/3$, through relative periods, and on the three families $\Gamma_1$, $\Gamma_2$, $\Gamma_4$, through cylinders, and states for the other families of \cref{prop:nowitness} the results that give (N$'$) or $S=F$ on them. Their proofs are in the supplement (\S S4), with those of \cref{thm:Gamma2,thm:Gamma4} (\S S3) and of \cref{thm:growth} for the $K$ not covered in \cref{ssec:twothirds} (\S S2). For even $N$ we write $\nu=N/2$, and for $4\mid N$ we put $u_\iota=1+\nu$. Then $u_\iota$ is a unit, $u_\iota^2\equiv1$, $u_\iota x\equiv x+\nu$ for odd $x$ and $u_\iota x\equiv x$ for even $x$, and $K_\nu=\{1,u_\iota\}$.

\subsection{An angle \texorpdfstring{$2\pi/3$}{2pi/3}}\label{ssec:twothirds}

Let $K>16$, $1\le p<K$ with $\gcd(p,K)=1$, $N=3K$ and $\Delta=\tri p{K-p}{2K}N$. At the vertex of numerator $2K$, of angle $2\pi/3$, $g=K$; its $K$ points have cone angle $4\pi$, so they are zeros of $\omega$, and the $c\in R$ with this vertex are the non-zero multiples of $3$. For $a\in\Phi\cup-\Phi$, $3\nmid a$, and $[2Ka]$ is $2K$ if $a\equiv1$ and $K$ if $a\equiv2\pmod3$. So at this vertex rules~\labelcref{it:relH} and~\labelcref{it:relL} take the following form, for a closed set $C\ni1$ in place of $S$ and a set $\mathcal D$ of non-zero multiples of $3$ in $\Z/N$ in place of $\mathcal C$:
\begin{enumerate}[label=\textup{(\roman*$'$)},start=4,leftmargin=*]
\item\label{it:relH3} if $u$ is a unit, $x\in uC\cap\Phi$, $a\in C$, and $c=a+x-1$ is a non-zero multiple of $3$, then $u^{-1}c\in\mathcal D$;
\item\label{it:relL3} if $u$ is a unit, $c\in\mathcal D$, $x\in uC\cap\Phi$ with $x\equiv2\pmod3$, and $b=1-x-c\in\Phi$, then $b\in uC$.
\end{enumerate}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:growth}
Let $K>16$ and $\Delta=\tri p{K-p}{2K}{3K}$ with $\gcd(p,K)=1$. Let $C\ni1$ be closed with $C\ne\{\pm1\}$ and $\mathcal D$ a set of non-zero multiples of $3$ in $\Z/N$ such that \labelcref{it:relH3} and \labelcref{it:relL3} hold. Then $C=F$.
\end{theorem}

The proof starts from the following elements of $\mathcal D$.

\begin{lemma}\label{lem:start}
In \cref{thm:growth}, $1-2x^{-1}\in\mathcal D$ for every unit $x\in\Phi$ with $x\equiv2\pmod3$ and $x\ne2$.
\end{lemma}

\begin{proof}
By rule~\labelcref{it:neg}, $-1\in C$, and $x\in xC\cap\Phi$ as $1\in C$. So \labelcref{it:relH3} with $u=x$, $a=-1$ and $c=x-2$, a non-zero multiple of $3$, gives $x^{-1}(x-2)=1-2x^{-1}\in\mathcal D$.
\end{proof}

Label the vertices so that $3\nmid p$. This is possible, as $3\mid p$ implies $3\nmid K-p$. Then $p$ is a unit modulo $N$. Put $y(a)=[ap]$, let $\delta$ be $3$ for odd $N$ and $6$ for even $N$, and let
\[
W=\{y\in[1,2K):\ y\equiv-p\pmod3,\ y\text{ odd if $N$ is even}\}.
\]
Let $j(n)$ be Jacobsthal's function, the least $j$ such that any $j$ consecutive integers contain one prime to $n$. We use Jacobsthal's function as Puchta \cite{Puchta} and Larsen, Norton and Zykoski \cite[Proposition~7.5]{LNZ} do. For a prime $\ell\ge5$ of $K$, let $N_\ell$ be the product of the primes $\ell'\ge5$ of $N$ other than $\ell$. We say that $\ell$ satisfies \textup{(J$_\ell$)} if
\[
\bigl\lfloor\lceil(K-2)/2\rceil/(\delta\ell)\bigr\rfloor\ge j(N_\ell).
\]

\begin{proof}[Proof of \cref{thm:growth} when a prime $\ell\ge5$ of $K$ satisfies \textup{(J$_\ell$)}]
\emph{(a) Coordinates.} Let $p_i=p$ and $p_k=2K$ in \cref{lem:window}\labelcref{it:win-coord}. Then $g=K$, $n=3$, and $\rho(y)=1$ for $y\equiv-p\pmod3$. So a character $a$ with $y(a)\equiv-p\pmod3$ is holomorphic if and only if $0<y(a)<2K$. Such $a$ are $\equiv2\pmod3$, and $a$ is a unit if and only if $y(a)$ is prime to $N$. So $a\mapsto y(a)$ maps the holomorphic characters $\equiv2\pmod3$ lying in $F$ onto $W$, and their units onto the elements of $W$ prime to $N$, that is, prime to $\ell$ and to $N_\ell$. A class modulo $\delta\ell$ inside $W$ meets every interval of $L$ integers in $[1,2K)$ in at least $\lfloor L/(\delta\ell)\rfloor$ consecutive terms of a progression of difference $\delta\ell$, which is prime to $N_\ell$. By \textup{(J$_\ell$)} and Lemma~S2.3(a), one of them is prime to $N_\ell$ as soon as $L\ge\lceil(K-2)/2\rceil$.

\emph{(b) A relative character.} Take $r\in\Z/\ell$ with $r\ne0$ and $r\ne2p$. The $y\in W$ with $y\equiv r\pmod\ell$ form one class modulo $\delta\ell$. By (a), applied to the $2K-1$ integers of $[1,2K)$, this class contains a $y_0$ prime to $N_\ell$, hence prime to $N$ as $r\ne0$. Then $x_0=p^{-1}y_0$ is a holomorphic unit, $x_0\equiv2\pmod3$, and $x_0\ne2$ as $y_0\not\equiv2p\pmod\ell$. By \cref{lem:start}, $c=1-2x_0^{-1}\in\mathcal D$. Let $m=y(1-c)=[2px_0^{-1}]$. Then $\ell\nmid m$, $m\equiv p\pmod3$, and $m$ is even when $N$ is even.

\emph{(c) A non-unit in $C$.} Since $m-y\in(-N,N)$ for $y\in[1,2K-1]$, the $y\in[1,2K-1]$ with $(m-y)\bmod N\in[1,2K-1]$ are those of $[m-2K+1,2K-1]$ if $m\ge2K$, of $[1,m-1]$ if $K\le m<2K$, and of $[1,m-1]\cup[m+K+1,2K-1]$ if $m<K$. In each case one of these intervals, $I$, has at least $(K-2)/2$ integers. The $y\in W$ with $y\equiv m\pmod\ell$ form one class modulo $\delta\ell$, so by (a) some $y\in I$ in this class is prime to $N_\ell$. It is prime to $\ell$ as $\ell\nmid m$, so it is prime to $N$. Put $x=p^{-1}y$ and $w=(m-y)\bmod N\in[1,2K)$. Then $w\equiv-p\pmod3$, $w$ is odd when $N$ is even, and $\ell\mid w$. So $b=p^{-1}w=1-c-x$ is holomorphic, lies in $F$, and is not a unit. As $1\in C$, $x\in xC\cap\Phi$, and rule~\labelcref{it:relL3} with $u=x$ gives $b\in xC$. So $s=x^{-1}b\in C$, and $\ell\mid e=\gcd(s,N)<N$. By \cref{lem:structure}, the unit part $H$ of $C$ contains $K_{N/e}$. Hence $K_M\subset H$ for $M=N/\ell^i$ with $i=v_\ell(e)\ge1$.

\emph{(d) All units.} As $\ell\ne3$, $M$ is a multiple of $3$. If $M=3$, then $H\supset K_3\cup\{-1\}$, and $H=G$, as every unit is $\pm$ a unit $\equiv1\pmod3$. If $M>3$, Proposition~S2.5 gives $H=G$ when $8\nmid N$, and when $8\mid N$ it gives that $H$ contains the units $\equiv\pm1,\pm5\pmod{24}$. In the second case $24\mid N$, and $N>48$ gives $N\ge72$, so $H=G$ by Lemma~S2.6. The idea of these two results is as follows. With $K_M\subset H$, rule~\labelcref{it:relH3} applied to $-u$ and $-u'$ with $u,u'\in K_M$ puts into $\mathcal D$ every $c\equiv-3\pmod M$. Rule~\labelcref{it:relL3} on the diagonals $1-c$ of these $c$ then puts into $H$ a unit $\equiv(4-\zeta)/\zeta\pmod M$ for every unit $\zeta$ of $\Z/M$ with $\zeta\equiv-1\pmod3$ and $4-\zeta$ a unit. With $-1$, these quotients generate $(\Z/M)^\times$ unless $8\mid M$, where they generate a subgroup of index two, and one more application of the two rules, to holomorphic units chosen modulo $24$, gives the rest. So $G\subset C$, and $C=F$ by \cref{thm:units}, as $N>30$.
\end{proof}

For the other $K$, which are the $2^\alpha3^\beta$ and, by Proposition~S2.9, the $eP$ with $P\ge5$ prime and $e\in\{1,2,3,4,6,8,12\}$, and the eight numbers $25$, $35$, $50$, $55$, $70$, $77$, $110$ and $154$, \cref{thm:growth} is proved in the supplement (\S S2), at $39$ of them by computation (Proposition~S2.21).

\begin{theorem}\label{thm:twothirds}
Let $N>48$ and let $\Delta$ be a scalene triangle with an angle $2\pi/3$. Then $S=F$ and $\mathcal M=\mathcal L$.
\end{theorem}

\begin{proof}
Here $\Delta=\tri p{K-p}{2K}N$ with $K=N/3>16$, and a common divisor of $p$ and $K$ divides the three numerators, so $\gcd(p,K)=1$; and $\Delta\ne\tri123{6}$. Let $\mathcal D$ be the set of non-zero multiples of $3$ in $\mathcal C$. The set $S$ is closed and contains $1$ (\cref{ssec:notation}). If $u$ is a unit, $x\in uS\cap\Phi$, $a\in S$ and $c=a+x-1$ is a non-zero multiple of $3$, then $c\in R$, and rule~\labelcref{it:relH} puts $u^{-1}c$, a non-zero multiple of $3$, in $\mathcal C$, hence in $\mathcal D$. If $c\in\mathcal D$, its vertex is the one of numerator $2K$, and a character $x\equiv2\pmod3$ in $uS\cap\Phi$ has $[2Kx]=K<2K$; so rule~\labelcref{it:relL} gives \labelcref{it:relL3}. By \cite[Theorem~1.1]{P23}, a scalene triangle of rank one with $N>15$ is $\tri1k{k+1}{(2k+2)}$, $\tri2{2k+1}{2k+3}{(4k+6)}$ or $\tri12{2k-3}{2k}$, whose largest numerators are $N/2$, $N/2$ and $N-3$. A numerator $2N/3$ would be the largest, and none of these is $2N/3$, as $N\ne9$. So $\Delta$ has rank at least two, $\lvert S\rvert\ge4$ by \eqref{eq:S}, and $S\ne\{\pm1\}$. \Cref{thm:growth} gives $S=F$, and \cref{cor:ambient} gives $\mathcal M=\mathcal L$.
\end{proof}

\subsection{The three families \texorpdfstring{$\Gamma_1$, $\Gamma_2$, $\Gamma_4$}{Gamma1, Gamma2, Gamma4}}\label{ssec:three}

In this subsection $4\mid N$. Let $\Gamma_1=\tri1{\nu-2}{\nu+1}N$, $\Gamma_2=\tri2{N/4-1}{3N/4-1}N$ with $8\mid N$, and $\Gamma_4=\tri4{N/4-2}{3N/4-2}N$ with $N\equiv4\pmod8$. We begin with the holomorphic characters, which are known exactly on these triangles and on the triangle $\tri12{N-3}N$ of \eqref{eq:list}, and with the reason why the rules do not suffice on them.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:twin}
Let $\Delta$ and $\Delta'$ be triangles with $p'_i\equiv u_\iota p_i\pmod N$ for $i=1,2,3$. Then $\Phi(\Delta')=u_\iota\Phi(\Delta)$, and a subgroup $H\ni-1$ of $G$ satisfies \textup{(P)} on $\Delta$ if and only if it satisfies \textup{(P)} on $\Delta'$.
\end{lemma}

\begin{proof}
For every $x$, $xp'_i\equiv(u_\iota x)p_i$, so $x\in\Phi(\Delta')$ if and only if $u_\iota x\in\Phi(\Delta)$; and $u_\iota^{-1}=u_\iota$. The diagonals $1-a'$, $a'\in H$, are even, and $u_\iota c\equiv c$ for even $c$; so $(x,b)\mapsto(u_\iota x,u_\iota b)$ maps the pairs of $\Delta'$ on the diagonal $1-a'$ bijectively onto those of $\Delta$ on the same diagonal, and keeps units, non-units and the quotient $b/x$.
\end{proof}

So $\Theta_0=\tri2{\nu-3}{\nu+1}N$, whose numerators are $u_\iota$ times those of $\tri12{N-3}N$, and $\tri12{N-3}N$ have the same subgroups with (P). For an odd $x$ let $[x]$ be its residue in $[0,N)$.

\begin{lemma}\label{lem:hol}
Let $x$ be odd.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:hol-12} On $\Gamma_1$, and on $\Gamma_2$ when $8\mid N$, $x\in\Phi$ if and only if $[x]\in(0,N/4)\cup(\nu,3N/4)$.
\item\label{it:hol-4} On $\Gamma_4$, when $N\equiv4\pmod8$, $x\in\Phi$ if and only if $0<[4x]<\nu$.
\item\label{it:hol-s} On $\tri12{N-3}N$, when $3\nmid N$, $x\in\Phi$ if and only if $[x]\in(0,N/3)\cup(\nu,2N/3)$.
\end{enumerate}
In \labelcref{it:hol-12} and \labelcref{it:hol-4} the set of odd elements of $\Phi$ is stable under multiplication by $u_\iota$.
\end{lemma}

\begin{proof}
We use \cref{lem:window}\labelcref{it:win-two} in the form: $x\in\Phi$ if and only if the residues of $xp_1,xp_2,xp_3$ are non-zero and add up to $N$; otherwise they add up to $2N$ or one of them is $0$.

\labelcref{it:hol-12} As $x$ is odd, $x\nu\equiv\nu$. On $\Gamma_1$ we take the residues of $x$, $x(\nu-2)\equiv\nu-2x$ and $x(\nu+1)\equiv\nu+x$. On $\Gamma_2$, $xN/4\equiv N/4$ or $3N/4$ as $x\equiv1$ or $3\pmod4$, so the residues of $x(N/4-1)$ and $x(3N/4-1)$ are, in some order, those of $N/4-x$ and $3N/4-x$, and we take them with that of $2x$. On the four intervals of $[x]$ these residues and their sums are
\[
\begin{array}{@{}llll@{}}
[x] & \Gamma_1 & \Gamma_2 & \text{sum}\\
(0,N/4) & (x,\nu-2x,\nu+x) & (2x,N/4-x,3N/4-x) & N\\
(N/4,\nu) & (x,3\nu-2x,\nu+x) & (2x,5N/4-x,3N/4-x) & 2N\\
(\nu,3N/4) & (x,3\nu-2x,x-\nu) & (2x-N,5N/4-x,3N/4-x) & N\\
(3N/4,N) & (x,5\nu-2x,x-\nu) & (2x-N,5N/4-x,7N/4-x) & 2N
\end{array}
\]
The ends of the intervals are multiples of $N/4$, at which a residue vanishes when $x$ is odd.

\labelcref{it:hol-4} Here $N/4$ is odd, and as in \labelcref{it:hol-12} the residues of $x(N/4-2)$ and $x(3N/4-2)$ are those of $N/4-2x$ and $3N/4-2x$. Let $y=[2x]$, which is even, so $y\ne N/4,3N/4$. On the four intervals of $y$ the residues of $4x$, $N/4-y$ and $3N/4-y$ and their sums are
\[
\begin{array}{@{}lll@{}}
y & \text{residues} & \text{sum}\\
(0,N/4) & (2y,N/4-y,3N/4-y) & N\\
(N/4,\nu) & (2y,5N/4-y,3N/4-y) & 2N\\
(\nu,3N/4) & (2y-N,5N/4-y,3N/4-y) & N\\
(3N/4,N) & (2y-N,5N/4-y,7N/4-y) & 2N
\end{array}
\]
So $[4x]=[2y]$ lies in $(0,\nu)$ exactly in the first and the third case. If $y\in\{0,\nu\}$, then $4x\equiv0$ and $[4x]=0$.

\labelcref{it:hol-s} On the four intervals of $[x]$ the residues of $x$, $2x$, $-3x$ and their sums are
\[
\begin{array}{@{}lll@{}}
[x] & \text{residues} & \text{sum}\\
(0,N/3) & (x,2x,N-3x) & N\\
(N/3,\nu) & (x,2x,2N-3x) & 2N\\
(\nu,2N/3) & (x,2x-N,2N-3x) & N\\
(2N/3,N) & (x,2x-N,3N-3x) & 2N
\end{array}
\]
None is $0$, as $x$ is odd and $3\nmid N$.

Finally $u_\iota x\equiv x+\nu$ preserves the conditions in \labelcref{it:hol-12} and \labelcref{it:hol-4}, as $[x]$ modulo $\nu$ and $[4x]$ do not change.
\end{proof}

\begin{proposition}\label{prop:closed-group}
Let $\Delta$ be $\Gamma_1$ with $N\ge8$, $\Gamma_2$ with $8\mid N$, or $\Gamma_4$ with $N\equiv4\pmod8$ and $N\ge12$. Then $\Delta$ has no witness, and $C=\{\pm1,\pm u_\iota\}$ is closed. Its conductor divides $\nu$, and $C\ne F$ when $\varphi(N)>4$.
\end{proposition}

\begin{proof}
\emph{No witness.} On $\Gamma_1$ and $\Gamma_2$ let $x\in\Phi$ be a unit with $x\notin\{1,u_\iota\}$, and $r$ its residue modulo $\nu$. By \cref{lem:hol}\labelcref{it:hol-12}, $r$ is odd with $3\le r<N/4$, and the residue of $2-x$ modulo $\nu$ is $\nu+2-r>N/4$, so $2-x\notin\Phi$. On $\Gamma_4$ let $x\in\Phi$ be a unit and $r=[4x]$, so $0<r<\nu$ and $4\mid r$. If $r=4$, then $x\equiv1\pmod{N/4}$, and as $N/4$ is odd the odd such $x$ are $1$ and $u_\iota$. If $r=8$, then $4(2-x)\equiv0$ and $2-x\notin\Phi$. If $r\ge12$, then $[4(2-x)]=N+8-r>\nu$, and $2-x\notin\Phi$. In each case $2x\equiv2$ or $2-x\notin\Phi$.

\emph{$C$ is closed.} As $u_\iota\ne\pm1$, $C$ is a subgroup of $G$ of order $4$; by \cref{lem:P} we check (P) on the diagonals $1-a'$, $a'\in C$, and only pairs of odd characters need checking, since the diagonal is even and every unit is odd. The diagonal $0$ carries no pair, as at most one of $\pm x$ lies in $\Phi$. On the diagonal $1-u_\iota=-\nu$, a pair $(x,b)$ with a unit member, say $x$, has $b\equiv-x-\nu=-u_\iota x$, which is not in $\Phi$ by the stability in \cref{lem:hol}; so this diagonal carries no pair with a unit member. On the diagonal $1+u_\iota=2+\nu$, the pairs of odd characters are the $(x,u_\iota(2-x))$, as $2-x$ is odd; by the stability, they are the images of the pairs $(x,2-x)$ of the diagonal $2$, with the same units and with quotients multiplied by $u_\iota\in C$. On the diagonal $2$, a pair with a unit member $x$ has $2x\equiv2$, as there is no witness; so $x=2-x\in\{1,u_\iota\}$, and (P) holds.

Finally $K_\nu=\{1,u_\iota\}\subset C$, so the conductor of $C$ divides $\nu$; and $G\subset F$ has $\varphi(N)$ elements.
\end{proof}

As $N'=N$ when $4\mid N$, the conductor of $C$ lies strictly between $1$ and $N'$ when $\varphi(N)>4$, and $C$ does not contain $H_{12}$ once $\varphi(N)>8$: on these triangles (D) fails. We use cylinders instead.

\paragraph{Free sets of cylinders.} Let $\lambda\in\C^\times$ be such that $(X,\lambda\omega)$ is horizontally periodic, with maximal horizontal cylinders $C_1,\dots,C_r$ of heights $h_i$, circumferences $c_i$ and moduli $m_i=h_i/c_i$, and let $\Xi_i=I_{C_i}$ be Wright's class of $C_i$ (\cref{ssec:cylinders}). A non-empty set $\mathcal G$ of these cylinders is \emph{free} if the $\Q$-span of the moduli of the cylinders in $\mathcal G$ meets the $\Q$-span of the moduli of the other cylinders only in $0$.

\begin{lemma}\label{lem:free-set}
Let $\Delta$ be scalene, $\Delta\ne\tri123{6}$, let $\mathcal G$ be a free set of maximal horizontal cylinders of $(X,\lambda\omega)$, and $\xi=\sum_{C_i\in\mathcal G}h_i\Xi_i$. Then $(T^k)^*\xi\in V$ for every $k\in\Z/N$. If a segment $\sigma$ joining two points of $\Sigma$ meets $C_i$ in finitely many open segments, each joining the two boundary components of $C_i$, then $\Xi_i(\sigma)$ is the number of these segments that run from the bottom of $C_i$ to its top minus the number that run from its top to its bottom.
\end{lemma}

\begin{proof}
Let $t_i=m_i$ for $C_i\in\mathcal G$ and $t_i=0$ otherwise. If $\sum_iq_im_i=0$ with $q_i\in\Q$, then $\sum_{C_i\in\mathcal G}q_im_i=-\sum_{C_i\notin\mathcal G}q_im_i$ lies in both $\Q$-spans, so it is $0$, and $\sum_iq_it_i=0$. So $t$ satisfies every rational linear relation among the moduli, and Wright's Lemma~3.1 with his Corollary~3.4 \cite{WrightCyl}, in the form \cite[Lemma~2.8]{P23} with $\Sigma'=\Sigma$, give $\sum_it_ic_i\Xi_i=\xi\in V$. As $T^*V=V$ \cite[Lemma~2.4]{P23}, $(T^k)^*\xi\in V$.

For the second statement let $y\in(0,h_i)$ be the height in $C_i$ above its bottom, $\rho\colon(0,h_i)\to[0,1]$ smooth, $0$ near $0$ and $1$ near $h_i$, and $\beta$ the closed form $d(\rho\circ y)$ on $C_i$, extended by $0$. Its integral is $0$ on relative cycles disjoint from $C_i$ and on a core curve of $C_i$, and $1$ on a path in the closure of $C_i$ from a zero on its bottom to a zero on its top. Relative cycles of these kinds span $H_1(X,\Sigma;\Z)$ \cite[p.~420]{WrightCyl}, and $\Xi_i$ takes the same values on them; so $\beta$ represents $\Xi_i$. On each open segment of $\sigma\cap C_i$ the integral of $\beta$ is $1$ from the bottom to the top and $-1$ from the top to the bottom, and $\beta$ vanishes on the rest of $\sigma$.
\end{proof}

\paragraph{The star.} Let $\Delta=\tri1qrN$ be scalene with $r>N/2$, with vertices $A$, $B$, $C$ of angles $\theta$, $q\theta$, $r\theta$, $\theta=\pi/N$, scaled so that $\lvert BC\rvert=1$. For $j\in\Z/2N$ let
\[
v_j=\rho_j\,(\sin j\theta,\cos j\theta),\qquad \rho_j=\lvert AC\rvert=\frac{\sin q\theta}{\sin\theta}\ (j\text{ even}),\qquad \rho_j=\lvert AB\rvert=\frac{\sin r\theta}{\sin\theta}\ (j\text{ odd}),
\]
and let $e_j$ be the side with ends $v_{j-1}$ and $v_j$. The polygon $\mathcal P$ with vertices $v_0,v_{-1},v_{-2},\dots$ in counterclockwise order is the star of \cite[\S5.3]{P21}, placed as in the proof of \cite[Theorem~5.15]{P21} (there $\phi=\pi/2-j_0\theta$, $B_k=v_{j_0-2k}$ and $C_k=v_{j_0-2k-1}$ for a fixed odd $j_0$). It is the union of the $2N$ copies $Ov_{j-1}v_j$ of $\Delta$ with the vertex $A$ at the origin $O$; the $v_j$ with $j$ even are copies of $C$, the others copies of $B$.

\begin{lemma}\label{lem:star}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:st-glue} The unfolding is $\mathcal P$ with, for even $i$, the side $e_i$ glued by a translation to $e_{i-2q-1}$, $v_i$ to $v_{i-2q-2}$ and $v_{i-1}$ to $v_{i-2q-1}$; $O$ is a regular point, and $\omega$ is a non-zero multiple of $dz$.
\item\label{it:st-T} The rotation about $O$ through $2\theta$ maps $v_j$ to $v_{j-2}$ and $e_j$ to $e_{j-2}$, and induces $T$.
\item\label{it:st-H1} Suppose that every vertex of $\mathcal P$ lies in $\Sigma$, and let $\mathrm a$ be a side $e_j$ with an orientation. Then $H_1(X,\Sigma;\Z)$ is free with basis $T^k\mathrm a$, $k\in\Z/N$; for $\ell\in\Z/N$, $H^1(X,\Sigma)_\ell$ is spanned by the class $\varphi_\ell$ with $\varphi_\ell(T^k\mathrm a)=\zeta^{\ell k}$; and for $\xi\in H^1(X,\Sigma;\C)$ the classes $(T^k)^*\xi$ span $\bigoplus_{\ell:\hat\xi(\ell)\ne0}H^1(X,\Sigma)_\ell$, where $\hat\xi(\ell)=\frac1N\sum_k\zeta^{-\ell k}\xi(T^k\mathrm a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{it:st-glue} This is \cite[Lemma~5.12]{P21} in our labels: there $b_k=e_{j_0-2k}$ is glued to $c_{k-q-1}=e_{j_0-2k+2q+1}$, with $B_k\mapsto B_{k-q}$ and $C_k\mapsto C_{k-q-1}$; put $i=j_0-2k+2q+1$. The unfolding is $(X,\omega)$ up to a non-zero factor (\cref{ssec:cylinders}).

\labelcref{it:st-T} The rotation $R$ adds $2\theta$ to arguments and $\rho_{j-2}=\rho_j$, so $R(v_j)=v_{j-2}$. The rule of \labelcref{it:st-glue} is invariant under $j\mapsto j-2$, so $R$ induces an automorphism of $X$ with $R^*\omega=\zeta\omega$, which is a power of $T$ \cite[Theorem~6.2]{P23}, hence $T$.

\labelcref{it:st-H1} The points of $\Sigma$, the $N$ classes of glued pairs of sides, each containing one side of odd index, and the interior of $\mathcal P$ form a cell structure on $X$. Each $1$-cell occurs twice in the boundary of the $2$-cell, with opposite orientations, as the gluings are translations; so $H_1(X,\Sigma;\Z)$ is free on the $1$-cells, which by \labelcref{it:st-T} are the $T^k\mathrm a$ up to orientation. So $(T^*\xi)(T^k\mathrm a)=\xi(T^{k+1}\mathrm a)$, $T^*\varphi_\ell=\zeta^\ell\varphi_\ell$, $\xi=\sum_\ell\hat\xi(\ell)\varphi_\ell$, and $\frac1N\sum_k\zeta^{-\ell k}(T^k)^*\xi=\hat\xi(\ell)\varphi_\ell$.
\end{proof}

\paragraph{The triangle \texorpdfstring{$\Gamma_1$}{Gamma1}.} Let $\nu\ge8$ be even, $N=2\nu$, $\Delta=\Gamma_1=\tri1{\nu-2}{\nu+1}N$, $\theta=\pi/N$ and $\kappa=2\cos2\theta$, and let $\mathcal P$, $v_j$, $e_j$, $j\in\Z/4\nu$, be as above with $q=\nu-2$, $r=\nu+1$. So $\rho_j=\cos2\theta/\sin\theta$ for even $j$ and $\rho_j=\cot\theta$ for odd $j$, and \cref{lem:star}\labelcref{it:st-glue} reads: \emph{for even $i$, $e_i$ is glued to $e_{i+2\nu+3}$, with $v_i\leftrightarrow v_{i+2\nu+2}$ and $v_{i-1}\leftrightarrow v_{i+2\nu+3}$}, the rule of the proof of \cite[Theorem~5.15]{P21}. The copies of $C$ form one point of cone angle $2\pi(\nu+1)$, and the copies of $B$ form $g_B=\gcd(\nu-2,4)$ points of cone angle $2\pi(\nu-2)/g_B\ge4\pi$; so every vertex of $\mathcal P$ lies in $\Sigma$. The half-turn $z\mapsto-z$ is $T^\nu=\iota$; it maps $v_j$ to $v_{j+2\nu}$ and $e_j$ to $e_{j+2\nu}$.

Let $y_j$ be the height of $v_j$, $x(v_j)=\rho_j\sin j\theta$ and $w_j=y_{j-1}-y_j$. By the proof of \cite[Theorem~5.15]{P21}, for $1\le j\le\nu$, $w_j=\sin((j+1)\theta)$ for even $j$ and $w_j=\sin((j-2)\theta)$ for odd $j$, and
\[
0=y_\nu<y_{\nu-1}<\dots<y_3<y_2<y_0<y_1,\qquad y_1-y_0=\sin\theta,\qquad y_0-y_2=\kappa\sin\theta .
\]
The reflection $x\mapsto-x$ maps $v_j$ to $v_{-j}$ and $e_j$ to $e_{1-j}$. The part of $\partial\mathcal P$ in the upper half-plane is the chain $v_{-\nu},\dots,v_\nu$; its right half rises along $e_1$ from $v_0$ to $v_1$ and then descends strictly to $v_\nu$, and its left half is the mirror image. So a horizontal line at a height in $(0,y_1)$ that is not the height of a vertex meets $\mathcal P$ in: for heights in $(y_j,y_{j-1})$, $3\le j\le\nu$, one chord from $e_{1-j}$ to $e_j$, and these chords form the strip $\Pi_j$, of height $w_j$; for heights in $(y_2,y_0)$, one chord from $e_{-1}$ to $e_2$, passing below $v_0$, forming the neck $\mathrm N$, of height $\kappa\sin\theta$; for heights in $(y_0,y_1)$, two chords, from $e_1$ to $e_2$ and from $e_{-1}$ to $e_0$, forming the right and the left tip, of height $\sin\theta$. The neck and the tips are the strips $\Pi_2$ and $\Pi_1^{\mathrm r}$, $\Pi_1^{\mathrm l}$ of \cite[\S8.3]{P23}, written there for an odd $d$ in place of $\nu$; that the chords lie in $\mathcal P$ is \cite[Lemma~5.13]{P21} and the paragraph after it. The lower half of $\mathcal P$ is the union of the images $\Pi'_j=\iota(\Pi_j)$, with left side $e_{2\nu+j}$ and right side $e_{2\nu+1-j}$ and top at the height $-y_j$, of $\mathrm N'=\iota(\mathrm N)$ and of the two lower tips. \Cref{fig:Gamma1-star} shows these pieces at $\nu=8$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm,line join=round,line cap=round]
\draw[line width=0.2pt,black!55] (0,0) -- (0.000,4.736);
\draw[line width=0.2pt,black!55] (0,0) -- (0.981,4.931);
\draw[line width=0.2pt,black!55] (0,0) -- (1.812,4.375);
\draw[line width=0.2pt,black!55] (0,0) -- (2.793,4.180);
\draw[line width=0.2pt,black!55] (0,0) -- (3.349,3.349);
\draw[line width=0.2pt,black!55] (0,0) -- (4.180,2.793);
\draw[line width=0.2pt,black!55] (0,0) -- (4.375,1.812);
\draw[line width=0.2pt,black!55] (0,0) -- (4.931,0.981);
\draw[line width=0.2pt,black!55] (0,0) -- (4.736,0.000);
\draw[line width=0.2pt,black!55] (0,0) -- (4.931,-0.981);
\draw[line width=0.2pt,black!55] (0,0) -- (4.375,-1.812);
\draw[line width=0.2pt,black!55] (0,0) -- (4.180,-2.793);
\draw[line width=0.2pt,black!55] (0,0) -- (3.349,-3.349);
\draw[line width=0.2pt,black!55] (0,0) -- (2.793,-4.180);
\draw[line width=0.2pt,black!55] (0,0) -- (1.812,-4.375);
\draw[line width=0.2pt,black!55] (0,0) -- (0.981,-4.931);
\draw[line width=0.2pt,black!55] (0,0) -- (0.000,-4.736);
\draw[line width=0.2pt,black!55] (0,0) -- (-0.981,-4.931);
\draw[line width=0.2pt,black!55] (0,0) -- (-1.812,-4.375);
\draw[line width=0.2pt,black!55] (0,0) -- (-2.793,-4.180);
\draw[line width=0.2pt,black!55] (0,0) -- (-3.349,-3.349);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.180,-2.793);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.375,-1.812);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.931,-0.981);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.736,-0.000);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.931,0.981);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.375,1.812);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.180,2.793);
\draw[line width=0.2pt,black!55] (0,0) -- (-3.349,3.349);
\draw[line width=0.2pt,black!55] (0,0) -- (-2.793,4.180);
\draw[line width=0.2pt,black!55] (0,0) -- (-1.812,4.375);
\draw[line width=0.2pt,black!55] (0,0) -- (-0.981,4.931);
\draw[line width=0.35pt] (-1.273,4.736) -- (1.273,4.736);
\draw[line width=0.35pt] (-1.812,4.375) -- (1.812,4.375);
\draw[line width=0.35pt] (-2.793,4.180) -- (2.793,4.180);
\draw[line width=0.35pt] (-3.349,3.349) -- (3.349,3.349);
\draw[line width=0.35pt] (-4.180,2.793) -- (4.180,2.793);
\draw[line width=0.35pt] (-4.375,1.812) -- (4.375,1.812);
\draw[line width=0.35pt] (-4.931,0.981) -- (4.931,0.981);
\draw[line width=0.35pt] (-4.736,0.000) -- (4.736,0.000);
\draw[line width=0.35pt] (-1.273,-4.736) -- (1.273,-4.736);
\draw[line width=0.35pt] (-1.812,-4.375) -- (1.812,-4.375);
\draw[line width=0.35pt] (-2.793,-4.180) -- (2.793,-4.180);
\draw[line width=0.35pt] (-3.349,-3.349) -- (3.349,-3.349);
\draw[line width=0.35pt] (-4.180,-2.793) -- (4.180,-2.793);
\draw[line width=0.35pt] (-4.375,-1.812) -- (4.375,-1.812);
\draw[line width=0.35pt] (-4.931,-0.981) -- (4.931,-0.981);
\draw[line width=0.35pt] (-4.736,-0.000) -- (4.736,-0.000);
\draw[line width=0.5pt] (0.000,4.736) -- (-0.981,4.931) -- (-1.812,4.375) -- (-2.793,4.180) -- (-3.349,3.349) -- (-4.180,2.793) -- (-4.375,1.812) -- (-4.931,0.981) -- (-4.736,-0.000) -- (-4.931,-0.981) -- (-4.375,-1.812) -- (-4.180,-2.793) -- (-3.349,-3.349) -- (-2.793,-4.180) -- (-1.812,-4.375) -- (-0.981,-4.931) -- (0.000,-4.736) -- (0.981,-4.931) -- (1.812,-4.375) -- (2.793,-4.180) -- (3.349,-3.349) -- (4.180,-2.793) -- (4.375,-1.812) -- (4.931,-0.981) -- (4.736,0.000) -- (4.931,0.981) -- (4.375,1.812) -- (4.180,2.793) -- (3.349,3.349) -- (2.793,4.180) -- (1.812,4.375) -- (0.981,4.931) -- cycle;
\draw[line width=0.4pt] (5.381,0) -- (5.381,4.931);
\draw[line width=0.4pt] (5.271,0.000) -- (5.491,0.000);
\draw[line width=0.4pt] (5.271,0.981) -- (5.491,0.981);
\draw[line width=0.4pt] (5.271,1.812) -- (5.491,1.812);
\draw[line width=0.4pt] (5.271,2.793) -- (5.491,2.793);
\draw[line width=0.4pt] (5.271,3.349) -- (5.491,3.349);
\draw[line width=0.4pt] (5.271,4.180) -- (5.491,4.180);
\draw[line width=0.4pt] (5.271,4.375) -- (5.491,4.375);
\draw[line width=0.4pt] (5.271,4.736) -- (5.491,4.736);
\draw[line width=0.4pt] (5.271,4.931) -- (5.491,4.931);
\node[anchor=west,inner sep=0pt] at (5.801,0.490) {\tiny $\Pi_{8}$};
\node[anchor=west,inner sep=0pt] at (5.801,1.397) {\tiny $\Pi_{7}$};
\node[anchor=west,inner sep=0pt] at (5.801,2.303) {\tiny $\Pi_{6}$};
\node[anchor=west,inner sep=0pt] at (5.801,3.071) {\tiny $\Pi_{5}$};
\node[anchor=west,inner sep=0pt] at (5.801,3.764) {\tiny $\Pi_{4}$};
\draw[line width=0.2pt] (5.491,4.278) -- (5.721,4.210);
\node[anchor=west,inner sep=0pt] at (5.801,4.210) {\tiny $\Pi_{3}$};
\draw[line width=0.2pt] (5.491,4.555) -- (5.721,4.620);
\node[anchor=west,inner sep=0pt] at (5.801,4.620) {\tiny $\mathrm N$};
\draw[line width=0.2pt] (5.491,4.833) -- (5.721,5.030);
\node[anchor=west,inner sep=0pt] at (5.801,5.030) {\tiny tips};
\node[above right=1pt,inner sep=0.3pt] at (0.981,4.931) {\tiny$v_1$};
\node[above left=1pt,inner sep=0.3pt] at (-0.981,4.931) {\tiny$v_{-1}$};
\node[above right=1pt,inner sep=0.3pt] at (1.812,4.375) {\tiny$v_2$};
\node[above left=1pt,inner sep=0.3pt] at (-1.812,4.375) {\tiny$v_{-2}$};
\node[below right=1pt,inner sep=0.3pt] at (4.736,0.000) {\tiny$v_{8}$};
\node[below left=1pt,inner sep=0.3pt] at (-4.736,-0.000) {\tiny$v_{-8}$};
\node[above=1.2pt,inner sep=0.3pt] at (0.000,4.931) {\tiny$v_0$};
\fill (0,0) circle[radius=0.8pt];
\node[below right=0.6pt,inner sep=0.4pt,fill=white] at (0,0) {\tiny$O$};
\end{tikzpicture}
\caption{The star $\mathcal P$ of $\Gamma_1$ at $\nu=8$, the union of the $32$ copies $Ov_{j-1}v_j$ of $\Delta$. The horizontal chords through its vertices cut its upper half into the two tips, the neck $\mathrm N$ and the strips $\Pi_3,\dots,\Pi_8$, marked on the right at their heights, and its lower half into their images under $\iota$.}\label{fig:Gamma1-star}
\end{figure}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:Gamma1-decomp}
The horizontal direction of $X$ is completely periodic, with exactly $\nu$ maximal cylinders: the cylinders $C_{\mathrm T}$, $C_{\mathrm W}$, $C_{\mathrm Z_j}$ and $C_{\mathrm Y}$ of the table and their images under $\iota$.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright}p{3.2cm}>{\raggedright}p{4.4cm}l>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
cylinder & made of & height & circumference\\
\midrule
$C_{\mathrm T}$ & right tip, top slab of $\Pi'_5$, left tip, $\Pi'_3$ & $\sin\theta$ & $2\kappa(\kappa+2)\cos\theta$\\
$C_{\mathrm W}$ & $\mathrm N$, bottom slab of $\Pi'_5$ & $\kappa\sin\theta$ & $2\kappa(\kappa+1)\cos\theta$\\
$C_{\mathrm Z_j}$, $j$ even, $4\le j\le\nu-4$ & $\Pi_j$, $\Pi'_{j+3}$ & $\sin((j+1)\theta)$ & $2\kappa\cot\theta\,\sin((j+1)\theta)$\\
$C_{\mathrm Y}$ & $\Pi_{\nu-2}$, $\Pi_\nu$ & $\cos\theta$ & $2\kappa\cot\theta\,\cos\theta$\\
\bottomrule
\end{tabular}
\end{center}
Their moduli are $\tan\theta/(2\kappa(\kappa+2))$ for $C_{\mathrm T}$, $\tan\theta/(2(\kappa+1))$ for $C_{\mathrm W}$, and $\tan\theta/(2\kappa)$ for $C_{\mathrm Y}$ and each $C_{\mathrm Z_j}$; $\iota$ preserves moduli.
\end{proposition}

\begin{proof}
Each step uses the gluing rule and \cite[Lemma~5.14]{P21}: strips glued in a cycle, side to side at equal heights, form an annulus of closed horizontal leaves whose circumference is the sum of the lengths of the chords at corresponding heights, and it is a maximal cylinder if each of its boundary components contains a point of $\Sigma$.

$C_{\mathrm T}$: the right tip leaves through $e_2\to e_{2\nu+5}$, the left side of $\Pi'_5$, with $v_1\mapsto v_{2\nu+5}$, the top of $\Pi'_5$; as $\sin\theta<w_5=\sin3\theta$, it fills the top slab of $\Pi'_5$, of height $\sin\theta$. This slab leaves through $e_{2\nu-4}\to e_{-1}$, with $v_{2\nu-5}\mapsto v_{-1}$, the apex of the left tip, which it fills. The left tip leaves through $e_0\to e_{2\nu+3}$, the left side of $\Pi'_3$, with $v_{-1}\mapsto v_{2\nu+3}$; as $w_3=\sin\theta$ it fills $\Pi'_3$, which leaves through $e_{2\nu-2}\to e_1$, the left side of the right tip, with $v_{2\nu-3}\mapsto v_1$. On the upper boundary the tips have width $0$, so the circumference is $2x(v_5)+2x(v_3)=2\cot\theta(\sin5\theta+\sin3\theta)=16\cos^3\theta\cos2\theta=2\kappa(\kappa+2)\cos\theta$, as $\kappa+2=4\cos^2\theta$.

$C_{\mathrm W}$: the neck has heights $(y_1-\sin3\theta,y_1-\sin\theta)$ and leaves through $e_2\to e_{2\nu+5}$, whose translation takes $y_1$ to $-y_5$; so it fills the part of $\Pi'_5$ of heights $(-y_4,-y_5-\sin\theta)$, the bottom slab, which leaves through $e_{2\nu-4}\to e_{-1}$, whose translation takes $-y_5$ to $y_1$, and arrives at the left side of $\mathrm N$. On the lower boundary the circumference is $2x(v_2)+2x(v_4)=4\rho_0\sin3\theta\cos\theta=2\kappa(\kappa+1)\cos\theta$, as $\sin3\theta/\sin\theta=\kappa+1$.

$C_{\mathrm Z_j}$, $j$ even, $4\le j\le\nu-4$: $e_j\to e_{2\nu+j+3}$, the left side of $\Pi'_{j+3}$, with $v_{j-1}$, the top of $\Pi_j$, going to $v_{2\nu+j+3}$, the top of $\Pi'_{j+3}$, and $w_{j+3}=\sin((j+1)\theta)=w_j$. The strip $\Pi'_{j+3}$ leaves through its right side $e_{2\nu-j-2}\to e_{1-j}$, the left side of $\Pi_j$, top to top. The circumference is $2x(v_{j-1})+2x(v_{j+3})=4\cot\theta\cos2\theta\sin((j+1)\theta)$.

$C_{\mathrm Y}$, where $\nu$ even enters: $e_{\nu-2}\to e_{1-\nu}$, the left side of $\Pi_\nu$, with $v_{\nu-3}$, the top of $\Pi_{\nu-2}$, going to $v_{1-\nu}$, the top of $\Pi_\nu$, and $w_{\nu-2}=\sin((\nu-1)\theta)=\cos\theta=w_\nu$. The strip $\Pi_\nu$ leaves through $e_\nu\to e_{3-\nu}$, the left side of $\Pi_{\nu-2}$, with $v_{\nu-1}\mapsto v_{3-\nu}$. The circumference is $2\cot\theta(\sin((\nu-3)\theta)+\sin((\nu-1)\theta))=4\cot\theta\cos2\theta\cos\theta$.

The boundary components of $C_{\mathrm T}$, $C_{\mathrm W}$, $C_{\mathrm Z_j}$, $C_{\mathrm Y}$ contain $v_1$ and $v_0$; $v_0$ and $v_{\pm2}$; $v_{j-1}$ and $v_j$; $v_{\nu-3}$ and $v_{\nu-2}$; all lie in $\Sigma$, so these annuli and their images under $\iota$ are maximal cylinders. Each upper piece is used once: the tips by $C_{\mathrm T}$, $\mathrm N$ by $C_{\mathrm W}$, $\Pi_3$ and the two slabs of $\Pi_5$ by $\iota(C_{\mathrm T})$ and $\iota(C_{\mathrm W})$, $\Pi_k$ by $C_{\mathrm Z_k}$ for even $k\in[4,\nu-4]$ and by $\iota(C_{\mathrm Z_{k-3}})$ for odd $k\in[7,\nu-1]$, and $\Pi_{\nu-2}$, $\Pi_\nu$ by $C_{\mathrm Y}$. The lower pieces are the images under $\iota$. So the cylinders cover $X$ up to finitely many segments, and there are $2(3+(\nu-6)/2)=\nu$ of them.
\end{proof}

\begin{lemma}\label{lem:Gamma1-free}
The set $\{C_{\mathrm T},\iota(C_{\mathrm T})\}$ is free.
\end{lemma}

\begin{proof}
Multiplied by $2\kappa(\kappa+1)(\kappa+2)/\tan\theta$, the moduli of $C_{\mathrm T}$, $C_{\mathrm W}$ and of $C_{\mathrm Y}$ and the $C_{\mathrm Z_j}$ become $\kappa+1$, $\kappa(\kappa+2)$ and $(\kappa+1)(\kappa+2)$. If $\kappa+1=\alpha\kappa(\kappa+2)+\beta(\kappa+1)(\kappa+2)$ with $\alpha,\beta\in\Q$, then $\kappa$ is a root of $(\alpha+\beta)t^2+(2\alpha+3\beta-1)t+(2\beta-1)$, which is not the zero polynomial, as $\alpha+\beta=0$ and $2\beta=1$ give $2\alpha+3\beta-1=-\frac12$. But $\kappa=2\cos(2\pi/N)$ has degree $\varphi(N)/2\ge4$ over $\Q$, as $N\ge16$.
\end{proof}

\begin{theorem}\label{thm:Gamma1}
Let $4\mid N$, $N\ge16$, and $\Delta=\Gamma_1$. Then $V=E^-$; so $S=F$ and $\mathcal M=\mathcal L$.
\end{theorem}

\begin{proof}
Let $\mathrm a$ be the side $e_0$ oriented from $v_{-1}$ to $v_0$; by \cref{lem:star}\labelcref{it:st-T}, $T^k\mathrm a$ is $e_{-2k}$ oriented from $v_{-2k-1}$ to $v_{-2k}$, and by \cref{lem:star}\labelcref{it:st-H1} each $H^1(X,\Sigma)_\ell$ is a line. Let $\Xi$ and $\Xi'$ be the classes of $C_{\mathrm T}$ and $\iota(C_{\mathrm T})$, and $f(k)=\Xi(T^k\mathrm a)$. By the proof of \cref{prop:Gamma1-decomp}, the interior of $C_{\mathrm T}$ meets the sides of $\mathcal P$ only in open segments of $e_2$, $e_0$, $e_{2\nu-4}$ and $e_{2\nu-2}$, the right sides of its four pieces, each joining its top to its bottom; oriented from $v_{i-1}$ to $v_i$, each runs downwards. By \cref{lem:free-set},
\[
f(k)=-1\quad\text{for }k\equiv0,\ -1,\ 2-\nu,\ 1-\nu\pmod N,\qquad f(k)=0\text{ otherwise}.
\]
The half-turn $\iota$ preserves the orientation of $X$ and exchanges the tops and bottoms of horizontal cylinders, so $\Xi'(T^k\mathrm a)=-f(k+\nu)$. By \cref{prop:Gamma1-decomp,lem:Gamma1-free}, \cref{lem:free-set} applies to $\{C_{\mathrm T},\iota(C_{\mathrm T})\}$, whose cylinders have height $\sin\theta$; so $(T^k)^*\eta\in V$ for all $k$, where $\eta=\Xi+\Xi'$. As $\eta(T^k\mathrm a)=f(k)-f(k+\nu)$ and $\zeta^\nu=-1$,
\[
\hat\eta(\ell)=\frac{1-(-1)^\ell}{N}\sum_{k}\zeta^{-\ell k}f(k)=-\frac{1-(-1)^\ell}{N}\bigl(1+\zeta^\ell\bigr)\bigl(1+\zeta^{\ell(\nu-2)}\bigr).
\]
Let $\ell$ be odd. Then $1+\zeta^\ell\ne0$, as $\ell\not\equiv\nu$; and $\ell(\nu-2)\equiv\nu-2\ell\pmod N$, so $1+\zeta^{\ell(\nu-2)}=0$ would give $2\ell\equiv0$. So $\hat\eta(\ell)\ne0$ for every odd $\ell$, and by \cref{lem:star}\labelcref{it:st-H1} the $(T^k)^*\eta$ span $E^-$. With $V\subset E^-$ (\cref{ssec:ambient}), $V=E^-$. By \eqref{eq:Eminus} and \eqref{eq:S}, $S=F$, and $\mathcal M=\mathcal L$ by \cref{lem:fulldim}.
\end{proof}

On $\Gamma_2$ and $\Gamma_4$ the unfolding is the model of \cite[Lemma~5.1]{P21}. There are no relative characters, so $V\cap Z=0$. We find horizontal cylinders whose moduli are pairwise not rational multiples of each other, separated by a Galois automorphism, and bound the rank from below by \cref{lem:cyl}\labelcref{it:cyl-rank}; by \cref{lem:structure} the bound forces $H=G$, and $S=F$ follows, by \cref{thm:units} if $N>30$. On $\Gamma_4$ with $N\in\{28,36,44,60\}$ the cylinders are found by computation. The proofs are in the supplement (\S S3).

\begin{theorem}\label{thm:Gamma2}
Let $8\mid N$, $N\ge16$, and $\Delta=\Gamma_2$. The unfolding has $N/4-1$ horizontal cylinders whose moduli are pairwise not rational multiples of each other. Hence $S=F$ and $\mathcal M=\mathcal L$.
\end{theorem}

\begin{theorem}\label{thm:Gamma4}
Let $N\equiv4\pmod8$, $N\ge28$, and $\Delta=\Gamma_4$. Then $\operatorname{rank}\mathcal M=N/4-1$, $S=F$ and $\mathcal M=\mathcal L$.
\end{theorem}

\subsection{The families \texorpdfstring{$\Lambda$ and $\Theta_0$}{Lambda and Theta0}}\label{ssec:short}

\begin{lemma}\label{lem:T-hol}
Let $N$ be even, $c,\sigma\ge1$ with $c+2\sigma=\nu$, and $\Delta=\tri c\sigma{\sigma+\nu}N$. An odd $x$ lies in $\Phi$ if and only if $0<[xc]<\nu$.
\end{lemma}

\begin{proof}
Put $r=[xc]$. As $x$ is odd, $2x\sigma=x\nu-xc\equiv\nu-r$, and $\nu-r$ is even, as $r\equiv c\equiv\nu\pmod2$. So with $\rho=(\nu-r)/2$ the residues of $x\sigma$ and $x(\sigma+\nu)\equiv x\sigma+\nu$ are those of $\rho$ and $\rho+\nu$. If $0<r<\nu$, then $0<\rho<\nu/2$ and the three residues add up to $r+\rho+(\rho+\nu)=N$. If $\nu<r<N$, then $-\nu/2<\rho<0$ and they add up to $r+(\rho+N)+(\rho+\nu)=2N$. If $r\in\{0,\nu\}$, a residue is $0$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:B-shape}
Let $\nu\ge5$ be odd, $N=2\nu$, and $\Lambda=\tri1{(\nu-1)/2}{(3\nu-1)/2}N$. The subgroups $H\ni-1$ of $G$ with \textup{(P)} on $\Lambda$ are $\{\pm1\}$, the group $G$ when $\nu$ is prime, and $\{\pm1,\pm5\}$ when $\nu=13$. In particular $\Lambda$ satisfies \textup{(N$'$)} when $\nu\ge9$ is composite.
\end{theorem}

By \cref{lem:T-hol} with $c=1$, the odd elements of $\Phi$ are the odd integers of $(0,\nu)$, and (P) makes the elements of $H$ in $(0,\nu)$ a progression $1+jg$. If $H\ne\{\pm1\}$, the case $g=2$ gives $H=G$ with $\nu$ prime, $g=4$ gives $\nu=13$ and $H=\{\pm1,\pm5\}$, and $g\ge6$ is impossible. The proof is in the supplement (\S S4.8).

\needspace{4\baselineskip}
\begin{theorem}\label{thm:s12}
Let $4\mid N$, $3\nmid N$ and $N\ge40$. Every subgroup $H\ni-1$ of $G$ with \textup{(P)} on $\Theta_0=\tri2{\nu-3}{\nu+1}N$ is $\{\pm1\}$, or $N$ is a power of $2$ and $H=G$. So $\Theta_0$ satisfies \textup{(N$'$)}.
\end{theorem}

By \cref{lem:twin} we may work with $\tri12{N-3}N$, and there (P) makes the elements of $H$ in $(0,N/3)$ a progression $1+jg$. If $H\ne\{\pm1\}$, a case analysis on $g$ leaves $g=2$, and then every odd integer below $\nu$ lies in $H$, so that $N$ is a power of $2$. The proof is in the supplement (\S S4.8).

\subsection{The other families}\label{ssec:other-families}

The following statements are proved in the supplement (\S S4). For $N\not\equiv0\pmod4$ let $\sigma_0=0$ if $N$ is odd and $\sigma_0=\nu$ if $N\equiv2\pmod4$.

\begin{theorem}\label{thm:doubling}
Let $N$ be composite with $4\nmid N$ and with composite odd part, and let $\Delta$ have $\gcd(p_i,N)\le2$ for each $i$ and $2+\sigma_0\in\Phi$. Then $\Delta$ satisfies \textup{(N$'$)}.
\end{theorem}

Two instances of rule~\labelcref{it:rule} on the diagonal $1+k$, for a unit $k$ of a closed set, act like the map $k\mapsto(1\pm k)/2$ on its unit part; a unit part of conductor $N'$ is then forced to inject modulo every odd prime of $N$ and to be stable under this map, which is impossible when the odd part of $N$ is composite. The theorem applies to $\mathcal A_2=\tri1{\nu-2}{\nu+1}N$ with $N\equiv2\pmod4$ and $\nu$ composite: the residues of $(2+\nu)(1,\nu-2,\nu+1)$ are $\nu+2$, $\nu-4$ and $2$.

\begin{theorem}\label{thm:theta}
Let $N=4m$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:th-0} If $12\mid N$ and $N\ge84$, no subgroup $H\ni-1$ of $G$ other than $\{\pm1\}$ with conductor $N$ satisfies \textup{(P)} on $\Theta_0$.
\item\label{it:th-12} Let $m>1$ be odd, $\Theta_1=\tri14{N-5}N$ and $\Theta_2=\tri4{\nu-5}{\nu+1}N$. If $N\ge76$ and $m$ is not prime, no subgroup $H\ni-1$ of $G$ other than $\{\pm1\}$ satisfies \textup{(P)} on $\Theta_1$ or on $\Theta_2$. If $m\ge7$ is prime, every subgroup $H\ni-1$ with \textup{(P)} on $\Theta_1$ or on $\Theta_2$ is $\{\pm1\}$ or $G$.
\item\label{it:th-3} Let $m\ge45$ be odd and $\Theta_3=\tri4{\nu-3}{\nu-1}N$. Every subgroup $H\ni-1$ of $G$ other than $\{\pm1\}$ with \textup{(P)} on $\Theta_3$ has conductor different from $N$.
\end{enumerate}
So these triangles satisfy \textup{(N$'$)} at these $N$.
\end{theorem}

Here $\Theta_2$ has the numerators of $\Theta_1$ multiplied by $u_\iota$, so \cref{lem:twin} reduces it to $\Theta_1$.

\begin{theorem}\label{thm:Ad-dense}
Let $d\mid N$ with $n=N/d\ge5$ odd, and suppose that $N$ is odd and $d\ge3$, or $N\equiv d\equiv0\pmod4$, or $N\equiv d\equiv2\pmod4$ and $d\ge6$; suppose $N\ne15$. On the unfolding of $\mathcal A_d=\tri1{(N-d)/2-1}{(N+d)/2}N$ every unit lies in $S$. Hence $S=F$ when $N>30$.
\end{theorem}

The last sentence follows from \cref{thm:units}, as $S$ is closed.

\begin{theorem}\label{thm:A1-dense}
Let $N\ge7$ be odd, $N\ne9$, and $\Delta=\mathcal A_1=\tri1{(N-3)/2}{(N+1)/2}N$. Then $V=H^1(X,\Sigma;\C)$, and the orbit of the unfolding is dense in its connected component of $\mathcal H\bigl((N-1)/2,(N-5)/2\bigr)$ if $3\nmid N$, and of $\mathcal H\bigl((N-1)/2,((N-9)/6)^3\bigr)$ if $3\mid N$. In particular $S=F$.
\end{theorem}

Its proof is that of \cref{thm:Gamma1}: the unfolding is the star, and one free set of cylinders and its images under $T$ span $H^1(X,\Sigma;\C)$.

\begin{theorem}\label{thm:B-family}
Let $N>400$ and let $\Delta=\mathcal B_{k,d}$ be a triangle of the family $\mathcal B$ of \cref{prop:nowitness} with $d\ge5$, other than the sixteen triangles of \cref{prop:sixteen}. Then $\Delta$ satisfies \textup{(N$'$)}.
\end{theorem}

\needspace{4\baselineskip}
\begin{remark}\label{rem:cyl-question}
Delecroix and R\"uth ask whether the tangent vectors that the cylinder deformation theorem gives in the directions with cylinders eventually span the tangent space of the orbit closure \cite[Question~3.1]{DelecroixRuth}. On $\Gamma_1$ with $4\mid N$, $N\ge16$, and on $\mathcal A_1$ with $N\ge7$ odd, $N\ne9$, those of finitely many directions span it. The twist $\xi$ of a free set $\mathcal G$ of cylinders (\cref{lem:free-set}) lies in the span of the vectors that one step of their algorithm gives in the direction of $\mathcal G$ (\cref{ssec:upto58}), and $(T^k)^*\xi$ is the twist of the free set $T^{-k}(\mathcal G)$; in the proofs of \cref{thm:Gamma1,thm:A1-dense}, the $(T^k)^*\xi$ for one such $\xi$ span $V$.
\end{remark}

\section{An angle \texorpdfstring{$\pi/3$}{pi/3}}\label{sec:sixty}

In this section $12\mid N$ and $\Delta$ has an angle $\pi/3$. Let $p$ be the smaller of the two other numerators. Then
\[
\Delta=\tri{p}{N/3}{2N/3-p}{N},\qquad 1\le p<N/3,\qquad \gcd(p,N/3)=1,
\]
and conversely every such triple is a scalene triangle with an angle $\pi/3$ (its numerators are distinct as $p\ne N/3$, and their greatest common divisor is $\gcd(p,N/3)$). We name the vertices so that $A$ has the angle $p\pi/N$, $B$ the angle $\pi/3$ and $C$ the angle $(2N/3-p)\pi/N$, and we write
\[
\mu=N/12,\qquad \rho=p/\mu\in(0,4),\qquad g=\gcd(p,N).
\]
As $N/3=4\mu$ is even, $p$ is odd; and $g\in\{1,3\}$, with $g=3$ exactly when $3\mid p$.

By \cref{prop:Splus} the rules alone cannot give $S=F$ here. We find the units $\equiv\pm1\pmod{12}$ in $S$ by the rules (\cref{ssec:sixty-H}), and exclude $S\cap G=H_{12}$ with one cylinder of the direction of a side of $\Delta$, through \cref{lem:cyl} (\cref{ssec:sixty-test}). The cylinder must be written down exactly, and which cylinder works depends on $\rho$.

\begin{theorem}\label{thm:sixty}
Let $N>58$ with $12\mid N$, and let $\Delta=\tri{p}{N/3}{2N/3-p}{N}$ with $1\le p<N/3$ and $\gcd(p,N/3)=1$. Then every unit lies in $S$, $S=F$, and $\mathcal M=\mathcal L$.
\end{theorem}

The last two assertions follow from the first by \cref{thm:units,cor:ambient}. The proof is organized by four settings, which are disjoint and cover every $\Delta$ of \cref{thm:sixty}:
\begin{enumerate}[label=\textup{(\Roman*)},ref=\textup{(\Roman*)},leftmargin=*]
\item\label{it:sx-a} $N=12\cdot2^a3^b$ $(a,b\ge0)$ and $3\nmid p$;
\item\label{it:sx-b} $N=3\cdot2^{a+2}$ $(a\ge0)$ and $3\mid p$;
\item\label{it:sx-c} some prime $q\ge5$ divides $N$, and $3\nmid p$;
\item\label{it:sx-d} some prime $q\ge5$ divides $N$, and $3\mid p$.
\end{enumerate}
Indeed, if $3\mid p$ then $3\nmid N/3$, so $9\nmid N$, and if moreover no prime $q\ge5$ divides $N$ then $N=3\cdot2^{a+2}$. In \ref{it:sx-a} and \ref{it:sx-c}, $g=1$; in \ref{it:sx-b} and \ref{it:sx-d}, $g=3$. In \ref{it:sx-a} and \ref{it:sx-b} every element of $F$ is a unit, since it is prime to $6$ (proof of \cref{prop:Splus}).

\Cref{ssec:sixty-star} describes the unfolding as a star of $N$ isosceles triangles and $N/3$ equilateral ones (\cref{fig:sixty-star}) and follows the leaves of the directions of the sides $AB$ and $AC$. \Cref{ssec:sixty-test} states what one cylinder forces when $S\cap G=H_{12}$, as a test on the list of the cylinder's crossings. \Cref{ssec:sixty-H} proves that $H_{12}\subset S$, with the end of the proof at $N=12q$ and $24q$ in the supplement (\S S5.8). \Cref{ssec:sixty-explicit} constructs cylinders of the direction of $AC$ that pass the test on whole ranges of $\rho$ and carries the case $p=1$ through in full (\cref{prop:sixty-p1}), and \cref{ssec:sixty-plan} gives the plan of the proof in the four settings, whose cases are treated in the supplement (\S S5).

\subsection{The star}\label{ssec:sixty-star}

Let $\vartheta=\pi/N$ and $\alpha=p\vartheta$, the angle at $A$, so that $0<\alpha<\pi/3$. Scale $\Delta$ so that its circumscribed circle has diameter $1$; then
\[
\lvert BC\rvert=s:=\sin\alpha,\qquad \lvert CA\rvert=\tfrac{\sqrt3}{2},\qquad \lvert AB\rvert=\ell:=\sin(\tfrac\pi3+\alpha)=\tfrac{\sqrt3}{2}\cos\alpha+\tfrac12\sin\alpha .
\]
Directions in the plane are angles modulo $2\pi$, and $\zeta=e^{2\pi i/N}$; for a real $x$ we write $\zeta^x=e^{2\pi ix/N}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.00cm,y=1.00cm,line join=round,line cap=round]
\fill[black!38] (1.210,4.517) -- (0.000,4.677) -- (-1.210,4.517) -- cycle;
\fill[black!38] (1.210,4.517) -- (1.144,4.677) -- (0.000,4.677) -- cycle;
\fill[black!38] (4.050,-2.338) -- (4.116,-2.179) -- (-4.116,-2.179) -- (-4.050,-2.338) -- cycle;
\fill[black!38] (4.050,-2.338) -- (5.260,-2.179) -- (4.116,-2.179) -- cycle;
\draw[line width=0.2pt,black!55] (0,0) -- (0.000,-4.677);
\draw[line width=0.2pt,black!55] (0,0) -- (1.210,-4.517);
\draw[line width=0.2pt,black!55] (0,0) -- (2.338,-4.050);
\draw[line width=0.2pt,black!55] (0,0) -- (3.307,-3.307);
\draw[line width=0.2pt,black!55] (0,0) -- (4.050,-2.338);
\draw[line width=0.2pt,black!55] (0,0) -- (4.517,-1.210);
\draw[line width=0.2pt,black!55] (0,0) -- (4.677,0.000);
\draw[line width=0.2pt,black!55] (0,0) -- (4.517,1.210);
\draw[line width=0.2pt,black!55] (0,0) -- (4.050,2.338);
\draw[line width=0.2pt,black!55] (0,0) -- (3.307,3.307);
\draw[line width=0.2pt,black!55] (0,0) -- (2.338,4.050);
\draw[line width=0.2pt,black!55] (0,0) -- (1.210,4.517);
\draw[line width=0.2pt,black!55] (0,0) -- (0.000,4.677);
\draw[line width=0.2pt,black!55] (0,0) -- (-1.210,4.517);
\draw[line width=0.2pt,black!55] (0,0) -- (-2.338,4.050);
\draw[line width=0.2pt,black!55] (0,0) -- (-3.307,3.307);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.050,2.338);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.517,1.210);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.677,0.000);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.517,-1.210);
\draw[line width=0.2pt,black!55] (0,0) -- (-4.050,-2.338);
\draw[line width=0.2pt,black!55] (0,0) -- (-3.307,-3.307);
\draw[line width=0.2pt,black!55] (0,0) -- (-2.338,-4.050);
\draw[line width=0.2pt,black!55] (0,0) -- (-1.210,-4.517);
\draw[line width=0.5pt] (0.000,-4.677) -- (1.210,-4.517) -- (2.338,-4.050) -- (3.307,-3.307) -- (4.050,-2.338) -- (4.517,-1.210) -- (4.677,0.000) -- (4.517,1.210) -- (4.050,2.338) -- (3.307,3.307) -- (2.338,4.050) -- (1.210,4.517) -- (0.000,4.677) -- (-1.210,4.517) -- (-2.338,4.050) -- (-3.307,3.307) -- (-4.050,2.338) -- (-4.517,1.210) -- (-4.677,0.000) -- (-4.517,-1.210) -- (-4.050,-2.338) -- (-3.307,-3.307) -- (-2.338,-4.050) -- (-1.210,-4.517) -- cycle;
\draw[line width=0.5pt] (1.210,4.517) -- (0.743,5.645) -- (0.000,4.677);
\draw[line width=0.5pt] (4.050,-2.338) -- (5.260,-2.179) -- (4.517,-1.210);
\draw[line width=0.4pt,->,>=stealth] (-0.605,4.597) -- (0.500,4.597);
\draw[line width=0.4pt] (0.500,4.597) -- (1.177,4.597);
\draw[line width=0.4pt,->,>=stealth] (-4.083,-2.259) -- (1.335,-2.259);
\draw[line width=0.4pt] (1.335,-2.259) -- (4.655,-2.259);
\fill[black!38] (5.820,4.517) rectangle (5.940,4.677);
\fill[black!38] (5.820,-2.338) rectangle (5.940,-2.179);
\draw[line width=0.4pt] (5.880,-4.677) -- (5.880,4.677);
\draw[line width=0.4pt] (5.810,-4.677) -- (5.950,-4.677);
\draw[line width=0.4pt] (5.810,-4.517) -- (5.950,-4.517);
\draw[line width=0.4pt] (5.810,-4.050) -- (5.950,-4.050);
\draw[line width=0.4pt] (5.810,-3.307) -- (5.950,-3.307);
\draw[line width=0.4pt] (5.810,-2.338) -- (5.950,-2.338);
\draw[line width=0.4pt] (5.810,-1.210) -- (5.950,-1.210);
\draw[line width=0.4pt] (5.810,0.000) -- (5.950,0.000);
\draw[line width=0.4pt] (5.810,1.210) -- (5.950,1.210);
\draw[line width=0.4pt] (5.810,2.338) -- (5.950,2.338);
\draw[line width=0.4pt] (5.810,3.307) -- (5.950,3.307);
\draw[line width=0.4pt] (5.810,4.050) -- (5.950,4.050);
\draw[line width=0.4pt] (5.810,4.517) -- (5.950,4.517);
\draw[line width=0.4pt] (5.810,4.677) -- (5.950,4.677);
\node[inner sep=0pt] at (6.332,-4.597) {\tiny$-5.5$};
\node[inner sep=0pt] at (6.332,-4.284) {\tiny$-4.5$};
\node[inner sep=0pt] at (6.332,-3.678) {\tiny$-3.5$};
\node[inner sep=0pt] at (6.332,-2.823) {\tiny$-2.5$};
\node[inner sep=0pt] at (6.332,-1.774) {\tiny$-1.5$};
\node[inner sep=0pt] at (6.332,-0.605) {\tiny$-0.5$};
\node[inner sep=0pt] at (6.222,0.605) {\tiny$0.5$};
\node[inner sep=0pt] at (6.222,1.774) {\tiny$1.5$};
\node[inner sep=0pt] at (6.222,2.823) {\tiny$2.5$};
\node[inner sep=0pt] at (6.222,3.678) {\tiny$3.5$};
\node[inner sep=0pt] at (6.222,4.284) {\tiny$4.5$};
\node[inner sep=0pt] at (6.222,4.597) {\tiny$5.5$};
\node[inner sep=0pt] at (1.271,5.203) {\tiny$13.5$};
\node[inner sep=0pt] at (0.103,5.367) {\tiny$-2.5$};
\node[inner sep=0pt] at (4.678,-2.429) {\tiny$6.5$};
\node[inner sep=0pt] at (5.136,-1.505) {\tiny$14.5$};
\node[inner sep=0pt] at (0.582,-4.417) {\tiny$-5.5$};
\node[inner sep=0pt] at (1.679,-4.054) {\tiny$-4.5$};
\node[inner sep=0pt] at (2.639,-3.439) {\tiny$-3.5$};
\node[inner sep=0pt] at (3.406,-2.614) {\tiny$-2.5$};
\node[inner sep=0pt] at (3.951,-1.637) {\tiny$-1.5$};
\node[inner sep=0pt] at (4.249,-0.559) {\tiny$-0.5$};
\node[inner sep=0pt] at (4.352,0.573) {\tiny$0.5$};
\node[inner sep=0pt] at (4.045,1.675) {\tiny$1.5$};
\node[inner sep=0pt] at (3.475,2.667) {\tiny$2.5$};
\node[inner sep=0pt] at (2.677,3.488) {\tiny$3.5$};
\node[inner sep=0pt] at (1.694,4.089) {\tiny$4.5$};
\node[inner sep=0pt] at (0.576,4.372) {\tiny$5.5$};
\node[inner sep=0pt] at (-0.576,4.372) {\tiny$6.5$};
\node[inner sep=0pt] at (-1.694,4.089) {\tiny$7.5$};
\node[inner sep=0pt] at (-2.677,3.488) {\tiny$8.5$};
\node[inner sep=0pt] at (-3.475,2.667) {\tiny$9.5$};
\node[inner sep=0pt] at (-3.985,1.651) {\tiny$10.5$};
\node[inner sep=0pt] at (-4.288,0.565) {\tiny$11.5$};
\node[inner sep=0pt] at (-4.288,-0.565) {\tiny$12.5$};
\node[inner sep=0pt] at (-3.985,-1.651) {\tiny$13.5$};
\node[inner sep=0pt] at (-3.431,-2.633) {\tiny$14.5$};
\node[inner sep=0pt] at (-2.651,-3.454) {\tiny$15.5$};
\node[inner sep=0pt] at (-1.683,-4.064) {\tiny$16.5$};
\node[inner sep=0pt] at (-0.582,-4.418) {\tiny$17.5$};
\fill (0,0) circle[radius=0.8pt];
\node[below right=0.6pt,inner sep=0.4pt,fill=white] at (0,0) {\tiny$O$};
\end{tikzpicture}
\caption{The star of the unfolding of $\tri18{15}{24}$ ($p=1$, $\mu=2$), with the common apex $O$ of its corners, in the frame of the flow of the direction of $AC$, which runs to the right. The base of index $y$ is marked $y$ inside the star, $-6<y<18$; the right bases are $-5.5,\dots,5.5$. Of the equilateral triangles only the two on the bases $y_0=5.5$ and $y_1=-1.5$ are drawn; each of their other two sides is marked with the index of the base to which it is glued, which is $y+8$ for the side through the lower end of the base $y$ (side~1) and $y+16$ for the other (side~2), modulo $24$. The shaded pieces form the cylinder $\mathcal Z$ of \cref{prop:sixty-p1}, and the lines with arrows are its leaf with $\eta=\Psi/2$. On the right, on the same vertical scale, are the windows \eqref{eq:sx-window} of the right bases, marked by their indices; the heights at which the leaves of $\mathcal Z$ leave the star, the top window and the bottom part of length $\Psi$ of the window of $y_1$, are shaded.}\label{fig:sixty-star}
\end{figure}

\begin{lemma}\label{lem:sixty-star}
The unfolding $(X,\omega)$ is obtained from the following pieces, glued by translations.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For each $J\in\Z/N$ a \emph{corner} $Q_J$: an isosceles triangle with apex angle $2\alpha$, legs of length $\sqrt3/2$ and base of length $\sqrt3\,s$ at distance $\tfrac{\sqrt3}{2}\cos\alpha$ from the apex, whose base has outward normal of direction $2\pi J/N$. The leg of $Q_J$ on the side of the direction $2\pi J/N+\alpha$ is glued to a leg of $Q_{J+p}$, and the other leg to a leg of $Q_{J-p}$.
\item For each $J\in\Z/N$ taken modulo $N/3$, an equilateral triangle $E_J$ of side $\sqrt3\,s$, glued along its three sides to the bases of $Q_J$, $Q_{J+4\mu}$, $Q_{J+8\mu}$.
\end{enumerate}
The apices of the corners are the $g$ points over $A$; the corners with apex at one of them are the $Q_J$ with $J$ in one class modulo $g$, and its cone angle is $2\pi p/g$. The center of $E_J$ is a regular point over $B$, at distance $\ell=\tfrac{\sqrt3}{2}\cos\alpha+\tfrac{s}{2}$ from the apex of each of the three corners glued to $E_J$, and its vertices are the points over $C$. The rotation of the star that takes $Q_J$ to $Q_{J+1}$ is the deck transformation $T$.
\end{lemma}

\begin{proof}
The unfolding is the union of the $2N$ images of $\Delta$ under the group generated by the reflections in its sides, glued along their sides \cite[\S2.1]{P23}. Glue each image to its mirror image across its side $AB$: the union is a kite $ACBC'$ with angle $2\alpha$ at $A$, angle $2\pi/3$ at $B$ and sides $\lvert AC\rvert=\lvert AC'\rvert=\sqrt3/2$, $\lvert BC\rvert=\lvert BC'\rvert=s$. The segment $CC'$ cuts the kite into the isosceles triangle $ACC'$ (apex angle $2\alpha$, base $2\cdot\tfrac{\sqrt3}{2}\sin\alpha=\sqrt3 s$ at distance $\tfrac{\sqrt3}{2}\cos\alpha$ from $A$), which is a corner, and the triangle $CBC'$, isosceles with apex angle $2\pi/3$ at $B$ and legs $s$.

The $2N$ images are the images of $\Delta$ under the $2N$ elements of the dihedral group generated by the reflections; this group contains the $N$ rotations by the multiples of $2\pi/N$ \cite[\S2.1]{P23}, and each kite contains exactly one image $\Theta\Delta$ with $\Theta$ a rotation (the other image is $\Theta\Delta$ reflected in $\Theta(AB)$). Index the kite of $\Theta\Delta$ by $J\in\Z/N$ when $\Theta$ is the rotation by $2\pi J/N$; then the vector from $A$ to $B$ in the kite has direction $2\pi J/N$, and it is the outward normal of $CC'$. Two kites that share a copy of $AC$ are mirror images across it, so their directions of $AB$ differ by $\pm2\alpha=\pm2\pi p/N$: this is the gluing of the legs.

The angle at $B$ is $\pi/3=\pi(N/3)/N$ and $\gcd(N/3,N)=N/3$, so each point over $B$ has cone angle $2\pi$ and is surrounded by six images of $\Delta$, that is by three kites, whose directions of $AB$ differ by $2\pi/3=2\pi\cdot4\mu/N$. Their three triangles $CBC'$ form an equilateral triangle of side $\sqrt3s$ with center the point over $B$ and circumradius $s$; this is $E_J$. The center of $E_J$ is at distance $\lvert AB\rvert=\ell$ from the apex of each of its three corners, and the identity $\ell=\tfrac{\sqrt3}{2}\cos\alpha+\tfrac s2$ is the addition formula.

Around a point over $A$ the corners follow each other through the leg gluings, so the corners with a common apex are the $Q_{J+kp}$, $k\in\Z$, that is the $Q_{J'}$ with $J'\equiv J\pmod g$; there are $N/g$ of them, each with angle $2\alpha$, so the cone angle is $2\pi p/g$. Finally the rotation $T'$ of the star taking $Q_J$ to $Q_{J+1}$ respects all the gluings and turns every direction by $2\pi/N$, so ${T'}^*\omega=\zeta\omega$; by \cite[Theorem~6.2]{P23} the automorphisms with ${T'}^*\omega\in\C\omega$ are the powers of $T$, and $T^k$ multiplies $\omega$ by $\zeta^k$, so $T'=T$.
\end{proof}

\emph{The two side directions.} The direction of $AB$ is the set of directions $2\pi J/N$ (modulo $\pi$), and we let the flow run in the direction $0$. As $p$ is odd, the directions of the copies of $AC$, which make the angle $\pm\alpha$ with those of $AB$, are the odd multiples of $\pi/N$; for the direction of $AC$ we let the flow run in the direction $-\vartheta$. In both cases we use the frame in which the flow is horizontal and runs to the right, and we index the bases by the angle between their outward normal and the flow: the base of $Q_J$ has index $y=J$ for $AB$ and $y=J+\frac12$ for $AC$, so that its outward normal has angle $2y\vartheta$ in that frame. A base is \emph{right} if $\cos2y\vartheta>0$, that is $\lvert y\rvert<3\mu$ for the representative $y$ of its index in $(-6\mu,6\mu]$. A leaf leaves the star through right bases and enters it through the other bases.

For a leaf leaving the star through the right base $y$ we write $c$ for its height above the apex of that corner, measured in the frame of the flow. The ends of the base $y$ are at heights $\tfrac{\sqrt3}{2}\sin((2y\mp p)\vartheta)$, so
\begin{equation}\label{eq:sx-window}
\tfrac{\sqrt3}{2}\sin\bigl((2y-p)\vartheta\bigr)<c<\tfrac{\sqrt3}{2}\sin\bigl((2y+p)\vartheta\bigr);
\end{equation}
this open interval is the \emph{window} of the base $y$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sixty-return}
Let a leaf of the direction of $AB$ or $AC$ leave the star through the right base $y$ at height $c$, and let it meet no point over $A$ or $C$ before it leaves the star again.
\begin{enumerate}[leftmargin=*]
\item[\textup{(a)}] It crosses the equilateral triangle glued to the base $y$ and enters the star through the base $x=y+4\mu$ (\emph{side~1}) if $c<(\ell+s)\sin2y\vartheta$, and through the base $x=y+8\mu$ (\emph{side~2}) if $c>(\ell+s)\sin2y\vartheta$. Its height above the apex of the corner of the base $x$ is then
\[
c'=c-\ell\sin2y\vartheta+\ell\sin2x\vartheta=c-\sqrt3\,\ell\sin(2w\vartheta),\qquad w=\begin{cases}y-\mu&\text{(side 1)},\\ y+\mu&\text{(side 2)},\end{cases}
\]
and $\lvert w\rvert<2\mu$. This $w$ is the \emph{passage} of the crossing.
\item[\textup{(b)}] It then leaves the star through the right base $y'$ with $y'\equiv x\pmod p$ if $c'>0$ and $y'\equiv x-N\pmod p$ if $c'<0$, where $x$ is read as the number $y+4\mu$ or $y+8\mu$ in $(3\mu,9\mu)$; $y'$ is the unique such index with $c'$ in its window, and its height is still $c'$.
\end{enumerate}
A closed leaf with passages $w_1,\dots,w_n$ (one for each crossing of a triangle, in order) has length $\sqrt3\,\ell\sum_i\cos(2w_i\vartheta)$, and $\sum_i\sin(2w_i\vartheta)=0$.
\end{lemma}

\begin{proof}
(a) In the frame of the corner of the base $y$, with its apex at the origin, the center of the triangle $E$ glued to the base is at $\ell e^{2iy\vartheta}$, and the vertex of $E$ opposite the base at $(\ell+s)e^{2iy\vartheta}$. The sides of $E$ other than the base $y$ are glued to the corners whose bases have outward normals $2y\vartheta+2\pi/3$ and $2y\vartheta+4\pi/3$, that is to the bases $y+4\mu$ and $y+8\mu$, as $2\cdot4\mu\vartheta=2\pi/3$. Let $P$ and $P'$ be the lower and upper ends of the base $y$. The leaf enters $E$ between $P$ and $P'$; if it passes below the opposite vertex $V$ it leaves $E$ through the side $PV$, and otherwise through $P'V$. The side $PV$ has outward normal (for $E$) of angle $2y\vartheta-\pi/3$, so the corner glued to it has outward normal $2y\vartheta+2\pi/3$: it is the base $y+4\mu$. This proves the rule. The gluings are translations, so the leaf keeps its height in the plane; the center of $E$ is at height $\ell\sin2y\vartheta$ above the first apex and $\ell\sin2x\vartheta$ above the second, which gives $c'$. For side~1, $\sin2x\vartheta-\sin2y\vartheta=\sin(2y\vartheta+\tfrac{2\pi}3)-\sin2y\vartheta=-\sqrt3\sin(2y\vartheta-\tfrac\pi6)$, and for side~2, $\sin(2y\vartheta-\tfrac{2\pi}3)-\sin2y\vartheta=-\sqrt3\sin(2y\vartheta+\tfrac\pi6)$; as $2\mu\vartheta=\pi/6$ this is $-\sqrt3\sin2w\vartheta$ in both cases. A leaf running to the right enters the corner $x$ through its base only if that base faces left, $\cos2x\vartheta<0$: for side~1 this means $2y\vartheta\in(-\pi/6,5\pi/6)$, which with $\lvert y\rvert<3\mu$ gives $-\mu<y<3\mu$ and $\lvert w\rvert<2\mu$; for side~2 it means $2y\vartheta\in(-5\pi/6,\pi/6)$, so $-3\mu<y<\mu$ and again $\lvert w\rvert<2\mu$.

(b) Develop the corners around the apex of $Q_x$ in the plane, starting from $Q_x$. The leaf runs to the right at the height $c'$, which is not $0$ as it meets no point over $A$. If $c'>0$, the direction of its point seen from the apex decreases from about $\pi$ towards $0$, so the leaf meets the corners in the order $Q_x,Q_{x-p},Q_{x-2p},\dots$, whose bases have normals $2x\vartheta,2x\vartheta-2\alpha,\dots$ (as real numbers, starting in $(\pi/2,3\pi/2)$). The leaf passes from each corner to the next across their common leg, until it leaves a corner through its base; it does so after finitely many corners, because the developed corners lie in the disc of radius $\sqrt3/2$ around the apex while the leaf moves to the right at unit speed. Each corner is convex, and a leaf running to the right leaves a convex region through a part of the boundary whose outward normal has positive horizontal component; so the base $y'=x-kp$ through which it leaves is a right base. Its normal $2y'\vartheta$ lies within $\alpha<\pi/3$ of a direction in $(0,\pi)$ and has positive cosine, so $2y'\vartheta\in(-\pi/2,\pi/2)$ as a real number. If $c'<0$ the direction increases from about $\pi$ towards $2\pi$, the corners met are $Q_{x+kp}$, and the exit base has normal $2(x+kp)\vartheta\in(3\pi/2,5\pi/2)$, that is index $y'=x+kp-N$. The point of exit is on the base $y'$ at height $c'$, so $c'$ lies in its window. The window of a right base $y'$ is an interval of length $\sqrt3\cos(2y'\vartheta)\sin\alpha>0$, and the windows of $y'$ and $y'+p$ have a common end, the second lying above the first; so the windows of the right bases in one class modulo $p$ are disjoint, and $y'$ is determined by $c'$.

For the length, let $\xi$ be the horizontal coordinate of the point of the leaf relative to the apex of its current corner. It grows at unit speed along the leaf, is continuous in the star (all corners around one apex are developed with the apex fixed), and at the crossing of a triangle from the base $y$ to the base $x$ it changes by $\ell\cos2x\vartheta-\ell\cos2y\vartheta$, the difference of the horizontal coordinates of the center in the two frames. Around a closed leaf the total change of $\xi$ is $0$, so the length is $\ell\sum_i(\cos2y_i\vartheta-\cos2x_i\vartheta)$. For side~1, $\cos2y\vartheta-\cos(2y\vartheta+\tfrac{2\pi}3)=\sqrt3\cos(2y\vartheta-\tfrac\pi6)$, and for side~2, $\cos2y\vartheta-\cos(2y\vartheta-\tfrac{2\pi}3)=\sqrt3\cos(2y\vartheta+\tfrac\pi6)$; both are $\sqrt3\cos2w\vartheta$. The same argument for the vertical coordinate gives $\sum_i(c'_i-c_i)=0$, that is $\sum_i\sin2w_i\vartheta=0$.
\end{proof}

Along a fixed sequence of crossings every condition in \cref{lem:sixty-return} is an inequality between the first height $c_0$ and a number that does not depend on $c_0$, as the heights change by translations. Hence a closed leaf that meets no point over $A$ or $C$ lies in a cylinder, the leaves of the cylinder are the leaves with the same sequence of crossings, and its height is the length of the open interval of their first heights $c_0$. The \emph{exponents} of a crossing with passage $w$ are
\[
e=w\ \ (\text{direction }AB),\qquad e=w-\tfrac12\ \ (\text{direction }AC);
\]
in both cases $e$ is an integer in the \emph{window of exponents} $\mathcal X=\{-2\mu,-2\mu+1,\dots,2\mu-1\}$, as $\lvert w\rvert<2\mu$ and $w$ is an integer for $AB$ and a half-integer for $AC$. For a cylinder $Y'$ of one of the two directions with exponents $e_1,\dots,e_n$ we put
\[
\Sigma_{Y'}=\sum_{i=1}^n\zeta^{e_i}\in\Q(\zeta).
\]
By \cref{lem:sixty-return}, $\sum_i\zeta^{w_i}$ is real and is the circumference of $Y'$ divided by $\sqrt3\ell$; and $\Sigma_{Y'}=\sum_i\zeta^{w_i}$ for $AB$, $\Sigma_{Y'}=\zeta^{-1/2}\sum_i\zeta^{w_i}$ for $AC$. So for two cylinders $Y$, $Y'$ of one direction, $\Sigma_{Y'}/\Sigma_Y$ is the ratio of their circumferences, a positive real number.

\subsection{What one cylinder forces}\label{ssec:sixty-test}

The cylinders of one direction $\theta$ and the classes $I_{Y'}$ are those of \cref{ssec:cylinders}. For cylinders $Y$, $Y'$ of the direction of $AB$ or of $AC$ we put $t_{Y'}=\Sigma_{Y'}/\Sigma_Y=c_{Y'}/c_Y$.

\begin{lemma}\label{lem:sixty-forces}
Let $Y$ be a cylinder of the direction of $AB$ or $AC$ and $\mathcal E$ its $\mathcal M$-parallel class. If $H_{12}\subset S$ and some unit is not in $S$, then $t_{Y'}\in\Q(\sqrt3)$ for every $Y'\in \mathcal E$, and $\sum_{Y'\in\mathcal E}h_{Y'}\,\bar t_{Y'}=0$, where $\bar t$ is the conjugate of $t$ in $\Q(\sqrt3)$. In particular some $Y'\in \mathcal E$ has $\bar t_{Y'}<0$.
\end{lemma}

\begin{proof}
By \cref{lem:structure}, $S\cap G$ is a subgroup of $G$; it contains $H_{12}$, which has index $2$ in $G$ as $G/H_{12}\cong(\Z/12)^\times/\{\pm1\}$, and it is not $G$; so $S\cap G=H_{12}$. The automorphisms $\sigma_v$, $v\in H_{12}$, are those that fix $\zeta^\mu+\zeta^{-\mu}=2\cos(\pi/6)=\sqrt3$, so their fixed field is $\Q(\sqrt3)$, and $t_{Y'}\in\Q(\sqrt3)$ by \cref{lem:cyl}\labelcref{it:cyl-f1} with $A_0=S$. Let $v\equiv5\pmod{12}$ be a unit; then $v\notin S$ and $\sigma_v(\sqrt3)=2\cos(5\pi/6)=-\sqrt3$, so \cref{lem:cyl}\labelcref{it:cyl-f2} gives $\sum_{Y'\in\mathcal E}h_{Y'}\bar t_{Y'}=0$. As $t_Y=1$ and all $h_{Y'}>0$, some $\bar t_{Y'}$ is negative.
\end{proof}

\needspace{6\baselineskip}
\begin{definition}\label{def:sixty-pass}
Let $Y$ be a cylinder of the direction of $AB$ or $AC$, with exponents $e_1,\dots,e_n\in\mathcal X$. We say that $Y$ \emph{passes} if there are no function $m\colon\mathcal X\to\Z_{\ge0}$ and rational numbers $a,b$ with $b>0$, $\lvert a\rvert<b\sqrt3$ and
\[
\sum_{x\in\mathcal X}m(x)\,\zeta^x=(a+b\sqrt3)\,\Sigma_Y .
\]
\end{definition}

Whether $Y$ passes depends only on its list of exponents.

\begin{proposition}\label{prop:sixty-one}
Suppose that $H_{12}\subset S$ and that some cylinder of the direction of $AB$ or of $AC$ passes. Then every unit lies in $S$.
\end{proposition}

\begin{proof}
If not, \cref{lem:sixty-forces} gives a cylinder $Y'$ of the same direction with $t_{Y'}=a+b\sqrt3$, $a,b\in\Q$, $t_{Y'}>0>\bar t_{Y'}=a-b\sqrt3$; so $b>0$ and $\lvert a\rvert<b\sqrt3$. The function $m(x)=\#\{i:\ e_i(Y')=x\}$ on $\mathcal X$ has $\sum_xm(x)\zeta^x=\Sigma_{Y'}=t_{Y'}\Sigma_Y$, so $Y$ does not pass.
\end{proof}

Two ways to show that a cylinder passes are used below.

\begin{proposition}\label{prop:sixty-cert}
Let $Y$ have exponents $e_1,\dots,e_n$. Suppose there is a $\Q$-linear map $\phi\colon\Q(\zeta)\to\R$ such that $f(x)=\phi(\zeta^x)\ge0$ for every $x\in\mathcal X$ and, with
\[
\alpha_\phi=\sum_{j=1}^nf(e_j),\qquad \beta_\phi=\sum_{j=1}^n\bigl(f(e_j+\mu)+f(e_j-\mu)\bigr),
\]
$\beta_\phi<-\sqrt3\,\alpha_\phi$. Then $Y$ passes.
\end{proposition}

\begin{proof}
Since $\zeta^\mu+\zeta^{-\mu}=\sqrt3$, $\phi(\Sigma_Y)=\alpha_\phi\ge0$ and $\phi(\sqrt3\,\Sigma_Y)=\beta_\phi$. If $m$, $a$, $b$ are as in \cref{def:sixty-pass}, then, $\phi$ being $\Q$-linear and $m$, $a$, $b$ rational,
\[
0\le\sum_xm(x)f(x)=\phi\bigl((a+b\sqrt3)\Sigma_Y\bigr)=a\,\alpha_\phi+b\,\beta_\phi<a\,\alpha_\phi-b\sqrt3\,\alpha_\phi=(a-b\sqrt3)\,\alpha_\phi\le0,
\]
using $b>0$ for the strict inequality and $a<b\sqrt3$, $\alpha_\phi\ge0$ for the last one. This is a contradiction.
\end{proof}

When $N=12\cdot2^a3^b$, the $N$-th cyclotomic polynomial is $X^{4\mu}-X^{2\mu}+1$, of degree $4\mu$, so the numbers $\zeta^x$, $x\in\mathcal X$, are a $\Q$-basis of $\Q(\zeta)$, and
\begin{equation}\label{eq:sx-reduce}
\zeta^{r+2\mu}=\zeta^r-\zeta^{r-2\mu},\qquad \zeta^{r-3\mu}=\zeta^{r-\mu}-\zeta^{r+\mu}.
\end{equation}
For $0\le r<\mu$ the window $\mathcal X$ is the disjoint union of the blocks $\{r-2\mu,r-\mu,r,r+\mu\}$.

\begin{proposition}\label{prop:sixty-block}
Let $N=12\cdot2^a3^b$, and for $0\le r<\mu$ and $k\in\{-2,-1,0,1\}$ let $n_k=n_k(r)$ be the number of $j$ with $e_j=r+k\mu$. If for some $r$
\[
n_1-n_{-1}>\sqrt3\,n_{-2}\qquad\text{or}\qquad n_{-2}-n_0>\sqrt3\,n_1,
\]
then $Y$ passes.
\end{proposition}

\begin{proof}
By $\sqrt3\,\zeta^x=\zeta^{x+\mu}+\zeta^{x-\mu}$ and \eqref{eq:sx-reduce}, the coordinates of $(a+b\sqrt3)\Sigma_Y$ at $r-2\mu,r-\mu,r,r+\mu$ are
\[
a\,n_{-2}-b(n_1-n_{-1}),\quad a\,n_{-1}+b(n_0+2n_{-2}),\quad a\,n_0+b(2n_1+n_{-1}),\quad a\,n_1+b(n_0-n_{-2}).
\]
Indeed $\sqrt3\zeta^{r-2\mu}=\zeta^{r-\mu}+\zeta^{r-3\mu}=2\zeta^{r-\mu}-\zeta^{r+\mu}$, $\sqrt3\zeta^{r-\mu}=\zeta^r+\zeta^{r-2\mu}$, $\sqrt3\zeta^r=\zeta^{r+\mu}+\zeta^{r-\mu}$ and $\sqrt3\zeta^{r+\mu}=\zeta^{r+2\mu}+\zeta^r=2\zeta^r-\zeta^{r-2\mu}$. If $n_1-n_{-1}>\sqrt3n_{-2}$, $b>0$ and $a<b\sqrt3$, the first coordinate is less than $(a-b\sqrt3)n_{-2}\le0$; if $n_{-2}-n_0>\sqrt3n_1$, the last one is less than $(a-b\sqrt3)n_1\le0$. Since the $\zeta^x$, $x\in\mathcal X$, are a basis, no $m\ge0$ has $\sum m(x)\zeta^x=(a+b\sqrt3)\Sigma_Y$.
\end{proof}

We say that $Y$ \emph{passes the block test} when the hypothesis of \cref{prop:sixty-block} holds.

When a prime $q\ge5$ divides $N$, the numbers $\zeta^x$, $x\in\mathcal X$, are not linearly independent over $\Q$, and \cref{prop:sixty-block} is not available. One test serves every $N$. Let $\mathfrak d$ be the product of the primes $q\ge5$ that divide $N$ ($\mathfrak d=1$ is allowed) and $\mathfrak s=N/(6\mathfrak d)$. As $\mathfrak d$ is prime to $6$, $\mathfrak d\mid\mu$; so $2\mu=\mathfrak d\mathfrak s$, $\mathfrak s$ is even, and $p$ is prime to $\mathfrak d$ and to $\mathfrak s$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:sixty-test}
Let $Y$ be a cylinder of the direction of $AC$ with exponents $x_1,\dots,x_n$, and let $E$ be an integer with $\mu\le E\le2\mu-1$. Let $n_1,n_0,n_{-1},n_{-2}$ be the numbers of $j$ with $x_j=E$, $E-\mu$, $E-2\mu$, $E-3\mu$ respectively, and let $\mathcal R$ be the set of the residues modulo $\mathfrak d$ of the integers $r_j=2(x_j-E)/\mathfrak s$, over the $j$ with $\mathfrak s\mid2(x_j-E)$ and $\mathfrak d\nmid r_j$. If
\[
n_1-n_{-1}>\sqrt3\,n_{-2}\qquad\text{and}\qquad \sum_{r\in \mathcal R}\ \prod_{q\mid\mathfrak d,\ q\nmid r}\frac2{q-1}<1,
\]
then $Y$ passes. The same holds with the list $(-1-x_j)_j$ in place of $(x_j)_j$.
\end{proposition}

We then say that the list \emph{passes the test at $E$}. The proof, in \S S5 of the supplement, applies \cref{prop:sixty-cert} with an explicit function supported on the residue class of $E+\mu$ modulo $\mathfrak s$, multiplied at each prime $q\mid\mathfrak d$ by a measure on $\Z/q$ supported on three points; when the sum in the hypothesis is less than $1$, a count shows that these measures can be chosen so that the exponents not counted by the $n_k$ contribute nothing. For a cylinder of the direction of $AB$, whose exponents lie in $\mathcal X\setminus\{-2\mu\}$, the supplement proves the same with $(-x_j)_j$ in place of $(-1-x_j)_j$, for the reading of \cref{def:sixty-pass} with $\mathcal X\setminus\{-2\mu\}$ in place of $\mathcal X$; \cref{prop:sixty-one} holds with that reading, by its proof.

If $\mathfrak d=1$, then $\mathcal R=\emptyset$, and for the direction of $AC$ the test is the block test: with $r=E-\mu$ the numbers $n_k$ are the $n_k(r)$ of \cref{prop:sixty-block}, and $x\mapsto-1-x$ maps the block $\{r-2\mu,r-\mu,r,r+\mu\}$ onto the block of $\mu-1-r$, in the reverse order, so that the test for $(-1-x_j)_j$ at $2\mu-1-r$ is the inequality $n_{-2}-n_0>\sqrt3\,n_1$ at $r$. If $x_j-E\equiv J_jp\pmod{2\mu}$ with an integer $J_j$, then, as $\mathfrak s\mid4\mu$ and $p$ is prime to $\mathfrak s$ and $\mathfrak d$, $\mathfrak s\mid2(x_j-E)$ if and only if $\mathfrak s\mid2J_j$, and then $r_j\equiv(2J_j/\mathfrak s)\,p\pmod{\mathfrak d}$, so that a prime $q\mid\mathfrak d$ divides $r_j$ if and only if it divides $2J_j/\mathfrak s$.

\subsection{The units congruent to \texorpdfstring{$\pm1$}{plus or minus 1} modulo 12}\label{ssec:sixty-H}

In this subsection $S'\subset F$ is a closed set containing $1$ (\cref{ssec:idea}) and $H=S'\cap G$, a subgroup of $G$ containing $-1$ (\cref{lem:structure}). Every element of $F$ is prime to $6$ (proof of \cref{prop:Splus}).

Relabel the vertices if needed so that the numerator at the first vertex is a unit: put $\tilde p=p$ if $3\nmid p$ and $\tilde p=8\mu-p$ if $3\mid p$. Then $\Delta=\tri{\tilde p}{4\mu}{8\mu-\tilde p}{N}$ up to the order of the numerators, $0<\tilde p<8\mu$, and $\tilde p$ is a unit: it is odd, prime to $3$ (if $3\mid p$ then $3\nmid4\mu$, so $3\nmid8\mu-p$), and $\gcd(\tilde p,4\mu)=\gcd(p,4\mu)=1$. The set $S$ does not depend on the labeling, so we may work with $\tilde p$. Let
\[
\Omega=\max\bigl(\tilde p,\,2\mu-\tilde p\bigr)\ \text{ if }\tilde p<4\mu,\qquad \Omega=\max\bigl(8\mu-\tilde p,\,\tilde p-6\mu\bigr)\ \text{ if }\tilde p>4\mu .
\]
Then $\Omega>\mu$: $\Omega\ge\mu$, with equality only if $\tilde p\in\{\mu,7\mu\}$, which is excluded as $\gcd(\tilde p,4\mu)=1$ and $\mu>1$ for $N>12$.

\begin{lemma}\label{lem:sixty-hol3}
Let $P$ be an integer with $P\equiv\tilde p\pmod3$ and $a=P\tilde p^{-1}\bmod N$. Then $a$ is holomorphic if and only if $0<[P]<8\mu$.
\end{lemma}

\begin{proof}
This is \cref{lem:window}\labelcref{it:win-coord} with $p_i=\tilde p$, $p_k=N/3$ and $y=P$, as $2N/3=8\mu$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sixty-inst}
Let $s\equiv0\pmod6$ with $0<\lvert s\rvert<\Omega$ and $\gcd(\tilde p+s,N)=1$. Then $e_s=(\tilde p-s)/(\tilde p+s)\bmod N$ lies in $S'$. If $\tilde p-s$ is a unit, then $e_s\in H$ and $e_s\equiv1\pmod{12}$. If $d=\gcd(\tilde p-s,N)>1$, then $d$ is prime to $6$ and $K_{N/d}\subset H$; in particular $K_{N/q}\subset H$ for every prime $q\mid d$.
\end{lemma}

\begin{proof}
Choose $(c,r)$ among $(\tilde p,\tilde p)$ if $\tilde p<4\mu$; $(\tilde p+6\mu,\,2\mu-\tilde p)$ if $\tilde p<2\mu$; $(\tilde p,\,8\mu-\tilde p)$ if $\tilde p>4\mu$; $(\tilde p-6\mu,\,\tilde p-6\mu)$ if $\tilde p>6\mu$, so that $r=\Omega$. In each case $c\equiv\tilde p\pmod{N/2}$ and the interval $(c-r,c+r)$ is $(0,2\tilde p)$, $(4\mu+2\tilde p,8\mu)$, $(2\tilde p-8\mu,8\mu)$ or $(0,2\tilde p-12\mu)$, contained in $(0,8\mu)$. Put $P=c+s$ and $P'=c-s$; both lie in $(0,8\mu)$ and are $\equiv\tilde p\pmod 6$, as $6\mid N/2$. They are odd and congruent modulo $N/2$ to $\tilde p+s$ and $\tilde p-s$, and every odd prime power dividing $N$ divides $N/2$; so $\gcd(P,N)=1$ and $\gcd(P',N)=\gcd(\tilde p-s,N)$. By \cref{lem:sixty-hol3}, $x=P/\tilde p$ is a holomorphic unit and $b=P'/\tilde p$ is holomorphic; and $x+b=2c/\tilde p\equiv2\pmod N$, so $b=1-x-(-1)$. Rule~\labelcref{it:rule} with the unit $u=x$ (note $x=x\cdot1\in xS'$) and $a'=-1\in S'$ gives $b\in xS'$, that is $P'/P\in S'$. Finally $P'/P\equiv(\tilde p-s)/(\tilde p+s)$, because $(c-s)(\tilde p+s)-(\tilde p-s)(c+s)=2s(c-\tilde p)\equiv0\pmod N$. If $\tilde p-s$ is a unit, $e_s$ is a unit, and $e_s\equiv1$ modulo $3$ and modulo $4$, as $\tilde p-s\equiv\tilde p+s$ modulo $3$ and modulo $4$. If $d>1$, $d$ is prime to $6$ as $\tilde p-s$ is; for $u\in K_{N/d}$, $(u-1)e_s\equiv0\pmod N$, so $e_s\in S'\cap uS'$, hence $uS'=S'$ by \labelcref{it:unit} and $u=u\cdot1\in H$.
\end{proof}

\begin{proposition}\label{prop:sixty-H}
Each of the following implies $H_{12}\subset H$; in each case, therefore, $H_{12}\subset S$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:sxH-a} Setting \ref{it:sx-a}, $N\ge72$.
\item\label{it:sxH-b} Setting \ref{it:sx-b}, $p\ge9$.
\item\label{it:sxH-c} Setting \ref{it:sx-c} or \ref{it:sx-d}, $N\ge60$.
\end{enumerate}
\end{proposition}

The last assertion follows from the first as $S$ is closed and contains $1$ (\cref{ssec:notation}). Parts \ref{it:sxH-a} and \ref{it:sxH-b} are proved now, and part \ref{it:sxH-c} after \cref{lem:sixty-hit}.

\begin{proof}[Proof of \ref{it:sxH-a} and \ref{it:sxH-b}]
\ref{it:sxH-a} Here $\tilde p=p$ and $N=2^{a+2}3^{b+1}$. Take $s=6$: $\Omega>\mu\ge6$ as $N\ge72$, and $p\pm6$ are odd and prime to $3$, so units. By \cref{lem:sixty-inst}, $v=(p-6)/(p+6)$ lies in $H$, and $v\equiv1\pmod{12}$. Moreover $v=1-12/(p+6)$, so $v\equiv5\pmod8$ and $v\not\equiv1\pmod9$. The units $\equiv1\pmod{12}$ form, by the Chinese remainder theorem, the product of the units $\equiv1\pmod4$ modulo $2^{a+2}$, a cyclic group of order $2^a$ generated by any element $\equiv5\pmod8$, and the units $\equiv1\pmod3$ modulo $3^{b+1}$, a cyclic group of order $3^b$ generated by any element $\not\equiv1\pmod9$. So $v$ generates them, and with $-1\in H$ we get $H_{12}\subset H$.

\ref{it:sxH-b} Here $N=12\cdot2^a$, $p=3p'$ with $p'\ge3$ odd, and $p<4\mu$, so $4\mu\ge16$. Let $x$ be the unit with $x\equiv1\pmod3$ and $x\equiv(p'+2)/p'\pmod{4\mu}$ ($p'$ is odd and $4\mu$ a power of $2$). Then $[x\cdot4\mu]=4\mu$, and $xp'\equiv p'+2\pmod{4\mu}$ gives $[xp]=3(p'+2)=p+6<8\mu$, so $[x(8\mu-p)]=8\mu-p-6$; the sum is $N$, and $x$ is holomorphic. Likewise $2-x\equiv1\pmod3$ and $(2-x)p'\equiv p'-2\pmod{4\mu}$, which is odd, so $2-x$ is a unit, and its residues are $p-6\in(0,8\mu)$, $4\mu$ and $8\mu-p+6$, with sum $N$: $2-x$ is holomorphic. Rule~\labelcref{it:rule} with $u=x$ and $a'=-1$ gives $2-x\in xS'$, so $v=(2-x)/x\in H$. Now $v\equiv1\pmod3$ and $v\equiv(p'-2)/(p'+2)=1-4/(p'+2)\pmod{4\mu}$, and $4/(p'+2)\equiv4\pmod8$, so $v\equiv5\pmod8$. The units $\equiv1\pmod{12}$ modulo $N$ form a cyclic group of order $2^a$ generated by any element $\equiv5\pmod 8$ that is $\equiv1\pmod3$; so they lie in $H$, and with $-1$, $H_{12}\subset H$.
\end{proof}

For part \ref{it:sxH-c} let some prime $q\ge5$ divide $N$; then $\tilde p$ is a unit in both settings \ref{it:sx-c} and \ref{it:sx-d}. The first step finds a non-unit in $S'$, the second spreads it.

\begin{lemma}\label{lem:sixty-kernel}
Let $q\ge5$ be a prime dividing $N$ with $K_{N/q}\subset H$. Then $H_{12}\subset H$.
\end{lemma}

\begin{proof}
Put $M=N/q$, so $12\mid M$ and $8\mu=2qM/3>3M$.

(1) Let $z,w\in[1,8\mu)$ be prime to $N$, with $z\equiv w\equiv\tilde p\pmod3$, $z+w\equiv2\tilde p\pmod M$, and $\tilde p-z-w$ prime to $N$. By \cref{lem:sixty-hol3}, $x=z/\tilde p$ and $b=w/\tilde p$ are holomorphic units, and $a'=1-x-b=(\tilde p-z-w)/\tilde p$ is a unit $\equiv-1\pmod M$, so $a'\in-K_{M}\subset H\subset S'$. Rule~\labelcref{it:rule} with $u=x$ gives $b\in xS'$, so $w/z\in H$.

(2) Let $\bar z,\bar w$ be units modulo $M$ with $\bar z\equiv\tilde p\pmod3$ and $\bar z+\bar w\equiv2\tilde p\pmod M$. Let $z_0,w_0\in[1,M)$ represent them. The lifts $z_0+iM$, $w_0+jM$ ($i,j\in\{0,1,2\}$) lie in $[1,3M)\subset[1,8\mu)$, are odd and $\equiv\tilde p\pmod 3$, and $\tilde p-z-w\equiv-\tilde p\pmod M$ is a unit modulo $M$. If $q\mid M$, every lift and every $\tilde p-z-w$ is prime to $N$. If $q\nmid M$, the three lifts of $\bar z$ are distinct modulo $q$; choose one with $q\nmid z$; the three lifts of $\bar w$ are distinct modulo $q$, at most one has $q\mid w$ and at most one has $q\mid\tilde p-z-w$, so a third one satisfies (1). Hence $H$ contains an element $\equiv\bar w/\bar z\pmod M$.

(3) The ratios $\bar w/\bar z$ of (2) are the numbers $(2-y)/y$ for the units $y=\bar z/\tilde p$ modulo $M$ with $y\equiv1\pmod3$ and $2-y$ a unit. Prime power by prime power: modulo $2^c\,\|\,M$ ($c\ge2$) they run over all of $1+4\Z$; modulo $3^c\,\|\,M$ over all of $1+3\Z$; modulo $q'^c\,\|\,M$ with $q'\ge5$ over the set $R_{q'}$ of residues $\not\equiv0,-1\pmod{q'}$, which has $q'^{c-1}(q'-2)>\varphi(q'^c)/2$ elements, so that $R_{q'}R_{q'}^{-1}$ is the whole unit group modulo $q'^c$. By the Chinese remainder theorem the set of ratios is the product of these sets, each of which contains $1$, so the group it generates contains every unit modulo $M$ that is $\equiv1\pmod{12}$.

(4) For a unit $u\equiv1\pmod{12}$ modulo $N$, (2) and (3) give $h\in H$ with $h\equiv u\pmod M$; then $uh^{-1}\in K_{M}\subset H$, so $u\in H$. With $-1\in H$, $H_{12}\subset H$.
\end{proof}

Let $j(n)$ be Jacobsthal's function, as in \cref{ssec:twothirds}.

\begin{lemma}\label{lem:sixty-hit}
Let $q\ge5$ be a prime dividing $N$, and $N_q$ the product of the primes $\ge5$ of $N$ other than $q$. If $\lfloor N/(36q)\rfloor\ge j(N_q)$, there is $s\equiv0\pmod6$ with $0<\lvert s\rvert<\Omega$, $q\mid\tilde p-s$ and $\gcd(\tilde p+s,N)=1$; hence $K_{N/q}\subset H$ by \cref{lem:sixty-inst}. Such a $q$ exists unless $N=12q$ or $N=24q$ with $q$ prime.
\end{lemma}

\begin{proof}
The number $n=\tilde p-s$ runs over the integers $\equiv\tilde p\pmod6$ of the open interval $(\tilde p-\Omega,\tilde p+\Omega)$, of length $2\Omega>2\mu=N/6$, other than $\tilde p$. Those divisible by $q$ form an arithmetic progression of difference $6q$, none equal to $\tilde p$ (a unit), and the interval contains at least $\lfloor N/(36q)\rfloor$ consecutive terms $n_t=n_1+6qt$ of it. For such $n$, $\tilde p+s=2\tilde p-n$ is odd, $\equiv\tilde p\pmod3$ and $\equiv2\tilde p\not\equiv0\pmod q$; for a prime $q'\mid N_q$ it is divisible by $q'$ for $t$ in exactly one class modulo $q'$. By the Chinese remainder theorem there is $t^*$ such that $2\tilde p-n_t$ is prime to $N_q$ if and only if $t-t^*$ is, and among $j(N_q)$ consecutive values of $t$ one has this property.

For the second statement write $N=QM$ with $Q=2^a3^b\ge12$ and $M$ prime to $6$. If $M=q^e$ is a prime power, $N_q=1$, $j(1)=1$, and $N/(36q)=Qq^{e-1}/36\ge1$ unless $e=1$ and $Q\in\{12,24\}$. Otherwise let $q$ be the least prime $\ge5$ of $N$ and $n=N_q$, a squarefree number with $k\ge1$ prime factors, all $\ge7$; then $N\ge12qn$ and $\lfloor N/(36q)\rfloor\ge\lfloor n/3\rfloor$. If $k=1$, $j(n)=2\le\lfloor n/3\rfloor$. If $k\ge2$, by inclusion and exclusion over the $2^k$ divisors of $n$, the number of integers prime to $n$ among $J$ consecutive integers differs from $J\varphi(n)/n$ by less than $2^k$; so $j(n)\le2^kn/\varphi(n)+1$. As $n\ge77$ and $\varphi(n)\ge6^k$, $\varphi(n)(\tfrac13-\tfrac2n)\ge6^k(\tfrac13-\tfrac2{77})>2^k$, which gives $2^kn/\varphi(n)+1\le n/3-1<\lfloor n/3\rfloor$.
\end{proof}

\begin{proof}[Proof of \cref{prop:sixty-H}\ref{it:sxH-c}]
By \cref{lem:sixty-kernel} it suffices to find a prime $q\ge5$ of $N$ with $K_{N/q}\subset H$. If $N$ is not $12q$ or $24q$ with $q$ prime, \cref{lem:sixty-hit} gives one. For $N=Qq$ with $Q\in\{12,24\}$ and $q$ prime, \cref{lem:sixty-inst} and rule~\labelcref{it:rule} on the diagonals $1-h$, $h\in H$, with one member a multiple of $q$, give $K_{N/q}\subset H$ unless the image of $H\cap K_{Q}$ in $\mathbb F_q^\times$ has index at most $3$ and lies, after an affine change of variable, in an interval of at most $q/3+1$ residues, which counting excludes, through a count of cubes by a Jacobi sum when the index is $3$. This leaves seven $N$, from $60$ to $228$, and at each of them we find that the closure of $\{1\}$ contains $H_{12}$. The proof for $N=12q$ and $24q$ is in the supplement (\S S5.8).
\end{proof}

\subsection{Explicit cylinders of the direction of \texorpdfstring{$AC$}{AC}}\label{ssec:sixty-explicit}

In this subsection $g\in\{1,3\}$ and we work in the direction of $AC$, so indices of bases and passages are half-integers; we write $\lambda=\sqrt3/2=\lvert CA\rvert$ for short. We use three facts.

\emph{(F1) Side~1 at a right base.} At a right base $y$, with $\theta=2y\vartheta$, the window has length $\sqrt3s\cos\theta$, and the leaves that take side~1 are those of its bottom part, of length $\sqrt3s\sin(\theta+\pi/6)$ when this lies between $0$ and $\sqrt3s\cos\theta$. Indeed $\ell+s=\sqrt3\sin(\alpha+\pi/6)$ and $(\ell+s)\sin\theta-\lambda\sin(\theta-\alpha)=\sqrt3s\sin(\theta+\pi/6)$. So no leaf takes side~1 at $y\le-\mu$, and the whole window takes side~1 at $y\ge\mu$.

\emph{(F2) Crossing a vertical leg.} The leg shared by the corners of the bases $3\mu-p/2$ and $3\mu+p/2$ has direction $\pi/2$ in the frame of the flow: it is a copy of $AC$ pointing straight up from a point over $A$. Likewise the leg shared by the bases $-3\mu\mp p/2$ points straight down. By the proof of \cref{lem:sixty-return}(b), a crossing of the star above the apex that enters by the base $x$ crosses the leg pointing up if and only if $x\equiv3\mu+p/2\pmod p$, and a crossing below the apex crosses the leg pointing down if and only if $x-N\equiv-3\mu+p/2\pmod p$; it crosses it at a right angle.

\emph{(F3) A reflection.} Each copy of a side of $\Delta$ in $X$ is fixed pointwise by the isometry of $X$ that exchanges the two images of $\Delta$ adjacent along it; its linear part is the reflection in the direction of that copy. Two isometries of $X$ with the same linear part differ by an automorphism that preserves $\omega$, which is the identity by \cite[Theorem~6.2]{P23}. So one isometry $\rho_0$ fixes every vertical copy of a side pointwise. It maps horizontal leaves to horizontal leaves with the direction reversed. If a horizontal leaf crosses vertical copies of sides at right angles at points $P_1$ and then $P_2$, then $\rho_0$ fixes both points and reverses the leaf, so the leaf runs from $P_2$ back to $P_1$ along the mirror image of its path from $P_1$ to $P_2$: it is closed, and its crossings after $P_2$ are those before, in reverse order, each passage $w$ replaced by $-w$: the reflection takes the index $x$ of a base to $6\mu-x$ (modulo $N$), so a crossing that leaves the star by the base $y$ and enters it by the base $x$, with passage $w$, becomes the crossing that leaves by $6\mu-x$ and enters by $6\mu-y$, with passage $-w$ and the same side number.

\begin{proposition}\label{prop:sixty-U}
Let $2\mu<p<4\mu$. In the direction of $AC$ every leaf that leaves the star through the right base $y_1=4\mu-p/2$ is closed after two crossings, by side~$1$ at $y_1$ and by side~$2$ at $-y_1$, with passages $3\mu-p/2$ and $-(3\mu-p/2)$. These leaves form a cylinder $\mathcal U$ whose exponents are
\[
E=3\mu-\tfrac{p+1}2\in[\mu,2\mu-1]\qquad\text{and}\qquad -E-1\in[-2\mu,-\mu-1].
\]
\end{proposition}

\begin{proof}
$2y_1\vartheta=2\pi/3-\alpha$, and $\lvert y_1\rvert<3\mu$ as $p>2\mu$, so $y_1$ is a right base. Its window is $(\lambda\sin(2\pi/3-2\alpha),\,3/4)$. The threshold of \cref{lem:sixty-return}(a) is $(\ell+s)\sin(2\pi/3-\alpha)=\sqrt3\sin(\alpha+\pi/6)\sin(\alpha+\pi/3)=3/4+\lambda\sin2\alpha>3/4$, so the whole window takes side~1. The entry is $x=8\mu-p/2\in(6\mu,7\mu)$ and the passage $w=y_1-\mu=3\mu-p/2$, with $2w\vartheta=\pi/2-\alpha$; the new height is $c'=c-\sqrt3\ell\cos\alpha=c-\lambda\sin(\pi/3+2\alpha)-3/4$. As $\sin(2\pi/3-2\alpha)=\sin(\pi/3+2\alpha)>0$, $c'$ runs over $(-3/4,-\lambda\sin(\pi/3+2\alpha))$, below the apex. So the exit is $\equiv x-N\equiv-4\mu-p/2\pmod p$, and $(-3/4,-\lambda\sin(\pi/3+2\alpha))$ is exactly the window of the base $-y_1=-4\mu+p/2$ of that class. There the threshold is $-(3/4+\lambda\sin2\alpha)<c'$, so the leaf takes side~2, enters by $x=4\mu+p/2$ with passage $-y_1+\mu=-(3\mu-p/2)$, and its height is back to $c>0$; the crossing is above the apex, the exit is $\equiv4\mu+p/2\equiv y_1\pmod p$, and $c$ lies in the window of $y_1$. The exponents are the passages minus $\frac12$, and $2\mu<p<4\mu$ with $p$ odd gives the ranges.
\end{proof}

\begin{lemma}\label{lem:sixty-blockU}
Let $\mu\ge2$ and $2\mu<p<4\mu$. Then $\mathcal U$ passes the test of \cref{prop:sixty-test} at $E=3\mu-\frac{p+1}2$.
\end{lemma}

\begin{proof}
By \cref{prop:sixty-U} the exponents of $\mathcal U$ are $E\in[\mu,2\mu-1]$ and $-E-1$. At $E$: $n_1=1$; $n_{-1}=0$, since $-E-1=E-2\mu$ would mean $2E=2\mu-1$; and $n_{-2}=0$, since $-E-1=E-3\mu$ would mean $p=3\mu$, while $\gcd(p,\mu)=1$ and $\mu\ge2$. So $n_1-n_{-1}=1>0=\sqrt3n_{-2}$. The exponent $-E-1$ has $-E-1-E=p-6\mu\equiv1\cdot p\pmod{2\mu}$, so $J=1$, and $\mathfrak s\mid2(x-E)$ if and only if $\mathfrak s\mid2$, that is $\mathfrak s=2$; the exponent $E$ itself has $r=0$. So $\mathcal R=\emptyset$ unless $\mathfrak s=2$ and $\mathfrak d>1$; then $r\equiv p\pmod{\mathfrak d}$, $\mathcal R=\{p\bmod\mathfrak d\}$, and the sum is $\prod_{q\mid\mathfrak d}2/(q-1)\le\frac12$, as every $q\ge5$ and $p$ is prime to $\mathfrak d$. In each case the sum is less than $1$. If $\mathfrak d=1$ this is the block test (the remark after \cref{prop:sixty-test}).
\end{proof}

\emph{The top window.} The right base $y_0=3\mu-p/2$ has $2y_0\vartheta=\pi/2-\alpha$ and window $(\lambda\cos2\alpha,\lambda)$, of length $\Psi=\sqrt3\sin^2\alpha$. A leaf through it, followed backwards, crosses the leg pointing up at a right angle at the same height. This window is the \emph{top window}; we write the height of a leaf in it as $\lambda\cos2\alpha+\eta$, $0<\eta<\Psi$. The threshold $(\ell+s)\cos\alpha=\lambda(\sin(2\alpha+\pi/6)+\frac12)$ exceeds $\lambda$, so the whole top window takes side~1, with passage
\[
x_0=y_0-\mu=2\mu-p/2,\qquad 2x_0\vartheta=\pi/3-\alpha,
\]
and new height $\eta-\lambda/2$ (as $\sqrt3\ell\sin(\pi/3-\alpha)=\lambda/2+\lambda\cos2\alpha$); it enters the star by $7\mu-p/2$. When $p<2\mu$ the exponent $E_0=x_0-\frac12=2\mu-\frac{p+1}2$ lies in $[\mu,2\mu-1]$.

\emph{The case $p=1$.} We carry this case through in full; it uses the top window, the test of \cref{prop:sixty-test} and nothing from the supplement but the proof of that test and, at $N=12q$ and $24q$, \S S5.8. \Cref{fig:sixty-star} shows it at $N=24$.

\begin{proposition}\label{prop:sixty-p1}
Let $p=1$ and $\mu\ge2$. In the direction of $AC$ every leaf of the top window is closed after two crossings, both by side~$1$: at $y_0=3\mu-\frac12$, with passage $x_0=2\mu-\frac12$, and at $y_1=-\mu+\frac12$, with passage $-x_0$. These leaves form a cylinder $\mathcal Z$ of height $\sqrt3\sin^2\alpha$ and circumference $2\sqrt3\,\ell\cos(\frac\pi3-\alpha)$, with the exponents $2\mu-1$ and $-2\mu$, and $\mathcal Z$ passes the test at $E=2\mu-1$.
\end{proposition}

\begin{proof}
Here $\alpha=\vartheta\le\pi/24$. By the paragraph on the top window, a leaf of it at the height $\lambda\cos2\alpha+\eta$, $0<\eta<\Psi=\sqrt3\sin^2\alpha$, takes side~1 at $y_0$ with passage $x_0$, enters the star by the base $7\mu-\frac12$, and has the new height $c_1=\eta-\lambda/2$. As $\sin\alpha<\frac12$, $\Psi<\sqrt3/4=\lambda/2$, so $c_1<0$, and by \cref{lem:sixty-return}(b) the leaf leaves the star by the unique right base whose window contains $c_1$ (with $p=1$ the congruence there is no condition). By \eqref{eq:sx-window} and $2\mu\vartheta=\pi/6$, the window of $y_1$ is $(-\lambda/2,\lambda\sin(2\alpha-\frac\pi6))$, of length $\lambda(\sin(2\alpha-\frac\pi6)+\frac12)=\sqrt3\sin\alpha\cos(\frac\pi6-\alpha)$, which exceeds $\Psi$ as $\sin\alpha<\frac12<\cos(\frac\pi6-\alpha)$. The heights $c_1$ fill $(-\lambda/2,-\lambda/2+\Psi)$, so they lie in the window of $y_1$, and the leaf leaves by $y_1$.

By (F1) at $\theta=2y_1\vartheta=\alpha-\frac\pi6$, the leaves that take side~1 at $y_1$ are those of the bottom part of its window of length $\sqrt3s\sin(\theta+\frac\pi6)=\sqrt3\sin^2\alpha=\Psi$, which lies between $0$ and the length of the window; this is exactly the set of the heights $c_1$. So every leaf takes side~1 at $y_1$, with passage $w=y_1-\mu=-x_0$, and enters the star by $y_1+4\mu=3\mu+\frac12$. As $2w\vartheta=\alpha-\frac\pi3$, \cref{lem:sixty-return}(a) and the identity $\sqrt3\ell\sin(\frac\pi3-\alpha)=\frac\lambda2+\lambda\cos2\alpha$ give the new height
\[
c_1+\sqrt3\,\ell\sin(\tfrac\pi3-\alpha)=\eta-\tfrac\lambda2+\tfrac\lambda2+\lambda\cos2\alpha=\lambda\cos2\alpha+\eta .
\]
This is positive, so the leaf leaves the star by the right base whose window contains it, which is $y_0$, at its first height: it is closed. Every inequality used is strict for $0<\eta<\Psi$, so no leaf of the open top window meets a point over $A$ or $C$; the leaves through the ends of the window pass through the ends of the base $y_0$, which lie over $C$. So these leaves form a cylinder whose height is the length $\Psi$ of the top window. Its exponents are the passages minus $\frac12$, and its circumference is $\sqrt3\ell(\cos2x_0\vartheta+\cos2w\vartheta)=2\sqrt3\ell\cos(\frac\pi3-\alpha)$ by \cref{lem:sixty-return}.

At $E=2\mu-1$: $n_1=1$, and $E-\mu=\mu-1$, $E-2\mu=-1$ and $E-3\mu=-\mu-1$ differ from $-2\mu$ as $\mu\ge2$, so $n_0=n_{-1}=n_{-2}=0$ and $n_1-n_{-1}=1>0=\sqrt3n_{-2}$. The exponent $-2\mu$ has $-2\mu-E=-4\mu+1\equiv1\cdot p\pmod{2\mu}$, so $J=1$, and $\mathfrak s\mid2(x-E)$ if and only if $\mathfrak s\mid2$, that is $\mathfrak s=2$; the exponent $E$ itself has $r=0$. So $\mathcal R=\emptyset$ unless $\mathfrak s=2$ and $\mathfrak d>1$; then $r\equiv p=1\pmod{\mathfrak d}$, $\mathcal R=\{1\}$, and the sum is $\prod_{q\mid\mathfrak d}2/(q-1)\le\frac12$, as every $q\ge5$. In each case the sum is less than $1$.
\end{proof}

At $N=12$ the same two crossings give the exponents $1$ and $-2$, and neither inequality of the block test holds.

\begin{corollary}\label{cor:sixty-p1}
\Cref{thm:sixty} holds for $p=1$.
\end{corollary}

\begin{proof}
Let $N>58$ and $p=1$. As $3\nmid p$, $\Delta$ is in \ref{it:sx-a}, where $N\ge72$, or in \ref{it:sx-c}, where $N\ge60$. So $H_{12}\subset S$ by \cref{prop:sixty-H}\ref{it:sxH-a} or~\ref{it:sxH-c}. By \cref{prop:sixty-p1,prop:sixty-test} the cylinder $\mathcal Z$ passes, so every unit lies in $S$ by \cref{prop:sixty-one}, and the rest of \cref{thm:sixty} follows.
\end{proof}

\emph{The top window when $N\ge5p^4$.} Let $p\ge5$ and $N\ge5p^4$; then $p^4\vartheta\le\pi/5$, so $p^3\vartheta\le0.126$, $p^2\vartheta\le0.0252$, $p\vartheta\le0.00503$, and $2\mu=N/6>0.83p^4>p^2+p$. Let $\kappa\equiv4\mu\pmod p$, a residue prime to $p$, and $k^*=(p-3)/2$. We use two more facts.

\emph{(F4)} Write a height as $c=\lambda\sin(q\vartheta-\pi/6)$ with $\lvert q\vartheta\rvert<\pi/3$. The window of the base $-\mu+w$ is then exactly $2w-p<q<2w+p$. If a leaf at $q$ in that window takes side~2 and arrives at $q'$, then
\[
\sin(q'\vartheta-\tfrac\pi6)-\sin((q-4w)\vartheta-\tfrac\pi6)=2\sin(2w\vartheta)\bigl[\cos((q-2w)\vartheta-\tfrac\pi6)-\cos(p\vartheta-\tfrac\pi6)\bigr],
\]
since $\sin(q'\vartheta-\frac\pi6)=\sin(q\vartheta-\frac\pi6)-2\ell\sin2w\vartheta$ and $2\ell=2\cos(p\vartheta-\frac\pi6)$; the bracket is $-2\sin(\frac{(q-2w+p)\vartheta}2-\frac\pi6)\sin(\frac{(q-2w-p)\vartheta}2)$, of absolute value at most $p\vartheta$ when $\lvert q-2w\rvert\le p$.

\emph{(F5) The excursion.} Let $0<w<2\mu$, $\theta=2w\vartheta$, and let a leaf in the side-1 part of the window of the base $-\mu+w$ take side~1. Its passage is $w-2\mu$, it enters the star by the base $3\mu+w$, and the side-1 part (F1) is carried exactly onto $(\lambda\cos(\theta+\alpha),\lambda\cos(\theta-\alpha))$: the bottom goes to $\lambda\sin(\theta-\alpha-\frac\pi6)+\sqrt3\cos(\frac\pi6-\alpha)\sin(\frac\pi3-\theta)=\lambda\cos(\theta+\alpha)$, and the part has length $\sqrt3s\sin\theta=\lambda\cos(\theta-\alpha)-\lambda\cos(\theta+\alpha)$. If $\theta+\alpha<\pi/2$ the new height is positive, so the leaf crosses the star above the apex and leaves by a right base $3\mu-v$ with $v\equiv-w\pmod p$ and $v>0$, whose window $(\lambda\cos((2v+p)\vartheta),\lambda\cos((2v-p)\vartheta))$ contains the height; hence $0<v<w+p$. If $v<2\mu$, that base takes side~1 on its whole window (F1), with passage $2\mu-v$, and the height $\lambda\cos\beta$ becomes $\lambda\sin((2v-p)\vartheta-\frac\pi6)+\lambda[\cos\beta-\cos((2v+p)\vartheta)]$, where $0<\cos\beta-\cos((2v+p)\vartheta)<2\sin(2v\vartheta)\sin(p\vartheta)$.

The induction of \cref{prop:sixty-top} follows a leaf of the top window through its crossings of the star below the apex, and tracks at the $k$-th of them the class of the base by which the leaf leaves, which depends only on $k$, and the $q$ of its height in (F4), as an even integer $Q$ plus an error $\varepsilon$ with $\lvert\varepsilon\rvert<0.68$. A \emph{state} is a triple $(k,Q,\varepsilon)$ with $0\le k\le k^*$, $Q$ an even integer and $\lvert\varepsilon\rvert<1$; it means that the leaf, coming from a crossing of the star below the apex, is about to leave the star by a base $-\mu+w$ with $2w\equiv p-2(k+1)\kappa\pmod{2p}$, at the height $\lambda\sin(q\vartheta-\pi/6)$, $q=Q+\varepsilon$. Put $D\in\{0,\dots,p-1\}$, $D\equiv Q/2+(k+1)\kappa\pmod p$; the windows of that class of bases are the intervals $(Q-2D+2pj,\,Q-2D+2p(j+1))$ of $q$.

\needspace{6\baselineskip}
\begin{proposition}\label{prop:sixty-top}
Let $p\ge5$, $N\ge5p^4$, and let a leaf of the top window, $0<\eta<\Psi$, meet no point over $A$ or $C$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:top-a} it leaves by $y_0$ with passage $x_0=2\mu-p/2$ and reaches the state $(0,0,\varepsilon_0)$ with $0<\varepsilon_0<0.06$;
\item\label{it:top-b} for $k=0,1,\dots,k^*$ it goes from a state $(k,Q_k,\varepsilon_k)$ to a state $(k+1,Q_{k+1},\varepsilon_{k+1})$ (for $k=k^*$, to the crossing of \ref{it:top-c}), with $D_k\equiv\kappa(k+1)^2\pmod p$, $\lvert Q_k\rvert\le2kp$ and $\lvert\varepsilon_k\rvert<0.68$, in exactly one of three ways:
\begin{itemize}
\item[(N)] $D_k\ge1$, or $D_k=0$ and $\varepsilon_k$ is above the side-1 part of its window: side~2 at the base $-\mu+w_k$, $2w_k=Q_k+p-2D_k$, one passage $w_k$, and $Q_{k+1}=Q_k-4w_k$;
\item[(B)] $D_k=0$ and $\varepsilon_k<0$: side~2 at the base $-\mu+w_k-p$, $2w_k=Q_k+p$, one passage $w_k-p$, and $Q_{k+1}=Q_k-4(w_k-p)$;
\item[(X)] $D_k=0$, $Q_k+p>0$, and $\varepsilon_k$ inside the side-1 part of the window of $-\mu+w_k$, $2w_k=Q_k+p$: an excursion (F5) with two passages $w_k-2\mu$ and $2\mu-v_k$, where $v_k\equiv-w_k\pmod p$ and $0<v_k<w_k+p$; then $Q_{k+1}=2v_k-p$ and $0<\varepsilon_{k+1}<0.30$.
\end{itemize}
$D_k=0$ happens if and only if $p\mid(k+1)^2$.
\item\label{it:top-c} The crossing of the star after step $k^*$ meets the leg pointing down at a right angle, so the leaf is closed, with $p+1+2e$ crossings, $e$ being the number of excursions in \ref{it:top-b}; its passages are $x_0$, the passages of the steps $0,\dots,k^*$, their negatives in reverse order, and $-x_0$.
\item\label{it:top-d} Every passage of a step (N) or (B) is a half-integer $w$ with $\lvert w\rvert\le(2k+1)p/2<p^2/2$ and $w\not\equiv p/2\pmod p$; every passage of an excursion is $w_k-2\mu\in(-2\mu,-2\mu+p^2/2)$ or $2\mu-v_k\in(2\mu-p^2/2,2\mu)$, with $w_k,v_k\not\equiv p/2\pmod p$.
\end{enumerate}
\end{proposition}

\begin{proof}
All $q$ that occur below satisfy $\lvert q\rvert\le p^2+1$, so $\lvert q\vartheta\rvert\le0.0262$ and $\cos(q\vartheta-\pi/6)\ge0.85$; by the mean value theorem, for two such heights
\[
\lvert q-q'\rvert\le\lvert\sin(q\vartheta-\tfrac\pi6)-\sin(q'\vartheta-\tfrac\pi6)\rvert/(0.85\,\vartheta).\tag{MV}
\]
\ref{it:top-a} The whole top window takes side~1 at $y_0$, and the height becomes $c_0=\eta-\lambda/2=\lambda\sin(\varepsilon_0\vartheta-\pi/6)$ with $\varepsilon_0>0$; from $\lambda\frac{\sqrt3}2\sin\varepsilon_0\vartheta\le\lambda(\sin(\varepsilon_0\vartheta-\frac\pi6)+\frac12)=\eta<\sqrt3\sin^2\alpha$ we get $\sin\varepsilon_0\vartheta<\frac4{\sqrt3}p^2\vartheta^2$, so $\varepsilon_0<2.32p^2\vartheta<0.06$. The entry is $7\mu-p/2$ and $c_0<0$, so the next base is $\equiv-5\mu-p/2\pmod p$, that is $-\mu+w$ with $2w\equiv-8\mu-p\equiv p-2\kappa\pmod{2p}$: this is the state $(0,0,\varepsilon_0)$, with $D_0\equiv\kappa$.

\ref{it:top-b} Let the leaf be in a state $(k,Q,\varepsilon)$ with $\lvert Q\rvert\le2kp$, $\lvert\varepsilon\rvert<0.68$ and $D\equiv\kappa(k+1)^2$; $q=Q+\varepsilon$.
If $D\ge1$: $q-(Q-2D)=2D+\varepsilon\in(1.32,\,2p-1.32)$, so the base is $-\mu+w$ with $2w=Q+p-2D$, and the leaf is more than $1.32$ above the bottom of its window; $\lvert w\rvert\le(\lvert Q\rvert+p)/2\le(2k+1)p/2\le(p-2)p/2$. The side-1 part of that window is empty if $w<0$, and otherwise has length $\sqrt3s\sin2w\vartheta\le2\sqrt3pw\vartheta^2$ in $c$, so by (MV) at most $4.71\,pw\vartheta\le2.36p^3\vartheta\le0.2966$ in $q$. So the leaf takes side~2: type (N).
If $D=0$ and $\varepsilon<0$: $q$ lies in the window just below the common end $Q$, that of $-\mu+w-p$ with $2w=Q+p$, within $0.68$ of its top; the side-1 part of that window is at its bottom and at most $0.30$ long, and the window has length $2p\ge10$: side~2, type (B), and $\lvert w-p\rvert=\lvert Q-p\rvert/2\le(2k+1)p/2$.
If $D=0$ and $\varepsilon>0$: $q$ lies in the window of $-\mu+w$, $2w=Q+p$, at $\varepsilon$ above its bottom. Either it is above the side-1 part (always so if $w<0$): side~2, type (N); or it is inside it: side~1, type (X), and $w>0$. ($\varepsilon=0$, or $\varepsilon$ at the top of the side-1 part, is a leaf through a singular point.)

\emph{Side 2, from the base $-\mu+w'$ ($w'=w$ or $w-p$).} By (F4) with $\lvert q-2w'\rvert<p$, the difference $\sin(q'\vartheta-\frac\pi6)-\sin((q-4w')\vartheta-\frac\pi6)$ has absolute value at most $4\lvert w'\rvert p\vartheta^2$, so by (MV) $q'=q-4w'+\theta$ with $\lvert\theta\rvert\le4.71\lvert w'\rvert p\vartheta$ (and $\lvert q-4w'\rvert\le\lvert Q\rvert+2p+0.68\le p^2$). The new height is negative, the entry is $7\mu+w'$, and the next base is $\equiv-5\mu+w'$, the class $2w''\equiv2w'-2\kappa\equiv p-2(k+2)\kappa$. Put $Q^+=Q-4w'$ (even, as $2w'$ is odd) and $\varepsilon^+=\varepsilon+\theta$. Then $\lvert Q^+\rvert\le\lvert Q\rvert+2p$, since $Q^+=-Q-2p+4D$ in (N) and $-Q+2p$ in (B), and, using $Q/2\equiv D-(k+1)\kappa$,
\[
D^+\equiv Q^+/2+(k+2)\kappa\equiv-Q/2+2D+(k+2)\kappa\equiv D+(2k+3)\kappa\equiv\kappa(k+2)^2\pmod p .
\]
\emph{Side 1, type (X), from $-\mu+w$ with $2w=Q+p>0$.} (F5) applies, as $\theta+\alpha\le p^2\vartheta+p\vartheta<\pi/2$ and $w+p\le(2k+1)p/2+p\le p^2/2<2\mu$: the passages are $w-2\mu$ and $2\mu-v$ with $v\equiv-w\pmod p$, $0<v<w+p\le p^2/2$, and the new height is $\lambda\sin(q''\vartheta-\frac\pi6)$ with $0<\sin(q''\vartheta-\frac\pi6)-\sin((2v-p)\vartheta-\frac\pi6)<2\sin(2v\vartheta)\sin(p\vartheta)\le4vp\vartheta^2$; by (MV), $q''=2v-p+\delta$ with $0<\delta<4.71\,vp\vartheta\le2.36p^3\vartheta\le0.2966$. The height is negative, the entry is $7\mu-v$, and the next base is $\equiv-5\mu-v\equiv-5\mu+w$, the same class as after a side-2 passage $w$. Put $Q^+=2v-p$ (even) and $\varepsilon^+=\delta$. Then $-p<Q^+<2w+p=Q+2p$, so $\lvert Q^+\rvert\le\lvert Q\rvert+2p$; and $Q^+\equiv-2w-p\equiv-Q\pmod{2p}$, so $D^+\equiv-Q/2+(k+2)\kappa\equiv(2k+3)\kappa\equiv\kappa(k+2)^2$, as $D=0$ means $Q/2\equiv-(k+1)\kappa$ and $\kappa(k+1)^2\equiv0$.

\emph{Induction.} The bounds $\lvert Q_k\rvert\le2kp$ and $D_k\equiv\kappa(k+1)^2$ follow. $\varepsilon_k$ is $\varepsilon_0$ or the $\delta$ of the last excursion, plus the $\theta$ of the side-2 steps since then, so
\begin{align*}
\lvert\varepsilon_k\rvert&\le0.2966+4.71\,p\vartheta\sum_{j\le k^*}\tfrac{(2j+1)p}2=0.2966+4.71\,p^2\vartheta\,\tfrac{(p-1)^2}8\\
&\le0.2966+0.589\,p^4\vartheta\le0.2966+0.3701<0.68 .
\end{align*}
Finally $D_k=0$ if and only if $p\mid\kappa(k+1)^2$, if and only if $p\mid(k+1)^2$.

\ref{it:top-c} After the last passage of step $k$ the leaf crosses the star below the apex, entering by $7\mu+w'$ or $7\mu-v$, both $\equiv7\mu+w_k\pmod p$, where $2w_k\equiv p-2(k+1)\kappa$. By (F2) it crosses the leg pointing down if and only if $-5\mu+w_k\equiv-3\mu+p/2$, that is $-(k+1)\cdot4\mu\equiv2\mu$, that is $p\mid2\mu(2k+3)$, that is $p\mid2k+3$ (as $\gcd(p,2\mu)=1$): for $0\le k\le k^*$ exactly at $k=k^*$. The crossing of the star above the apex inside an excursion does not meet the leg pointing up: by (F2) that would need $3\mu+w_k\equiv3\mu+p/2$, that is $w_k\equiv p/2\pmod p$, which by \ref{it:top-d} needs $p\mid k+1$. The leaf crossed the leg pointing up at a right angle before $y_0$; by (F3) it is closed, with the passages stated. Up to the second right angle it has $1+(k^*+1)+e=(p+1)/2+e$ crossings, so $p+1+2e$ in all.

\ref{it:top-d} The sizes are in the proof of \ref{it:top-b}. $2w_k\equiv p-2(k+1)\kappa\equiv p\pmod{2p}$ would need $p\mid k+1$, while $k+1\le(p-1)/2$; and $v_k\equiv-w_k$.
\end{proof}

\begin{corollary}\label{cor:sixty-top}
Let $p\ge5$ and $N\ge5p^4$. Every cylinder $Y$ through the top window has the exponent $E_0=2\mu-\frac{p+1}2$ exactly once and no exponent $E_0-2\mu$ or $E_0-3\mu$ (passages $-p/2$ and $-\mu-p/2$). If moreover $N=12\cdot2^a3^b$, $Y$ passes the block test.
\end{corollary}

\begin{proof}
By \cref{prop:sixty-top}\ref{it:top-c}, \ref{it:top-d}, the passages are $\pm x_0$ once each; half-integers of absolute value below $p^2/2$ that are $\not\equiv p/2\pmod p$; and half-integers within $p^2/2$ of $\pm2\mu$ of the forms $\pm(2\mu-w_k)$, $\pm(2\mu-v_k)$ with $w_k,v_k\not\equiv p/2\pmod p$. Now $x_0=2\mu-p/2$ is none of the latter; $-p/2\equiv p/2\pmod p$ is not of the second kind and is not within $p^2/2$ of $\pm2\mu$, as $2\mu>0.83p^4$; and $-\mu-p/2$ has absolute value above $p^2/2$ and lies farther than $p^2/2$ from $-2\mu$, as $\mu>0.41p^4$. With $r=E_0-\mu\in[0,\mu)$ this gives $n_1=1$, $n_{-1}=n_{-2}=0$ in \cref{prop:sixty-block}.
\end{proof}

\subsection{The plan in the four settings}\label{ssec:sixty-plan}

Let $N>58$. By \cref{prop:sixty-H}, $H_{12}\subset S$ in every setting, except in \ref{it:sx-b} with $p=3$, where \cref{prop:sixty-H}\ref{it:sxH-b} needs $p\ge9$; there $N=3\cdot2^{a+2}\ge96$, and rule~\labelcref{it:rule}, applied to another pair of holomorphic units, gives a unit $v\equiv5\pmod8$, $v\equiv1\pmod3$ in $S$, which generates the units $\equiv1\pmod{12}$; so again $H_{12}\subset S$ (supplement, \S S5). By \cref{prop:sixty-one} it is then enough to find, at each $(p,N)$, one cylinder of the direction of $AB$ or $AC$ that passes. At one pair, $(9,60)$, there is none, and we bound the rank instead (\cref{prop:sixty-960}). As $\gcd(p,\mu)=1$, $\rho=c/e$ in lowest terms means $p=c$ and $\mu=e$; so $\rho$ is not $1$, $\frac87$, $\frac43$, $\frac85$, $\frac{12}7$ or $2$, as $\mu\ge5$ and $p$ is odd. \Cref{tab:sixty-plan} lists the cylinders used, by range of $\rho$.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{3.5cm}p{5cm}p{3.8cm}@{}}
\toprule
range & cylinder & it passes\\\midrule
$p=1$ & $\mathcal Z$ of $AC$, two crossings (\cref{prop:sixty-p1}) & the test at $2\mu-1$\\
$p=3$ & $\mathcal Z_3$ of $AC$, four crossings (\cref{prop:sixty-p3}) & the test at $2\mu-2$; at $N=60$, $84$ by an explicit function\\
$2<\rho<4$ & $\mathcal U$ of $AC$, two crossings (\cref{prop:sixty-U}) & the test at $3\mu-\frac{p+1}2$ (\cref{lem:sixty-blockU})\\
$(1,\frac{13}{10}]\cup(\frac43,2)$ & one of $17$ types with intervals (\cref{prop:sixty-types}) & the test, outside $35$ pairs\\
$\frac{13}{10}<\rho<\frac43$ & $\mathcal V$ of $AB$, four crossings (\cref{prop:sixty-V}) & the test at $5\mu-3p$\\
$\rho<1$, $N\ge5p^4$ & through the top window (\cref{prop:sixty-top}) & by \cref{cor:sixty-top} and supplement, \S S5\\
$\rho<1$, $N<5p^4$,\newline $\frac12<f<\frac{33}{64}$ & $\mathcal V_K$ of $AB$, four crossings (\cref{prop:sixty-VK}) & the test at $\mu+\delta_K$\\
$\rho<1$, $N<5p^4$, otherwise & members of families of types (\cref{prop:sixty-low}) & supplement, \S S5\\
$(p,N)=(9,60)$ & none & \cref{prop:sixty-960}\\\bottomrule
\end{tabular}
\caption{The cylinders that prove \cref{thm:sixty} for $N>58$, by range of $\rho=p/\mu$; $t=2\mu/p$, $K=\lfloor t\rfloor$, $f=t-K$, and $\delta_K=4\mu-(2K+1)p$.}\label{tab:sixty-plan}
\end{table}

The statements follow; their proofs are in the supplement (\S S5). The first three are statements about the star at the real number $\rho$ (that a sequence of crossings is followed by an interval of heights) together with a count of exponents, as in \cref{prop:sixty-p1}.

\begin{proposition}\label{prop:sixty-p3}
Let $p=3$, so that $9\nmid N$, and let $\mu\ge5$. In the direction of $AC$ the leaves of the top window form one cylinder $\mathcal Z_3$ with four crossings, by the sides $1$, $2$, $2$, $1$, with the exponents $2\mu-2$, $0$, $-1$ and $-2\mu+1$. It passes the test at $E=2\mu-2$ unless $N\in\{60,84\}$, and at $N=60$ and $N=84$ it passes.
\end{proposition}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:sixty-V}
Let $\frac{13}{10}<\rho<\frac43$, $\delta=4\mu-3p$ and $\lambda=\sqrt3/2$. In the direction of $AB$ the leaves that leave the star through the right base $p$ at a height $c$ with
\[
\lambda\sin7\alpha<c<\lambda\bigl[\sin\alpha+\sin(3\alpha-\tfrac\pi3)+\sin(\tfrac{2\pi}3-5\alpha)\bigr]
\]
form a cylinder $\mathcal V$ with four crossings: they leave the star by the bases $p$, $\delta$, $-p$, $-\delta$, with the sides $1$, $2$, $2$, $1$. Its exponents are $p-\mu$, $5\mu-3p$, $\mu-p$, $3p-5\mu$, and it passes the test at $E=5\mu-3p$.
\end{proposition}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:sixty-VK}
Let $K\ge2$ be an integer with $\frac{128\mu}{64K+33}<p<\frac{4\mu}{2K+1}$, and $\delta_K=4\mu-(2K+1)p$. In the direction of $AB$ the leaves that leave the star through the right base $Kp$ at the heights of an explicit interval form a cylinder $\mathcal V_K$ with four crossings: they leave the star by the bases $Kp$, $\delta_K$, $-Kp$, $-\delta_K$, with the sides $1$, $2$, $2$, $1$. Its exponents are $Kp-\mu$, $\mu+\delta_K$, $\mu-Kp$, $-\mu-\delta_K$, and it passes the test at $E=\mu+\delta_K$.
\end{proposition}

In the middle range the cylinders are found by computation. A \emph{type} is a closed itinerary through the star: the bases $A_j\mu+B_jp/2$ by which a leaf leaves it, with fixed integers $A_j$, $B_j$, the sides it takes there, and the side of the apex on which it crosses the star next. Whether a leaf follows a type is a set of inequalities between trigonometric polynomials in $\alpha$, so it depends on $\rho$ and not on $N$; the passages, doubled, are $a_j\mu+b_jp$ with integers $a_j$, $b_j$ fixed by the type. For a type $\tau$ there is a finite set $X(\tau)$ of values of $N$, given by the differences of the $b_j$ and the primes of $\mathfrak d$, such that at every $N\notin X(\tau)$ whose $\rho$ lies in the interval of $\tau$ the cylinder of $\tau$ passes the test; the proof rests on the last remark after \cref{prop:sixty-test}.

\begin{proposition}\label{prop:sixty-types}
There are $18$ types, each with an interval on which it is realised, whose intervals have union $(1,\frac{13}{10}]\cup(\frac43,4)$ minus the points $\frac87$, $\frac85$, $\frac{12}7$ and $2$; one of them is the type of $\mathcal U$ on $(2,4)$. Let $N>58$ and $\rho\in(1,\frac{13}{10}]\cup(\frac43,4)$. Then some cylinder of the direction of $AB$ or $AC$ passes, unless $(p,N)=(9,60)$. More precisely, the cylinder of some type whose interval contains $\rho$ passes the test, except at $35$ pairs $(p,N)$, all with $N\le840$, which are listed in the supplement (\S S5.7). At $31$ of these pairs we find that the cylinder of a type passes, and at $(13,96)$, $(13,120)$ and $(23,240)$ we find another cylinder that passes, with the exponents given there. At $(9,60)$ no cylinder of $AB$ or $AC$ passes.
\end{proposition}

The point $\rho=\frac{13}{10}$ is attained only at $(13,120)$, and there the cylinder $\mathcal V$, which still exists, gives the sum $\frac32$ in \cref{prop:sixty-test}; so \cref{prop:sixty-V} is stated on the open interval, and \cref{prop:sixty-types} on the closed one.

\begin{proposition}\label{prop:sixty-low}
Let $p\ge5$, $\rho<1$ and $N<5p^4$, and let $t=2\mu/p$, $K=\lfloor t\rfloor$ and $f=t-K$. If $f\notin[\frac12,\frac{33}{64})$, then some cylinder of the direction of $AB$ or $AC$ passes.
\end{proposition}

Here $K\ge2$, and the cylinders belong to families of types whose itineraries depend linearly on $K$, so that whether a leaf follows one is a statement about $(\alpha,f)$ alone.

\begin{proposition}\label{prop:sixty-960}
\Cref{thm:sixty} holds for $\Delta=\tri9{20}{31}{60}$.
\end{proposition}

\begin{proof}
The zeros of $\omega$ are the three points over $A$, of cone angle $6\pi$, and the point over $C$; the points over $B$ are regular. So the relative characters are $20$ and $40$, both even, and $V\cap Z=0$, as $V\subset E^-$ and by \eqref{eq:Eminus}. We find that the closure of $\{1\}$ is the set $S_+$ of \cref{prop:Splus}, and that among the $20$ cylinders of the direction of $AC$ there are ten, no two of them $S_+$-equivalent. As $S_+\subset S$, \cref{lem:cyl}\labelcref{it:cyl-shear} shows that no two of them are $\mathcal M$-parallel, and \cref{lem:cyl}\labelcref{it:cyl-rank} gives $\operatorname{rank}\mathcal M\ge10$, so $\lvert S\rvert\ge20$ by \eqref{eq:S}. An odd $a$ lies in $F$ if and only if $3\nmid a$ ($9a\equiv0$ needs $20\mid a$, $20a\equiv0$ needs $3\mid a$, and $31a\equiv0$ needs $60\mid a$), so $F$ is the set of the $20$ residues prime to $6$, and $S=F$.
\end{proof}

\begin{proof}[Proof of \cref{thm:sixty}]
By the remarks after the statement it is enough that every unit lies in $S$. The case $(p,N)=(9,60)$ is \cref{prop:sixty-960}; in every other case $H_{12}\subset S$, as said at the start of this subsection, and by \cref{prop:sixty-one} it is enough that one cylinder of the direction of $AB$ or $AC$ passes. If $p=1$, this is \cref{prop:sixty-p1}, and if $p=3$, \cref{prop:sixty-p3}. Let $p\ge5$. If $\rho\in(1,\frac{13}{10}]\cup(\frac43,4)$, apply \cref{prop:sixty-types}, and if $\frac{13}{10}<\rho<\frac43$, \cref{prop:sixty-V}; as $\rho\ne1,\frac43$, it remains that $\rho<1$, and then $K\ge2$, as $t=2/\rho>2$. If $N\ge5p^4$, some leaf of the top window meets no point over $A$ or $C$, as these points are the ends of countably many leaves, each of which meets the top window in a countable set; its cylinder passes through the top window, and it passes by \cref{cor:sixty-top} in \ref{it:sx-a} and by \S S5 of the supplement in the other settings. Let $N<5p^4$. As $p\ge5$ and $\gcd(p,4\mu)=1$, $f\ne\frac12$; if $\frac12<f<\frac{33}{64}$, that is $\frac{128\mu}{64K+33}<p<\frac{4\mu}{2K+1}$, apply \cref{prop:sixty-VK}, and otherwise \cref{prop:sixty-low}.
\end{proof}

\section{Small denominators and the proof of the main theorem}\label{sec:small}

This section treats the denominators $N\le58$ and $58<N\le400$, where the proofs are computations on finitely many triangles, and sixteen triangles with $490\le N\le2{,}000$ that no theorem of \cref{sec:families} covers. Then it proves \cref{thm:chars,thm:main}.

\subsection{Denominators up to 58}\label{ssec:upto58}

\begin{theorem}\label{thm:upto58}
Let $\Delta$ be a scalene rational triangle with $N\le58$ that is not in \eqref{eq:list}. Then $S=F$, and the orbit closure of its unfolding is its ambient locus.
\end{theorem}

This is the conclusion of Delecroix and R\"uth's theorem \cite[Theorem~4.1]{DelecroixRuth} for these triangles. The proof, in \S S6 of the supplement, does not use their theorem. A pair $(C,\mathcal D)$ with $C\subset F$ and $\mathcal D\subset R$ is closed under the five rules if $C$ satisfies rules~\labelcref{it:neg}--\labelcref{it:rule} and the pair satisfies rules~\labelcref{it:relH} and~\labelcref{it:relL} with $(C,\mathcal D)$ in place of $(S,\mathcal C)$, and $(S,\mathcal C)$ is such a pair.

On $3{,}896$ of the $4{,}019$ scalene triangles with $N\le58$ off \eqref{eq:list} we find that the smallest such pair whose first member contains $\{1\}$, or contains $\{1,t\}$ for every $t\in F\setminus\{\pm1\}$, has first member $F$, and $S=F$ follows, as $\lvert S\rvert\ge4$ by the classification of rank one in Part~I \cite[Theorem~1.1]{P23}. On $120$ more, one or two completely periodic directions of the unfolding, computed exactly in the number field of the surface, put into $S$ a character from which these rules reach $F$, through the twists of \cite[Corollary~3.4]{WrightCyl} (supplement, Theorem~S6.2) and the test of \cref{lem:cyl}\labelcref{it:cyl-test}; Example~S6.5 of the supplement carries this out for $\tri237{12}$, on the four cylinders of its horizontal direction. This is Delecroix and R\"uth's procedure for bounding orbit closures from below \cite[\S3]{DelecroixRuth}, whose step is the twists of the cylinders of one direction, with the test added to that step. The last two, $\tri16{41}{48}$ and $\tri17{48}{56}$, lie in families of cyclic covers of the sphere, and there we use that orbit closures are affine invariant submanifolds \cite{EskinMirzakhani,EMM} and algebraic \cite[Theorem~1.1]{FilipSplitting}, and Mirzakhani and Wright's theorems on their boundary \cite[Theorem~2.9 and Corollary~2.14]{MWBoundary}. The one left, $\tri123{6}$, unfolds to a flat torus, and we treat it directly. By \cref{cor:ambient}, $S=F$ gives the second assertion.

\subsection{Denominators from 59 to 400}\label{ssec:400}

\begin{proposition}\label{prop:small400}
Let $N$ be composite with $58<N\le400$, not a power of $2$ and not $2P$ or $3P$ with $P$ prime. Let $\Delta$ be scalene and not in \eqref{eq:list}, with no numerator $2N/3$, other than $\Gamma_1$ with $4\mid N$, $\Gamma_2$ with $8\mid N$ and $\Gamma_4$ with $N\equiv4\pmod8$, and with no numerator $N/3$ if $12\mid N$. Then every closed set $C\ni1$ with $\lvert C\rvert\ge4$ is $F$.
\end{proposition}

\begin{proof}
We find, at every such $N$ and on every such $\Delta$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item\label{it:s400-a} if $\Delta$ has a witness, the closure of $\{1\}$ is $F$;
\item\label{it:s400-b} if $\Delta$ has no witness, every closed set $C\ni1$ other than $F$ is $H_m$ for some $m\mid N$;
\item\label{it:s400-c} on the $911$ triangles without a witness, at $217$ values of $N$, no $H_m$ with $\{\pm1\}\ne H_m\ne G$ is closed.
\end{enumerate}
Let $C\ni1$ be closed with $\lvert C\rvert\ge4$. If $\Delta$ has a witness, $C$ contains the closure of $\{1\}$, which is $F$ by \ref{it:s400-a}. If not, and $C\ne F$, then $C=H_m$ for some $m$ by \ref{it:s400-b}, $H_m\ne\{\pm1\}$ as $\lvert C\rvert\ge4$, and $H_m=G$ by \ref{it:s400-c}. Then $G=C$ satisfies the rules, and \cref{thm:units} gives $C=F$, as $N>30$, a contradiction.
\end{proof}

We find \ref{it:s400-a} by iterating the three rules from $\{1\}$ until nothing is added. For \ref{it:s400-b} the closed sets containing $1$ are listed by closure: starting from the closure of $\{1\}$, each closed set other than $F$ found so far is enlarged by one element outside it and closed again; every closed $C\ni1$ is reached, since adding the elements of $C$ one at a time never leaves $C$. For \ref{it:s400-c} each $H_m$ is tested against \cref{lem:P}. The exclusions of $\Gamma_1$, $\Gamma_2$, $\Gamma_4$ and of a numerator $2N/3$ are needed: some $H_m$ with $\{\pm1\}\ne H_m\ne G$ is closed on each of the $172$ triangles $\Gamma_1$, $\Gamma_2$, $\Gamma_4$ in this range, where it is $H_{N/2}$, and on $95$ triangles with a numerator $2N/3$.

\needspace{8\baselineskip}
\subsection{Sixteen triangles with \texorpdfstring{$N\le2{,}000$}{N<=2,000}}\label{ssec:sixteen}

\begin{proposition}\label{prop:sixteen}
The sixteen triangles $\mathcal B_3=\tri3{2N/5-3}{3N/5}N$ with
\[
N\in\{490,500,640,770,800,910,1000,1190,1250,1280,1330,1430,1600,1870,2000\}
\]
and $\mathcal B_5=\tri5{219}{280}{504}$ satisfy \textup{(N$'$)}.
\end{proposition}

\begin{proof}
Let $\Delta$ be one of them, and suppose that a closed set $C\ni1$ has a unit part $H\ne\{\pm1\}$ of conductor $N'$. Then $C=H$ by \cref{lem:conductor}, $H$ satisfies (P) by \cref{lem:P}, and $H$ contains $U_0=\langle-1,h\rangle$ for a unit $h\in H\setminus\{\pm1\}$. For each unit $h\ne\pm1$ we list, for every $a'\in U_0=\langle-1,h\rangle$, the pairs on the diagonal $1-a'$ with a unit member. If one of them has exactly one unit member, (P) fails for every $H\supset U_0$. Otherwise (P) puts the ratios $b/x$ of these pairs into $H$, and with $U_0$ they generate a group $U_1\subset H$; the conductor of $H$ divides that of $U_1$, which divides $N'$, so if the conductor of $U_1$ is not $N'$, neither is that of $H$. We find that every $h$ is settled in this way: at $N=504$ and at the seven $N\equiv2\pmod4$ other than $1{,}250$ by a pair with one unit member, and at the other eight $N$ by the conductor of $U_1$. So no such $C$ exists.
\end{proof}

\subsection{Proof of the main theorem}\label{ssec:proof}

\begin{proof}[Proof of \cref{thm:chars}]
Let $N>58$ and let $\Delta$ be scalene and not in \eqref{eq:list}. Then $\operatorname{rank}\mathcal M\ge2$ \cite[Theorem~1.1]{P23}, so $\lvert S\rvert\ge4$, and $S$ is a closed set containing $1$ (\cref{ssec:notation}). We take the cases of \cref{ssec:steps} in turn; in each, $\Delta$ meets none of the earlier hypotheses.

\emph{(1) $N$ is prime.} The orbit closure is the ambient locus \cite[Theorem~1.2]{P23}, a connected component of a stratum, whose tangent space is $H^1(X,\Sigma;\C)$. So $p(V)=H^1(X;\C)$, and $S=F$ by \eqref{eq:S}.

\emph{(2) A numerator $2N/3$.} \Cref{thm:twothirds}, as $N>48$.

\emph{(3) $12\mid N$ and a numerator $N/3$.} The other two numerators add up to $2N/3$; let $p$ be the smaller. Then $\Delta=\tri p{N/3}{2N/3-p}N$ with $1\le p<N/3$, and $\gcd(p,N/3)=1$, since it divides all three numerators. \Cref{thm:sixty} gives $S=F$.

\emph{(4) $\Gamma_1$ with $4\mid N$, $\Gamma_2$ with $8\mid N$, $\Gamma_4$ with $N\equiv4\pmod8$.} \Cref{thm:Gamma1,thm:Gamma2,thm:Gamma4}, as $N\ge60$.

\emph{(5) $N=2^j$, $2P$ or $3P$ with $P$ prime.} If $N=2^j$, then $N\ge64$ and $\Delta$ is neither $\Gamma_1$ nor $\Gamma_2$, and \cref{prop:pow2} applies. If $N=2P$, then $P\ge31$, and by \cref{prop:2P} the unit part of $S$ is $\{\pm1\}$ or $G$; it is not $\{\pm1\}$ by \cref{lem:conductor}, as $\lvert S\rvert\ge4$, so $G\subset S$, and $S=F$ by \cref{thm:units}. If $N=3P$, then $P\ge23$, and \cref{prop:3P} applies: its exception $\tri3{P-3}{2P}{3P}$ has the numerator $2N/3$.

\emph{(6) $N\le400$.} Now $N$ is composite, not $2^j$, $2P$ or $3P$, and $\Delta$ satisfies the hypotheses of \cref{prop:small400}, which gives $S=F$.

\emph{(7) $N>400$.} Now $N$ is composite and not $2^j$, $2P$ or $3P$, and $\Delta$ has no numerator $2N/3$, is not one of the three triangles of case~(4), and has no numerator $N/3$ if $12\mid N$. We check the three conditions of \cref{cor:reduction}.

(N$'$): if $\Delta$ has a witness, \cref{thm:witness} gives (N$'$). If not, $\Delta$ is one of the triangles of \cref{prop:nowitness}, and as it has no numerator $2N/3$ and is not $\Gamma_1$, $\Gamma_2$ or $\Gamma_4$, it is one of the following.
\begin{itemize}[leftmargin=*]
\item $\mathcal A_d$ with $n=N/d\ge5$ odd, so that $d$ and $N$ have the same power of $2$. If $d=1$, $N$ is odd, and $S=F$ by \cref{thm:A1-dense}. If $N$ is odd and $d\ge3$, or $4\mid N$, or $N\equiv2\pmod4$ and $d\ge6$, then $S=F$ by \cref{thm:Ad-dense}. If $d=2$, then $N\equiv2\pmod4$, $\nu=N/2$ is odd and composite, as $N\ne2P$, and \cref{thm:doubling} gives (N$'$), as remarked after it.
\item $\Lambda$, with $\nu$ odd and composite: \cref{thm:B-shape}.
\item $\Theta_0$ with $4\mid N$: \cref{thm:s12} if $3\nmid N$, and \cref{thm:theta}\ref{it:th-0} if $3\mid N$, as then $12\mid N$.
\item $\Theta_1$, $\Theta_2$ or $\Theta_3$ with $N\equiv4\pmod8$: \cref{thm:theta}\ref{it:th-12} and~\ref{it:th-3}, as $N/4>100$.
\item $\mathcal B_{k,d}$: \cref{thm:B-family}, and \cref{prop:sixteen} on the sixteen triangles named there.
\end{itemize}
In each case (N$'$) holds or $S=F$.

(D): if $4\mid N$, then $\Delta$ has no numerator $N/3$, since such a numerator needs $3\mid N$ and so $12\mid N$; and $N$ is not a power of $2$; so \cref{thm:D2} applies. By \cref{lem:steps}, a conductor $c$ with $1<c<N'$ of the unit part of a closed set has a step with $e\ge2$, and $e=2$ only if $4\mid N$ and $c$ is the conductor named in \cref{thm:D2}, which no closed set containing $1$ has. \Cref{thm:D3}, as $N>60$ is composite, gives (D) at the others.

(12): if $12\mid N$, $\Delta$ has no numerator $N/3$ or $2N/3$, and \cref{prop:twelve} gives (12); otherwise (12) holds by definition.

So $S=F$ by \cref{cor:reduction}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
For $N\le58$ this is \cref{thm:upto58}. For $N>58$, $\Delta\ne\tri123{6}$, and \cref{thm:chars} with \cref{cor:ambient} gives $\mathcal M=\mathcal L$.
\end{proof}

\section{Billiards in the triangle}\label{sec:billiards}

Two points $p$ and $p'$ of $\Delta$, not necessarily distinct, are \emph{finitely blocked} if a finite set of points other than $p$ and $p'$ meets every billiard path from $p$ to $p'$, a path being allowed to run along a side but not through a vertex \cite[\S1 and Remark~3.14]{ApisaWrightMarked}. They are finitely blocked only if every point of $X$ over $p$ is finitely blocked from every point of $X$ over $p'$, with straight segments in place of billiard paths (the blocking set on $X$ is the preimage of the one on $\Delta$ together with the points over vertices other than $p$ and $p'$) \cite[proof of Theorem~3.10]{ApisaWrightMarked}, \cite[\S9]{Apisa}. A point of $X$ other than a zero is \emph{periodic} if marking it does not raise the dimension of the orbit closure of $(X,\omega)$ \cite[\S1]{ApisaMarked}.

\begin{corollary}\label{cor:blocking}
Let $\Delta$ be a scalene rational triangle that is not in \eqref{eq:list}, $\Delta\ne\tri123{6}$. If $N$ is odd, $X$ has no periodic points; if $N$ is even, its periodic points are the fixed points of $\iota$ off $\Sigma$, which lie over vertices. If two points of $\Delta$, not necessarily distinct, are finitely blocked, they are the same vertex.
\end{corollary}

For the right triangles among these Apisa proves more: no two points, equal or not, are finitely blocked \cite[Theorem~1.3]{Apisa}. For prime $N$ and $\Delta\ne\tri124{7}$ the last assertion is Apisa and Wright's \cite[Theorem~3.12 and Remark~3.14]{ApisaWrightMarked}, and for every rational polygon that is not Gaussian, Eisenstein or rectangle-tiled and has an angle that is not a multiple of $\pi/2$ they show that only finitely many pairs of points are finitely blocked \cite[Theorem~1.1(3)]{ApisaWrightMarked}.

\begin{proof}
As $\Delta$ is scalene and $\Delta\ne\tri123{6}$, $N\ge7$; so $X$ is not a translation cover of a torus \cite[proof of Proposition~3.11]{ApisaWrightMarked}, and $\mathcal M=\mathcal L$ by \cref{thm:main}. Let $(Y,q)=(X,\omega)$ and $\mathcal S=\mathcal L$ if $N$ is odd, and $(Y,q)=(X/\iota,q)$ and $\mathcal S=\mathcal Q$ (\cref{ssec:ambient}) if $N$ is even. As $\iota$ is a power of $T$, the map from $X$ to $\Delta$ factors through $Y$; and $T$ acts freely on the points of $X$ that are not over a vertex \cite[\S2.1]{P23}.

The component $\mathcal S$ is not hyperelliptic. For odd $N$, Mirzakhani and Wright's Lemma~6.7 \cite{MirzakhaniWright} excludes it, as after \cref{thm:chars}. For even $N$, an automorphism $\alpha$ of $Y$ with $\alpha^*q=q$ lifts to an automorphism $\tilde\alpha$ of $X$ with $\tilde\alpha^*\omega=\pm\omega$, which is $1$ or $\iota$ \cite[Theorem~6.2]{P23}, so $\alpha$ is the identity; but every surface in a hyperelliptic component has an involution that preserves its quadratic differential \cite[Definition~1 and \S4.1]{LanneauHyp}. This is the sense of Apisa and Wright, whose hyperelliptic components are those in which every surface covers a surface of genus zero by the quotient by an involution preserving its quadratic differential \cite[\S1, Lemma~4.5 and \S5]{ApisaWrightMarked}.

The orbit of $(Y,q)$ is dense in a neighborhood $W$ of $(Y,q)$ in $\mathcal S$. For odd $N$ this is \cref{thm:main}, with $W=\mathcal S$. For even $N$, Lanneau's chart identifies a neighborhood $W$ of $(Y,q)$, by the double-cover map, with $E^-\cap U$, which is $\mathcal M\cap U$ as $\mathcal M=\mathcal L$ (\cref{ssec:ambient} and the proof of \cref{lem:fulldim}). If $g(X,\omega)\in U$ with $g\in\GL(2,\R)$, the point of $W$ over it is its quotient by an involution that negates its form; that involution is affine with derivative $-I$ for the flat structure of $\omega$, as $g(-I)g^{-1}=-I$, so it is $\iota$ \cite[Theorem~6.2]{P23}, and the point is $g(Y,q)$. As the orbit of $(X,\omega)$ is dense in $\mathcal M$, the orbit of $(Y,q)$ is dense in $W$.

The orbit closure of $(Y,q)$ contains $W$, so it is $\mathcal S$; if $(Y,q)$ had a non-bijective half-translation covering of some degree, every surface of $\mathcal S$ would, as surfaces with such a covering form a closed invariant set, contradicting \cite[Lemma~4.5]{ApisaWrightMarked}. Hence every half-translation covering of $(Y,q)$ is bijective. The covering $X\to Y$ is a factor of Apisa and Wright's minimal covering $\pi_{Q_{\min}}$ of $X$ onto a half-translation surface \cite[Lemma~3.3]{ApisaWrightMarked}, so $\pi_{Q_{\min}}$ is $X\to Y$ followed by a bijection, and two points of $X$ have the same image under $\pi_{Q_{\min}}$ if and only if they have the same image in $Y$.

If $N$ is odd, $X$ has genus at least two (\cref{ssec:notation}) and dense orbit in the component $\mathcal S$, which is not hyperelliptic, so it has no periodic points \cite[Theorem~1.1]{ApisaMarked}. If $N$ is even, $\operatorname{rank}\mathcal L=\lvert F\rvert/2\ge\varphi(N)/2\ge2$ (\cref{ssec:ambient}), as every unit lies in $F$ (\cref{ssec:notation}); so $\mathcal Q$ is not $\mathcal Q(-1^4)$, $\mathcal Q(2,-1^2)$ or $\mathcal Q(2^2)$ \cite[Corollary~4.3]{ApisaWrightMarked}, and the periodic points of $X$ are fixed points of $\iota$ off $\Sigma$ \cite[Theorem~1.4]{ApisaWrightMarked}, which lie over vertices as $\iota=T^{N/2}$; conversely, a fixed point of $\iota$ off $\Sigma$ is periodic, as its period relative to a zero $s$ is half the period of a path from $s$ to $\iota s$.

Let $p,p'\in\Delta$ be finitely blocked. Suppose that $p$ is not a vertex, and let $x\in X$ lie over $p$, so that $x$ is neither a zero nor a periodic point. Let $x'=Tx$ if $p'=p$, and let $x'$ be any point over $p'$ otherwise. Then $x$ and $x'$ have different images in $Y$; for $p'=p$ because $Tx\notin\{x,\iota x\}$, as $T$ acts freely on the points over $p$ and $N\ge7$. As $x$ and $x'$ are finitely blocked, this contradicts \cite[Theorem~3.6]{ApisaWrightMarked}. So $p$, and likewise $p'$, is a vertex. Suppose that $p\ne p'$, and let $x$ and $x'$ be the ends of a lift to $X$ of the side from $p$ to $p'$; its interior lies over the interior of the side, so it meets no point over a vertex. As $x$ and $x'$ have different images in $Y$, they are periodic points or zeros \cite[Theorem~3.6]{ApisaWrightMarked}, so their positions are locally determined by the unmarked surface, and so are those of the points of a minimal finite set $B$ that blocks them \cite[Lemma~3.8]{ApisaWrightMarked}. Marking $B$ therefore does not raise the dimension of the orbit closure, so the points of $B$ are periodic points or zeros, and lie over vertices. The lift avoids $B$, a contradiction. So $p=p'$ is a vertex.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

@misc{Apisa,
  author = {Apisa, Paul},
  title  = {Billiards in right triangles and orbit closures in genus zero strata},
  year   = {2021},
  note   = {Preprint, \arXiv{2110.07540v1}}
}

@article{DelecroixRuth,
  author  = {Delecroix, Vincent and R{\"u}th, Julian},
  title   = {A new orbit closure in genus 8?},
  journal = {Exp. Math.},
  volume  = {34},
  year    = {2025},
  number  = {2},
  pages   = {254--259},
  note    = {\DOI{10.1080/10586458.2024.2361608}, \arXiv{2110.05407v2}}
}

@phdthesis{DelecroixHab,
  author = {Delecroix, Vincent},
  title  = {Surfaces: combinatorics, geometry, algorithms and dynamics},
  school = {Universit{\'e} de Bordeaux},
  type   = {M{\'e}moire d'habilitation},
  year   = {2024},
  note   = {HAL tel-05410741v1}
}

@misc{DelecroixJHH80,
  author = {Delecroix, Vincent},
  title  = {Computing the multiscale boundary of linear subvarieties},
  year   = {2025},
  note   = {Slides, joint work with K. Fu and B. Zykoski, JHH80, Toulouse, June 2025, \url{https://indico.math.cnrs.fr/event/12318/}}
}

@article{EMM,
  author  = {Eskin, Alex and Mirzakhani, Maryam and Mohammadi, Amir},
  title   = {Isolation, equidistribution, and orbit closures for the {${\rm SL}(2,\mathbb R)$} action on moduli space},
  journal = {Ann. of Math. (2)},
  volume  = {182},
  year    = {2015},
  number  = {2},
  pages   = {673--721},
  note    = {\DOI{10.4007/annals.2015.182.2.7}}
}

@article{EMMW,
  author  = {Eskin, Alex and McMullen, Curtis T. and Mukamel, Ronen E. and Wright, Alex},
  title   = {Billiards, quadrilaterals and moduli spaces},
  journal = {J. Amer. Math. Soc.},
  volume  = {33},
  year    = {2020},
  number  = {4},
  pages   = {1039--1086},
  note    = {\DOI{10.1090/jams/950}}
}

@article{EskinMirzakhani,
  author  = {Eskin, Alex and Mirzakhani, Maryam},
  title   = {Invariant and stationary measures for the {${\rm SL}(2,\mathbb R)$} action on moduli space},
  journal = {Publ. Math. Inst. Hautes \'Etudes Sci.},
  volume  = {127},
  year    = {2018},
  pages   = {95--324},
  note    = {\DOI{10.1007/s10240-018-0099-2}, \arXiv{1302.3320v6}}
}

@article{FilipSplitting,
  author  = {Filip, Simion},
  title   = {Splitting mixed {H}odge structures over affine invariant manifolds},
  journal = {Ann. of Math. (2)},
  volume  = {183},
  year    = {2016},
  number  = {2},
  pages   = {681--713},
  note    = {\DOI{10.4007/annals.2016.183.2.5}, \arXiv{1311.2350v3}}
}

@misc{flatsurf,
  author = {Delecroix, Vincent and Hooper, W. Patrick and R{\"u}th, Julian},
  title  = {sage-flatsurf},
  year   = {2025},
  note   = {Zenodo, \DOI{10.5281/zenodo.17650831}}
}

@misc{libflatsurf,
  author = {Delecroix, Vincent and R{\"u}th, Julian},
  title  = {flatsurf},
  year   = {2024},
  note   = {Zenodo, \DOI{10.5281/zenodo.13838321}}
}

@article{Hooper,
  author  = {Hooper, W. Patrick},
  title   = {Another {V}eech triangle},
  journal = {Proc. Amer. Math. Soc.},
  volume  = {141},
  year    = {2013},
  number  = {3},
  pages   = {857--865},
  note    = {\DOI{10.1090/S0002-9939-2012-11379-6}, \arXiv{1107.5054v1}}
}

@article{KahnWright,
  author  = {Kahn, Jeremy and Wright, Alex},
  title   = {Hodge and {T}eichm{\"u}ller},
  journal = {J. Mod. Dyn.},
  volume  = {18},
  year    = {2022},
  pages   = {149--160},
  note    = {\DOI{10.3934/jmd.2022007}, \arXiv{2106.04665v1}}
}

@article{KenyonSmillie,
  author  = {Kenyon, Richard and Smillie, John},
  title   = {Billiards on rational-angled triangles},
  journal = {Comment. Math. Helv.},
  volume  = {75},
  year    = {2000},
  number  = {1},
  pages   = {65--108},
  note    = {\DOI{10.1007/s000140050113}}
}

@article{LNZ,
  author  = {Larsen, Anne and Norton, Chaya and Zykoski, Bradley},
  title   = {Strongly obtuse rational lattice triangles},
  journal = {Trans. Amer. Math. Soc.},
  volume  = {374},
  year    = {2021},
  number  = {10},
  pages   = {7119--7142},
  note    = {\DOI{10.1090/tran/8415}; numbering as in the journal}
}

@article{MirzakhaniWright,
  author  = {Mirzakhani, Maryam and Wright, Alex},
  title   = {Full-rank affine invariant submanifolds},
  journal = {Duke Math. J.},
  volume  = {167},
  year    = {2018},
  number  = {1},
  pages   = {1--40},
  note    = {\DOI{10.1215/00127094-2017-0036}, \arXiv{1608.02147v2}}
}

@misc{P21,
  author = {Jaswal, Manvir},
  title  = {Obtuse rational lattice triangles},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24223593}}
}

@misc{P23,
  author = {Jaswal, Manvir},
  title  = {Orbit closures of scalene rational triangles: rank one and prime denominators},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24434354}}
}

@misc{Record,
  author = {Jaswal, Manvir},
  title  = {Programs and data for ``{O}rbit closures of scalene rational triangles: every denominator''},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24434356}}
}

@article{Veech89,
  author  = {Veech, William A.},
  title   = {Teichm{\"u}ller curves in moduli space, {E}isenstein series and an application to triangular billiards},
  journal = {Invent. Math.},
  volume  = {97},
  year    = {1989},
  number  = {3},
  pages   = {553--583},
  note    = {\DOI{10.1007/BF01388890}; Erratum: Invent. Math. 103 (1991), 447, \DOI{10.1007/BF01239521}}
}

@article{VorobetsNote,
  author  = {Vorobets, Yaroslav B.},
  title   = {Planar structures and billiards in rational polygons},
  journal = {Russian Math. Surveys},
  volume  = {51},
  year    = {1996},
  number  = {1},
  pages   = {177--178},
  note    = {\DOI{10.1070/RM1996v051n01ABEH002769}}
}

@article{Vorobets,
  author  = {Vorobets, Yaroslav B.},
  title   = {Planar structures and billiards in rational polygons: the {V}eech alternative},
  journal = {Russian Math. Surveys},
  volume  = {51},
  year    = {1996},
  number  = {5},
  pages   = {779--817},
  note    = {\DOI{10.1070/RM1996v051n05ABEH002993}}
}

@article{Ward,
  author  = {Ward, Clayton C.},
  title   = {Calculation of {F}uchsian groups associated to billiards in a rational triangle},
  journal = {Ergodic Theory Dynam. Systems},
  volume  = {18},
  year    = {1998},
  number  = {4},
  pages   = {1019--1042},
  note    = {\DOI{10.1017/S0143385798117479}}
}

@article{WrightCyl,
  author  = {Wright, Alex},
  title   = {Cylinder deformations in orbit closures of translation surfaces},
  journal = {Geom. Topol.},
  volume  = {19},
  year    = {2015},
  number  = {1},
  pages   = {413--438},
  note    = {\DOI{10.2140/gt.2015.19.413}; numbering and pages as in the journal}
}

@article{WrightField,
  author  = {Wright, Alex},
  title   = {The field of definition of affine invariant submanifolds of the moduli space of abelian differentials},
  journal = {Geom. Topol.},
  volume  = {18},
  year    = {2014},
  number  = {3},
  pages   = {1323--1341},
  note    = {\DOI{10.2140/gt.2014.18.1323}}
}

@article{ZemljakovKatok,
  author  = {Zemljakov, Alexander N. and Katok, Anatole B.},
  title   = {Topological transitivity of billiards in polygons},
  journal = {Math. Notes},
  volume  = {18},
  year    = {1975},
  number  = {2},
  pages   = {760--764},
  note    = {\DOI{10.1007/BF01818045}}
}

@article{ApisaWrightHigh,
  author  = {Apisa, Paul and Wright, Alex},
  title   = {High rank invariant subvarieties},
  journal = {Ann. of Math. (2)},
  volume  = {198},
  year    = {2023},
  number  = {2},
  pages   = {657--726},
  note    = {\DOI{10.4007/annals.2023.198.2.4}, \arXiv{2102.06567v1}}
}

@article{ApisaWrightMarked,
  author  = {Apisa, Paul and Wright, Alex},
  title   = {Marked points on translation surfaces},
  journal = {Geom. Topol.},
  volume  = {25},
  year    = {2021},
  number  = {6},
  pages   = {2913--2961},
  note    = {\DOI{10.2140/gt.2021.25.2913}, \arXiv{1708.03411v3}}
}

@article{ApisaMarked,
 author={Apisa, Paul},
 title={{$\mathrm{GL}_2\mathbb R$}-invariant measures in marked strata: generic marked points, {Earle--Kra} for strata, and illumination},
 journal={Geom. Topol.}, volume={24}, number={1}, year={2020}, pages={373--408},
 note={\DOI{10.2140/gt.2020.24.373}}
}

@article{Lanneau,
  author  = {Lanneau, Erwan},
  title   = {Connected components of the strata of the moduli spaces of quadratic differentials},
  journal = {Ann. Sci. \'Ec. Norm. Sup\'er. (4)},
  volume  = {41},
  year    = {2008},
  number  = {1},
  pages   = {1--56},
  note    = {\DOI{10.24033/asens.2062}, \arXiv{math/0506136v2}}
}

@article{LanneauHyp,
 author={Lanneau, Erwan},
 title={Hyperelliptic components of the moduli spaces of quadratic differentials with prescribed singularities},
 journal={Comment. Math. Helv.}, volume={79}, year={2004}, pages={471--501},
 note={\DOI{10.1007/s00014-004-0806-0}, \arXiv{math/0210099v2}}
}

@article{MWBoundary,
  author  = {Mirzakhani, Maryam and Wright, Alex},
  title   = {The boundary of an affine invariant submanifold},
  journal = {Invent. Math.},
  volume  = {209},
  year    = {2017},
  pages   = {927--984},
  note    = {numbering as in \arXiv{1508.01446v4}}
}

@article{Puchta,
  author  = {Puchta, Jan-Christoph},
  title   = {On triangular billiards},
  journal = {Comment. Math. Helv.},
  volume  = {76},
  year    = {2001},
  number  = {3},
  pages   = {501--505},
  note    = {\DOI{10.1007/PL00013215}}
}

@article{Arb,
  author  = {Johansson, Fredrik},
  title   = {Arb: efficient arbitrary-precision midpoint-radius interval arithmetic},
  journal = {IEEE Trans. Comput.},
  volume  = {66},
  number  = {8},
  pages   = {1281--1292},
  year    = {2017},
  note    = {\DOI{10.1109/TC.2017.2690633}}
}

@misc{P29,
  author = {Jaswal, Manvir},
  title  = {Orbit closures of generic rational quadrilaterals},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24434365}}
}

@misc{P30,
  author = {Jaswal, Manvir},
  title  = {Orbit closures of generic rational polygons with at least five sides},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24452738}}
}

@book{FarbMargalit,
  author    = {Farb, Benson and Margalit, Dan},
  title     = {A primer on mapping class groups},
  series    = {Princeton Mathematical Series},
  volume    = {49},
  publisher = {Princeton University Press},
  address   = {Princeton, NJ},
  year      = {2012}
}

\end{document}